\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\XeTeXversion
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{11}{11}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\DeclareMathSizes{7}{7}{6}{6}
\DeclareMathSizes{6}{6}{6}{6}
\DeclareMathSizes{9}{9}{7}{6}
\DeclareMathSizes{10}{10}{8}{6}
\fi
\ifdefined\XeTeXversion\else\usepackage{microtype}\fi
\usepackage{booktabs,xcolor}
\definecolor{ink}{RGB}{18,57,81}
\definecolor{lake}{RGB}{0,99,102}
\usepackage{hyperref}
\hypersetup{pdfstartpage={},colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=lake,bookmarksnumbered=true,
pdftitle={The Turán number of the four-cycle one vertex beyond a projective plane},
pdfauthor={Yeongjun Kim},
pdfsubject={Extremal graphs, polarity graphs and regular antipodal planes},
pdfkeywords={four-cycles, extremal graphs, polarity graphs, projective planes, stability, antipodal planes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf{1}}

\newcommand{\eps}{\varepsilon}

\newcommand{\headingshort}{One vertex beyond a projective plane}
\makeatletter
\def\ps@review{\def\@oddhead{\color{ink}\small\itshape\headingshort\hfil\normalfont\small Yeongjun Kim}
\let\@evenhead\@oddhead\def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[2]
\newcommand{\proofheading}[1]{\par\noindent\textit{#1}\enspace\ignorespaces}
\AddToHook{env/proof/begin}{\let\paragraph\proofheading}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\begin{document}
\thispagestyle{plain}
\providecommand{\cM}{\mathcal M}
\providecommand{\off}{M^{\circ}}

\begin{center}
{\LARGE\bfseries The Tur\'an number of the four-cycle\\[2pt]
one vertex beyond a projective plane}\\[10pt]
{\large Yeongjun Kim}\\[3pt]
{\small Department of Mathematics Education, Seoul National University}\\[2pt]
{\small \href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}}\\[3pt]
{\small January 2027}
\end{center}

\begin{abstract}
Put $N=q^2+q+1$ and $E=\frac12q(q+1)^2$. By a theorem of F\"uredi, $E$
is the largest number of edges in a graph on $N$ vertices without a
four-cycle when $q\ge14$ is a prime power. We ask how much this number
grows when one vertex is added. For every sufficiently large prime power
$q$ the maximum on $N+1$ vertices is $E+2$, apart from one possible
exceptional case. The exception occurs exactly when there is a symmetric
zero--one matrix of order $N+1$ with $q+1$ ones in every row in which two
distinct rows never have two ones in common. Then $q=s^2+1$ is a prime
and the maximum is $E+\frac12(q+1-s)$. We do not know whether such a
matrix exists for any large $q$. In particular, the value is $E+2$ for
all sufficiently large proper prime powers and all sufficiently large
primes for which $q-1$ is not a square. In both cases of the dichotomy
we determine all extremal
graphs.

The upper bound assumes neither a projective plane nor an arithmetic
condition. For every sufficiently large integer $q$, the maximum on $N+1$
vertices exceeds $E+2$ if and only if a matrix of this kind exists. In
that case a four-cycle-free graph with more than $E+2$ edges lies in
exactly one such matrix, and the matrix can be read off from the graph.
We also obtain a sharp result on $N$ vertices. Let $X$ be the maximum on
$N+1$ vertices and suppose that $X\ge E+2$. Then every four-cycle-free
graph on $N$ vertices with more than $X-q$ edges is contained in a unique
polarity graph of a projective plane of order $q$, and the bound $X-q$
cannot be lowered.
\end{abstract}
{\small\noindent\textbf{Keywords.} Four-cycle, Tur\'an number, polarity
graph, projective plane, antipodal plane, stability.\par
\par}

\section{One more vertex}\label{sec:one}

How many edges can a graph without a four-cycle gain when it is given one
more vertex? We answer this question at the number of points of a
projective plane, where the value before the step is known.

All graphs are finite and simple. Let $\ex(n,C_4)$ be the largest number
of edges in a graph on $n$ vertices without a four-cycle. For an integer
$q\ge2$ put
\begin{equation}\label{eq:notation}
 k=q+1,\qquad N=q^2+q+1,\qquad E=\tfrac12q(q+1)^2 .
\end{equation}
Take a symmetric zero--one matrix of order $N$ with $k$ ones in every row
in which any two distinct rows have exactly one common one. It is the
incidence matrix of a projective plane of order $q$ whose points and
lines are matched by a polarity. In the associated \emph{polarity graph}
two distinct labels are adjacent when the corresponding entry is one. Two
vertices have at most one common neighbour, so there is no four-cycle.
Erd\H{o}s, R\'enyi and S\'os \cite{ers} and Brown \cite{brown} introduced
these graphs to the problem. A
label with a one on the diagonal is an \emph{absolute point}. By a
theorem of Baer \cite{baer} there are at least $k$ absolute points. A
polarity graph therefore has at most $\frac12(Nk-k)=E$ edges, and it has
$E$ edges exactly when it has $k$ absolute points. F\"uredi proved that
$\ex(N,C_4)=E$ for every prime power $q\ge14$ \cite{f83,f96}.

Now add a vertex. Take a polarity graph with $k$ absolute points and
replace an absolute point by two adjacent vertices. Divide its $q$
neighbours between the two so that exactly one neighbour is given to
both. We gain the edge between the two copies and one edge at the shared
neighbour, and no four-cycle appears. This is a construction of He, Ma
and Yang \cite[Section~10]{hmy1}. It gives $\ex(N+1,C_4)\ge E+2$ for
every prime power $q$. They conjectured that equality holds for large
powers of two \cite[Conjecture~10.2]{hmy1}. What was missing is the upper
bound.

\paragraph{Where deletion stops.}
The natural approach is to delete a vertex. A graph with $N+1$ vertices
and $E+3$ edges has a vertex of degree at most $q$. Without it we have
$N$ vertices and at least $E-q+3$ edges. If this smaller graph were
contained in a polarity graph, we would be done, because attaching a
vertex to a subgraph of a polarity graph $Q$ cannot produce a
four-cycle-free graph with more than $e(Q)+2$ edges
\cite[(2.4)]{hhkk}. He, Ma and Yang proved such a containment for
large even $q$ and graphs with at least $E-\rho q/2$ edges, for any fixed
$\rho<1$ \cite[Theorem~3.1]{hmy4}. We have to allow a loss of almost $q$
edges, about twice as much. For odd $q$, and for integers $q$ for which
no plane is known, that theorem gives no information.

\paragraph{Matrices with a few more rows.}
We therefore do not look for a plane at the start. For an integer
$r\ge0$ let $\cM_r(q)$ be the set of symmetric zero--one matrices of
order $N+r$ with $k$ ones in every row in which any two distinct rows
have at most one common one. Ones on the diagonal are allowed. For
$M\in\cM_r(q)$ let $\off$ be the graph obtained by clearing the diagonal.
It has no four-cycle, and for $r=0$ we recover the polarity graphs of
order $q$. Counting the ones of $M$ gives
\begin{equation}\label{eq:trcount}
 2e(\off)=(N+r)k-\tr M=2E+(r+1)k-\tr M .
\end{equation}
Let $G$ be a four-cycle-free graph on $N+1$ vertices with at least $E+2$
edges, where $q$ is large. We show that after the removal of a bounded
number of vertices $G$ becomes part of some $M\in\cM_r(q)$ with
$0\le r\le3$. The removed vertices can then be put back, and the number
of edges is controlled by the trace of $M$. For $r=0$ and $r=2$ the trace
is at least $k$, which leaves at most $E+2$ and $E+1$ edges in $G$. For
$r=3$ there are at most $E+1$ edges whatever the trace is. The case $r=1$
is different. Here $q-1=s^2$ must be a square and $\tr M=k+s$, so that
\begin{equation}\label{eq:jump}
 e(\off)=E+\frac{q+1-s}2 .
\end{equation}
Hence one more vertex brings at most two edges, unless there is a matrix
with exactly one more row than the incidence matrix of a plane. If there
is one, it brings almost $q/2$ edges.

We do not know whether $\cM_1(q)$ is nonempty for any large $q$. Without
the condition of symmetry, the matrices in question are the incidence
matrices of the regular antipodal planes of order $q$. Payne conjectured
in 1972 that there are none for $q>3$ \cite[p.~268]{payne}.
Adriaensen, Bamberg and Williford proved this for $4\le q\le14$
\cite[Corollary~2.9]{abw}. If Payne's conjecture is true, one more vertex brings exactly
two edges for every large prime power $q$.

\subsection{Prime powers}

Let $Q$ be a polarity graph of order $q$. The following two operations
add one vertex and two edges to $Q$ (Figure~\ref{fig:operations}).
\begin{enumerate}
\item[\textup{(S)}]
\emph{Split.} Choose a vertex $w$ and sets $X,Y$ with
\[
 X\cup Y=N_Q(w),\qquad |X\cap Y|=1,\qquad
 \text{no edge of $Q$ joins $X$ to $Y$.}
\]
Replace $w$ by two adjacent vertices, one joined to $X$ and the other
to $Y$.
\item[\textup{(F)}]
\emph{Four neighbours.} Choose distinct absolute points $w,z$ and let
$b$ be their common neighbour. Choose a neighbour $y\ne b$ of $w$ and let
$c$ be the common neighbour of $y$ and $z$. Delete $wb$ and exactly one
of the edges $cy$ and $cz$. Add a vertex with neighbourhood
$\{w,z,b,y\}$.
\end{enumerate}
In (S) the vertex $w$ need not be absolute. The third condition holds for
every division of $N_Q(w)$ when $w$ is absolute, because the neighbours
of an absolute point are pairwise nonadjacent.

\begin{theorem}[Prime powers]\label{thm:main}
There is an absolute constant $q_0$ such that for every prime power
$q\ge q_0$ exactly one of the following holds.
\begin{enumerate}
\item[\textup{(a)}] $\cM_1(q)=\varnothing$ and $\ex(N+1,C_4)=E+2$. The
extremal graphs are precisely the graphs obtained by one operation
\textup{(S)} or \textup{(F)} from a polarity graph of order $q$ with
exactly $q+1$ absolute points.
\item[\textup{(b)}] $\cM_1(q)\ne\varnothing$. Then $q$ is a prime,
$q-1=s^2$ for a positive integer $s$, and
\[
 \ex(N+1,C_4)=E+\frac{q+1-s}2 .
\]
The extremal graphs are precisely the graphs $\off$ with $M\in\cM_1(q)$.
Each of them has $q+1+s$ vertices of degree $q$, and all its other
vertices have degree $q+1$.
\end{enumerate}
\end{theorem}

The split was known, and He, Ma and Yang already described it in the
generality of (S) \cite[p.~38]{hmy1}. The operation (F), the upper bound
and the completeness of the list in (a) are new. For large powers of two,
(a) proves the conjecture of He, Ma and Yang. Case (b) is the only part
of the theorem that may be void. In particular, for large prime powers
$\ex(N+1,C_4)-E$ is either $2$ or $\frac12\bigl(q+1-\sqrt{q-1}\,\bigr)$,
and no other value occurs.

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{minipage}[t]{.47\linewidth}\centering
\begin{picture}(170,112)
\color{ink}
\qbezier(55,46)(38,57)(21,68)
\qbezier(55,46)(36,46)(17,46)
\qbezier(55,46)(38,35)(21,24)
\qbezier(115,46)(132,57)(149,68)
\qbezier(115,46)(134,46)(153,46)
\qbezier(115,46)(132,35)(149,24)
\color{lake}
{\linethickness{1.3pt}
\qbezier(55,46)(85,46)(115,46)
\qbezier(55,46)(70,66)(85,86)
\qbezier(115,46)(100,66)(85,86)}
\color{ink}
\put(55,46){\circle*{5}}\put(115,46){\circle*{5}}\put(85,86){\circle*{5}}
\put(21,68){\circle*{3}}\put(17,46){\circle*{3}}\put(21,24){\circle*{3}}
\put(149,68){\circle*{3}}\put(153,46){\circle*{3}}\put(149,24){\circle*{3}}
\put(57,34){\makebox(0,0){$w'$}}\put(113,34){\makebox(0,0){$w''$}}
\put(85,96){\makebox(0,0){$r$}}
\put(20,10){\makebox(0,0){$X\setminus\{r\}$}}
\put(150,10){\makebox(0,0){$Y\setminus\{r\}$}}
\end{picture}\\
{\small (S)\quad $w$ becomes $w'$ and $w''$}
\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}\centering
\begin{picture}(170,112)
\color{ink}
\qbezier(85,92)(65,78)(45,64)
\qbezier(45,64)(53,42)(61,20)
\qbezier(125,64)(117,42)(109,20)
\qbezier[14](61,20)(85,20)(109,20)
\qbezier[14](85,92)(105,78)(125,64)
\color{lake}
{\linethickness{1.3pt}
\qbezier(85,50)(65,57)(45,64)
\qbezier(85,50)(105,57)(125,64)
\qbezier(85,50)(73,35)(61,20)
\qbezier(85,50)(97,35)(109,20)}
\color{ink}
\put(85,92){\circle*{5}}\put(45,64){\circle*{5}}\put(125,64){\circle*{5}}
\put(61,20){\circle*{5}}\put(109,20){\circle*{5}}\put(85,50){\circle*{5}}
\put(85,102){\makebox(0,0){$c$}}
\put(34,66){\makebox(0,0){$y$}}\put(136,66){\makebox(0,0){$z$}}
\put(54,10){\makebox(0,0){$w$}}\put(116,10){\makebox(0,0){$b$}}
\put(85,63){\makebox(0,0){$x$}}
\end{picture}\\
{\small (F)\quad $x$ is new}
\end{minipage}
\caption{The two ways to gain two edges. The coloured edges form the
triangle at the shared neighbour $r$ in \textup{(S)} and are the four new
edges in \textup{(F)}. The dotted edges $wb$ and $cz$ have been deleted.
One may delete $cy$ instead of $cz$.}
\label{fig:operations}
\end{figure}

It is easy to see why (F) creates no four-cycle. In $Q$ the vertices
$w,b,z,c,y$ form a five-cycle. We have to check that no two neighbours of
the new vertex $x$ retain a common neighbour. An absolute point and one
of its neighbours never have a common neighbour in $Q$. This settles the
pairs $\{w,b\}$, $\{z,b\}$ and $\{w,y\}$. The common neighbour of $w$ and
$z$ is $b$, and that of $b$ and $y$ is $w$. Both are lost with the edge
$wb$. The common neighbour of $y$ and $z$ is $c$, and it is lost with
$cy$ or $cz$. Thus four edges are added and two are deleted. Proving that
nothing else is possible is the purpose of Section~\ref{sec:attach}.

\subsection{Which orders can be exceptional?}

Only the number $q-1$ matters. Table~\ref{tab:orders} separates the
assumptions on $q$ that occur in this paper and in earlier work.

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Large integer $q$ & Consequence & Reason\\
\midrule
$q-1$ is not a square & $\cM_1(q)=\varnothing$ and
 & Theorem~\ref{thm:trace}\\[-1pt]
 & $\ex(N+1,C_4)\le E+2$ & \\
$4\mid q$ & the same bound & $q-1\equiv3\pmod 4$\\
$q\equiv3\pmod4$ & the same bound & $q-1\equiv2\pmod4$\\
\midrule
$q$ a power of two & $\ex(N+1,C_4)=E+2$ & $4\mid q$, and a field plane
 exists\\
$q=p^a$, $p$ prime, $a\ge2$ & $\ex(N+1,C_4)=E+2$
 & $q-1$ is not a square \cite{lebesgue}\\
$q$ prime, $q-1$ not a square & $\ex(N+1,C_4)=E+2$ & Theorem~\ref{thm:trace}\\
$q$ prime, $q-1$ a square & (a) or (b) & depends on $\cM_1(q)$\\
\midrule
$q+1$ is not a square & no condition needed
 & Theorem~\ref{thm:trace} and\\[-1pt]
 & & Propositions~\ref{prop:oddtrace}--\ref{prop:zerotrace}\\
\bottomrule
\end{tabular}
\caption{The role of the arithmetic of $q$. The first block needs no
projective plane. In the second block a polarity of the plane over the
field with $q$ elements gives the lower bound.}
\label{tab:orders}
\end{table}

Divisibility by four is a condition on integers and by itself produces no
plane. It is used because it makes $q-1$ and $q-2$ nonsquares at once,
which gives a short proof of the upper bound. Powers of two are needed
only for the lower bound. For exponents $a\ge2$ we use Lebesgue's theorem
that $s^2+1$ is never a proper power for $s\ge1$ \cite{lebesgue}. So the only prime
powers that can belong to case (b) are the primes $q=s^2+1$. If such a
prime is odd, then $s$ is even and $q\equiv1\pmod4$.

Part of the condition on $q-1$ was known without symmetry. A regular antipodal
plane of order $q$ is a group divisible design with groups of size two. A theorem
of Bose and Connor \cite[Theorem~9]{boseconnor} therefore shows that it can exist
only if $q-1$ is a square, when $q\equiv1,2\pmod4$, or $q+1$ is a square, when
$q\equiv0,3\pmod4$ (see also \cite[p.~277]{payne}). For symmetric matrices and
large $q$, Theorem~\ref{thm:trace} requires that $q-1$ be a square in all cases. It
also gives the exact trace, on which the value \eqref{eq:jump} depends. Payne
\cite[p.~278]{payne} had found divisibility conditions for the trace.

For two extra rows, the trace may at first appear to vanish when
$q$ is odd. Such a matrix would be the adjacency matrix of a
$(q+1)$-regular four-cycle-free graph on $N+2$ vertices. Yu proved
that no such graph exists for $q\ge13$ \cite[Theorem~1]{yu2}.
Section~\ref{sec:two} gives a proof. The line graph of the Petersen
graph, with $q=3$, shows why an order restriction is needed.

\subsection{All integers}

The next theorem contains the upper bounds in Theorem~\ref{thm:main}. It
does not assume that a projective plane of order $q$ exists.

\begin{theorem}[All large integers]\label{thm:integer}
There is an absolute constant $q_0$ such that the following holds for
every integer $q\ge q_0$.
\begin{enumerate}
\item[\textup{(i)}] If $\cM_1(q)\ne\varnothing$, then $q=s^2+1$ for a
positive integer $s$ and
\[
 \ex(N+1,C_4)=E+\frac{q+1-s}2 .
\]
The extremal graphs are precisely the graphs $\off$ with $M\in\cM_1(q)$.
\item[\textup{(ii)}] If $\cM_1(q)=\varnothing$, then
$\ex(N+1,C_4)\le E+2$. Equality holds if and only if there is a polarity
graph of order $q$ with exactly $q+1$ absolute points. In that case the
extremal graphs are precisely the graphs described in
Theorem~\ref{thm:main}\textup{(a)}.
\end{enumerate}
\end{theorem}

In particular, $\ex(N+1,C_4)>E+2$ if and only if $\cM_1(q)$ is nonempty.
Some lower bound on $q$ is necessary. For $q=2,3,4,5$ the recorded values
of $\ex(N+1,C_4)$ are $11,27,52,92$ \cite{oeis}, whereas $E+2$ equals
$11,26,52,92$. Our proof gives no explicit value of $q_0$.

\subsection{Reading off the matrix}

In the exceptional case every graph above $E+2$ determines the matrix
that contains it. This holds even for graphs with only $E+3$ edges, far
below the maximum.

\begin{theorem}[Recovery of the matrix]\label{thm:recovery}
Let $q$ be a sufficiently large integer with $\cM_1(q)\ne\varnothing$,
and let $G$ be a four-cycle-free graph on $N+1$ vertices with at least
$E+3$ edges. Then there is exactly one matrix $M\in\cM_1(q)$, indexed by
the vertices of $G$, with $G\subseteq\off$. For distinct vertices $i,j$,
\[
 M_{ij}=1\quad\Longleftrightarrow\quad
 \text{$G$ contains no path of length three from $i$ to $j$,}
\]
and $M_{ii}=q+1-\sum_{j\ne i}M_{ij}$.
\end{theorem}

One direction of the test is immediate. If $M_{ij}=1$, then a path of
length three from $i$ to $j$ would form a four-cycle in $\off$ together
with the edge $ij$. The other direction holds because two nonadjacent
vertices of $\off$ are joined by at least $q-2$ edge-disjoint paths of
length three, whereas $G$ misses fewer than $q-2$ edges of $\off$.

\subsection{Back to the order of the plane}

The value on $N+1$ vertices determines how many edges on $N$ vertices
force a graph into a polarity graph. In the next theorem the polarity
graphs may have any number of absolute points.

\begin{theorem}[Sharp containment on $N$ vertices]\label{thm:nthreshold}
Let $q$ be a sufficiently large integer and put $X=\ex(N+1,C_4)$. Suppose
that $X\ge E+2$. The largest number of edges in a four-cycle-free graph on
$N$ vertices that is contained in no polarity graph of order $q$ is
exactly $X-q$. Every four-cycle-free graph on $N$ vertices with more than
$X-q$ edges is contained in exactly one polarity graph of order $q$ on
the same vertices.

If $X>E+2$, the graphs with $X-q$ edges contained in no polarity graph
are precisely the graphs obtained from $\off$, with $M\in\cM_1(q)$, by
deleting a vertex $i$ with $M_{ii}=1$.
\end{theorem}

For prime powers in case (a) of Theorem~\ref{thm:main} this says that
$E-q+3$ edges force containment and $E-q+2$ edges do not. In case (b) the
largest number without containment is $E-\frac12(q-1+s)$.
He, Ma and Yang proposed the threshold $E-q+3$ as a way to prove their conjecture
\cite[p.~38]{hmy1}, and they noted that $E-q+2$ edges do not suffice
\cite[p.~2, footnote~1]{hmy1}. Here the same matrices decide both questions.

\subsection{One edge above the maximum}

The change from $N$ to $N+1$ vertices also affects the number of
four-cycles that appear above the extremal number.
Table~\ref{tab:oneedge} compares the two orders for large powers of two.

\begin{table}[!ht]
\centering
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Vertices & $\ex(n,C_4)$ & Fewest four-cycles with $\ex(n,C_4)+1$ edges\\
\midrule
$N$ & $E$ & $q-1$\\
$N+1$ & $E+2$ & $1$\\
\bottomrule
\end{tabular}
\caption{Two consecutive orders for a large power of two $q$.}
\label{tab:oneedge}
\end{table}

The entry $q-1$ is due to He, Ma and Yang
\cite[Theorem~1.9(A)]{hmy4}. They also gave a graph on $N+1$ vertices
with $E+3$ edges and just one four-cycle
\cite[proof of Proposition~10.3]{hmy1}. Theorem~\ref{thm:main} shows
that this is one edge above the maximum for every large prime power
in case (a). We recall the construction in Section~\ref{sec:primepowers}.

Erd\H{o}s and Simonovits conjectured that one edge above the extremal
number forces at least a constant times $\sqrt n$ four-cycles on $n$
vertices (see \cite[Conjecture~1.5 and the preceding paragraph]{hmy4} and \cite{two}). Ning and Zhai
\cite{nz} mention an announcement by He, Ma and Yang that one four-cycle
suffices for large powers of four. Howe, Huffman, Kohlmeyer and Kruer
\cite[Theorem~1.1]{hhkk} disproved the conjecture by showing that along a
sequence of powers of four $o(q)$ four-cycles suffice. Leung \cite{leung}
gave a formal proof of the negative answer. Theorem~\ref{thm:main}
determines $\ex(N+1,C_4)$ in this range and yields the exact count $1$.

\subsection{Outline of the proof}

Each row of a matrix $M\in\cM_r(q)$ is disjoint from exactly $r$ other
rows. Section~\ref{sec:matrices} records this and two facts that are used
throughout. The graph $B$ of pairs of disjoint rows commutes with $M$,
and nonadjacent vertices of $\off$ are joined by many edge-disjoint paths
of length three.

Sections~\ref{sec:trace} and~\ref{sec:two} bound the trace. For $r=1$ the
graph $B$ is a perfect matching. Its two eigenspaces are rational, which
forces $q-1$ to be a square. Counting absolute indices fixes the sign of
$\tr M-k$, and a commutator modulo two fixes its magnitude. For $r=2$,
$B$ is a union of cycles. Half-turns on the cycles help control
the trace. For odd $q$ we study squares in the fields generated by
the eigenvalues of the cycles and exclude trace zero separately
\cite[Theorem~1]{yu2}. For even $q$ with $q-2$ nonsquare, all cycles
are odd, and counting changes along them gives $\tr M\ge k$.
This covers all multiples of four.
The remaining even orders $q=a^2+2$ are treated in
Appendix~\ref{app:even}. They are not prime powers for $q>2$, and they
are needed only for Theorems~\ref{thm:integer} and~\ref{thm:nthreshold}.

Section~\ref{sec:completion} contains the completion lemma. It applies to
four-cycle-free graphs on $N+c_0$ vertices with at least $E-Lq$
edges, for fixed $c_0$ and $L$, and uses no arithmetic. We set aside
a bounded set of vertices so that the remaining rows are nearly regular.
Then we fill all missing entries between old rows at once. The pairs of
rows that still have no common one form large cliques, and each clique
becomes a new row. Counting ones gives an inequality between the trace,
the number of added entries and the degrees of the vertices set aside. In
our range it implies $r\le3$.

In Section~\ref{sec:attach} we attach a vertex to a polarity graph and
determine when the gain is two. Section~\ref{sec:turan} puts the vertices
set aside back into the matrix, using the paths of length three, and
proves Theorems~\ref{thm:integer} and~\ref{thm:recovery}. It also
contains the corresponding statement on $N$ vertices
(Corollary~\ref{cor:planeorder}), according to which a four-cycle-free
graph with at least $E$ edges is a polarity graph with $k$ absolute
points. This part of the classification on $N$ vertices is due to
F\"uredi (see \cite[Theorem~1.1]{hmy1}). Section~\ref{sec:primepowers}
deduces Theorem~\ref{thm:main}, and Section~\ref{sec:nthreshold} proves
Theorem~\ref{thm:nthreshold}. Section~\ref{sec:questions} contains open
questions. Appendix~\ref{app:lean} describes which statements have been
checked in the proof assistant Lean.

\paragraph{Conventions.}
``Sufficiently large'' means larger than an absolute constant unless a
dependence is stated. For the completion lemma the constants depend
on $c_0,L,\tau$. Constants in $O(\cdot)$ may depend on
parameters that were fixed before, but not on a row or a vertex. When we
say that a graph is contained in $\off$ or in a polarity graph on the
same vertices, we mean containment as labelled graphs. Otherwise a graph
\emph{embeds} if some injection of its vertices preserves edges. The
symbols in \eqref{eq:notation}, $\cM_r(q)$ and $\off$ keep their meaning
in the whole paper. All other letters are local to the section in which
they are introduced.
\section{Symmetric matrices with few repeated intersections}\label{sec:matrices}

A graph has no four-cycle precisely when any two distinct vertices have at most
one common neighbour. For the adjacency matrix this means that two distinct rows
have at most one common one. We collect here what we need about symmetric matrices
with this property.

\begin{definition}\label{def:rows}
A \emph{packing} is a symmetric zero--one matrix in which any two distinct rows
have at most one common one. Ones on the diagonal are allowed. We identify the row
of an index $i$ with the set $M_i=\{j:M_{ij}=1\}$, and we call $i$ \emph{absolute}
if $M_{ii}=1$.
\end{definition}

In the language of incidence geometry, a packing is the incidence matrix of a
partial linear space together with a polarity. The set $\cM_r(q)$ consists of the
packings of order $N+r$ in which every row has $k$ ones. Let $M\in\cM_r(q)$, let
$J$ be the all-ones matrix and $\one$ the all-ones vector, and put
\begin{equation}\label{eq:missing}
 B=J+qI-M^2 .
\end{equation}
The entry of $M^2$ in position $(i,j)$ is $|M_i\cap M_j|$. Hence the diagonal of
$B$ is zero, and for $i\ne j$ the entry $B_{ij}$ is one if the rows $i$ and $j$ are
disjoint, and zero otherwise. Since $N+q=k^2$, the row sums of $B$ are
$N+r+q-k^2=r$. So every row of $M$ is disjoint from exactly $r$ other rows, and $B$
is the adjacency matrix of an $r$-regular graph. We write $B_i$ for the set of all
$j$ with $B_{ij}=1$. The matrix $M$ commutes with $J$, and therefore also with $B$.

For $r=0$ we have $B=0$ and $M^2=J+qI$, that is, any two distinct rows have exactly
one common one. By symmetry, any two distinct indices lie in exactly one common row.
For $q\ge2$ the rows are then the lines of a projective plane of order $q$, and
$i\mapsto M_i$ is a polarity. Conversely, every polarity of a projective plane of
order $q$ gives such a matrix when each line is indexed by the point that corresponds
to it. So the graphs $\off$ with $M\in\cM_0(q)$ are the polarity graphs of order $q$,
and the absolute indices are the absolute points. The graph determines the matrix,
because $M_{ii}=k-\sum_{j\ne i}M_{ij}$.

Common ones of two rows become common neighbours in $\off$, with one exception. Let
$i\ne j$ and let $w$ be a common element of $M_i$ and $M_j$. If $w$ differs from $i$
and $j$, it is a common neighbour of $i$ and $j$ in $\off$. If $w=i$, then
$M_{ii}=M_{ij}=1$. So the pair $i,j$ is an edge with an absolute end in the
exceptional case. We shall often use the following consequences.
\begin{itemize}
\item Two absolute indices are never adjacent in $\off$, and two neighbours of an
absolute index are never adjacent. Indeed, if $i$ is absolute and $j$ is a neighbour
of $i$, then $M_i\cap M_j=\{i\}$. So $j$ is not absolute, and no neighbour of $i$
lies in $M_j$.
\item In a polarity graph two distinct nonadjacent vertices have exactly one common
neighbour. Two adjacent vertices have one common neighbour if neither of them is
absolute, and none otherwise.
\end{itemize}

In the following sections we compute traces on eigenspaces of $B$, where $M^2$ acts
as a scalar. The next observation shows what the trace of $M$ can be.

\begin{lemma}[Square roots of scalar matrices]\label{lem:nonsquare}
Let $F$ be a field of characteristic zero, let $W$ be a vector space of finite
dimension over $F$, and let $T:W\to W$ be a linear map with $T^2=bI$, where $b\in F$
and $b\ne0$.
\begin{enumerate}
\item[\textup{(i)}] If $b$ is not a square in $F$, then $\dim W$ is even and
$\tr T=0$.
\item[\textup{(ii)}] If $b=d^2$ with $d\in F$, then $\tr T=ud$ for an integer $u$
with $u\equiv\dim W\pmod2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The rule $(x+y\sqrt b)w=xw+yTw$ makes $W$ a vector space over $F(\sqrt b)$. If
$w_1,\dots,w_m$ is a basis over this field, then $w_1,Tw_1,\dots,w_m,Tw_m$ is a basis
over $F$. Since $T$ maps $w_i$ to $Tw_i$ and $Tw_i$ to $bw_i$, all diagonal entries of
$T$ in this basis are zero.

(ii) The space $W$ is the direct sum of the eigenspaces of $T$ for $d$ and $-d$. If
$m_1$ and $m_2$ are their dimensions, then $\tr T=(m_1-m_2)d$ and
$m_1-m_2\equiv m_1+m_2\pmod2$.
\end{proof}

\subsection{Counting absolute indices}\label{sec:absolute}

Let $M\in\cM_r(q)$. We write $\ell=\tr M$ for the number of absolute indices, $a_i$
for the number of absolute indices in $M_i$, and
\[
 t_i=(MB)_{ii}=|M_i\cap B_i|
\]
for the number of elements of $M_i$ whose rows are disjoint from row $i$. So
$0\le t_i\le r$ and $\sum_it_i=\tr(MB)$. These letters keep their meaning in
Sections~\ref{sec:trace} and~\ref{sec:two} and in Appendix~\ref{app:even}.

The diagonal entry $(M^3)_{ii}$ is the number of ones of $M$ in $M_i\times M_i$. The
ones outside the diagonal come in symmetric pairs, and so this number is congruent
to $a_i$ modulo two. On the other hand $M^3=M(J+qI-B)$. Therefore
\begin{equation}\label{eq:parity}
 a_i\equiv k+qM_{ii}-t_i\pmod2 .
\end{equation}
Every absolute index lies in $k$ rows, and two different ones lie together in at most
one row. This gives
\[
 \sum_ia_i=k\ell,\qquad\sum_ia_i(a_i-1)\le\ell(\ell-1).
\]
If $q$ is odd, then $2a_i\le a_i^2+M_{ii}+t_i$ for every $i$. This is clear for
$a_i\ne1$. For $a_i=1$ the number $M_{ii}+t_i$ is odd by \eqref{eq:parity}, and hence
it is positive. Summing over $i$ we obtain
\begin{equation}\label{eq:oddloops}
 \ell(k-\ell)\le\tr(MB)\qquad(q\text{ odd}).
\end{equation}

For $r=0$ these formulas give a classical theorem on the number of absolute points.
We include the short proof, because its two counting arguments return in
Sections~\ref{sec:trace} and~\ref{sec:two}.

\begin{lemma}[Baer {\cite{baer}}]\label{lem:zero}
Let $q\ge2$ be an integer and let $M\in\cM_0(q)$. Then $\tr M\ge q+1$, the number
$(\tr M-q-1)/\sqrt q$ is an integer, and
\[
 e(\off)=E-\frac{\tr M-q-1}2 .
\]
In particular, a polarity graph of order $q$ has at most $E$ edges, with equality if
and only if it has exactly $q+1$ absolute points. If $q$ is not a square, then every
polarity graph of order $q$ has exactly $q+1$ absolute points.
\end{lemma}
\begin{proof}
We have $M^2=qI$ on the space orthogonal to $\one$, and the trace of $M$ on this space
is $\ell-k$. By Lemma~\ref{lem:nonsquare} over $\Q$, this number is zero if $q$ is not
a square, and a multiple of $\sqrt q$ if $q$ is a square. We show that $\ell\ge k$.

The number $\ell$ is not zero. This is clear if $q$ is not a square. If $q=d^2$ with
$d\ge2$, then $d$ divides $\ell-k$ but not $k=d^2+1$. If $q$ is odd, \eqref{eq:oddloops}
reads $\ell(k-\ell)\le0$, and so $\ell\ge k$. If $q$ is even, all $a_i$ are odd by
\eqref{eq:parity}, and hence $k\ell=\sum_ia_i\ge N>k(k-1)$. Again $\ell\ge k$.

The formula for $e(\off)$ is \eqref{eq:trcount} for $r=0$, and the remaining statements
follow from it.
\end{proof}

For every prime power the minimal number of absolute points is attained. The
construction is classical \cite{ers,brown}. We describe it in affine coordinates, in
which the absolute points are easy to count.

\begin{lemma}[Polarity graphs over finite fields]\label{lem:field}
For every prime power $q\ge2$ there is a polarity graph of order $q$ with exactly
$q+1$ absolute points.
\end{lemma}
\begin{proof}
Take as indices the $q^2$ pairs $(x,y)\in\F_q^2$, further elements $\infty_x$ for
$x\in\F_q$, and one element $o$. We define a symmetric relation by
\[
 (x,y)\sim(z,t)\iff y+t=xz,\qquad (x,y)\sim\infty_x,\qquad
 \infty_x\sim o,\qquad o\sim o,
\]
and by no further pairs. Let $M$ be its matrix. Every row has $q+1$ ones. We check that
two distinct rows have at most one common one. If $(z,t)$ is common to the rows of
$(x,y)$ and $(x',y')$, then $(x-x')z=y-y'$. For $x\ne x'$ this determines $z$ and then
$t$, and the two rows have no further common one. For $x=x'$ and $y\ne y'$ there is no
such $(z,t)$, and $\infty_x$ is the only common one. The rows of $(x,y)$ and
$\infty_u$ have only $(u,xu-y)$ in common, those of $(x,y)$ and $o$ only $\infty_x$.
Two rows among those of $o$ and the elements $\infty_x$ have only $o$ in common. So
$M\in\cM_0(q)$.

The pair $(x,y)$ is absolute if and only if $2y=x^2$. For odd $q$ this equation has one
solution $y$ for every $x$. For even $q$ it says that $x=0$. In both cases there are $q$
solutions. Together with $o$ we obtain $q+1$ absolute points.
\end{proof}

\subsection{Paths of length three}\label{sec:paths}

An edge added to a graph without four-cycles creates a four-cycle as soon as its ends
are joined by a path of length three. In the graphs $\off$ there are many such paths,
and they survive small changes of the graph. For polarity graphs the following fact is
due to He, Ma and Yang \cite[Lemma~2.8]{hmy4}. We need it also when there are extra rows
and when some vertices have been deleted.

\begin{lemma}[Paths of length three]\label{lem:paths}
Let $q\ge2$, $r\ge0$ and $j\ge0$ be integers, let $M\in\cM_r(q)$, and let $P$ be a graph obtained
from $\off$ by deleting $j$ vertices. Any two distinct nonadjacent vertices of $P$ are joined in $P$
by at least $q-r-1-2j$ pairwise edge-disjoint paths of length three.
\end{lemma}
\begin{proof}
Let $u$ and $v$ be distinct nonadjacent vertices of $P$. We first work in $\off$, where
$v$ has at least $q$ neighbours. Let $a$ be one of them. For all but at most $r$ choices of
$a$ the rows $a$ and $u$ have a common element $b$. If $b=a$ or $b=u$, then $a\in M_u$.
Since $a\in M_v$ as well, this happens for at most one $a$, which we discard. Moreover
$b\ne v$, because $v\notin M_u$. So we obtain at least $q-r-1$ paths with the vertices
$u,b,a,v$ in this order.

These paths are pairwise edge-disjoint. Different vertices $a$ give different $b$, since
otherwise $b$ and $v$ would have two common neighbours. So two of the paths have different
first edges and different last edges. The first edges contain $u$ but not $v$, the last ones
contain $v$ but not $u$, and the middle ones contain neither of them. If two middle edges
coincide, then they are traversed in opposite directions, and both ends are common
neighbours of $u$ and $v$. This is impossible.

Now we delete the $j$ vertices. Each of them occurs on at most one of the paths as $b$ and
on at most one as $a$. So at most $2j$ paths are lost.
\end{proof}

We use the lemma in the following form. It also shows that the larger graph can be
recognized from a subgraph that misses fewer than about $q$ edges.

\begin{corollary}[Recovery from paths]\label{cor:forced}
Let $q\ge2$, $r\ge0$ and $j\ge0$ be integers, let $M\in\cM_r(q)$, let $P$ be a graph obtained from
$\off$ by deleting $j$ vertices, and let $H$ be a spanning subgraph of $P$ such that at most
$q-r-2-2j$ edges of $P$ are missing in $H$. Then two distinct vertices are adjacent in $P$ if and
only if $H$ contains no path of length three between them. Every graph without a four-cycle that
has the same vertices as $H$ and contains $H$ is a subgraph of $P$.
\end{corollary}
\begin{proof}
If $u$ and $v$ are adjacent in $P$, then a path of length three between them would form a
four-cycle in $P$ together with the edge $uv$. If they are not adjacent, $P$ contains at
least $q-r-1-2j$ edge-disjoint paths of length three between them, and at least one of them
lies in $H$. This proves the first statement. If a graph that contains $H$ has an edge $uv$
outside $P$, then such a path and the edge $uv$ form a four-cycle.
\end{proof}

\section{One extra row: the trace}\label{sec:trace}

Let $M\in\cM_1(q)$. Every row is disjoint from exactly one other row, so the graph
$B$ is a perfect matching. We show that this alone determines the trace of $M$. The
squares of $M$ on the two eigenspaces of $B$ lead to the condition that $q-1$ is a
square. They leave the sign and the size of $\tr M-k$ open. The sign follows by
counting absolute indices, and the size from a commutator that is invertible modulo
two. Remark~\ref{rem:payne} describes which parts of the result were known.

\begin{theorem}[The trace for one extra row]\label{thm:trace}
Let $q\ge100$ be an integer and let $M\in\cM_1(q)$. So $M$ is a symmetric zero--one
matrix of order $q^2+q+2$ with $q+1$ ones in every row, and any two distinct rows have
at most one common one. Then $q=s^2+1$ for an integer $s\ge10$, and $\tr M=q+1+s$.
\end{theorem}
\begin{proof}
Put $n=\frac12(q^2+q+2)$ and number the indices from $1$ to $2n$ so that the rows $i$
and $n+i$ are disjoint for $1\le i\le n$. Since $M$ is symmetric and commutes with $B$,
it has the form
\[
 M=\begin{pmatrix}U&V\\V&U\end{pmatrix}
\]
with symmetric zero--one matrices $U$ and $V$ of order $n$. From now on $J$ and $\one$ have
order $n$. Equation \eqref{eq:missing} says that $U^2+V^2=J+qI$ and $UV+VU=J-I$. For
$A=U+V$ and $A'=U-V$ this means
\begin{equation}\label{eq:twoblocks}
 A^2=(q-1)I+2J,\qquad A'^2=(q+1)I .
\end{equation}
Let $\ell=\tr M=2\tr U$ and $\ell'=\tr(MB)=2\tr V$. The row sums of $A$ are $k$. So on the
space orthogonal to $\one$, which has dimension $n-1$, the square of $A$ is $(q-1)I$ and the
trace of $A$ is $\frac12(\ell+\ell')-k$. The trace of $A'$ is $\frac12(\ell-\ell')$.

The matrix $MB$ arises from $M$ by interchanging $U$ and $V$. Since $(MB)^2=M^2$, it also
belongs to $\cM_1(q)$ and has the same matrix $B$. Replacing $M$ by $MB$ interchanges $\ell$
and $\ell'$.

\paragraph{The number $q-1$ is a square.}
Suppose that it is not. By Lemma~\ref{lem:nonsquare}, applied to $A$ on the space orthogonal
to $\one$, the number $n-1$ is even and $\ell+\ell'=2k$. So $n$ is odd. The same lemma, applied
to $A'$, shows that $q+1=d^2$ for an integer $d\ge11$ and that
\[
 \ell-k=\tfrac12(\ell-\ell')=ud\qquad\text{with $u$ odd.}
\]
Hence $|\ell-k|\ge11$. On the other hand, we claim that $\ell\ge k-2$. The claim applies to $MB$
as well and gives $\ell'\ge k-2$. With $\ell+\ell'=2k$ we obtain $|\ell-k|\le2$, a contradiction.

To prove the claim, let first $q$ be even. By \eqref{eq:parity} the numbers $a_i+t_i$ are odd,
and so they are positive. Summing over all $i$ we get
\[
 k^2-k+2=N+1\le k\ell+\ell'=(k-1)\ell+2k ,
\]
that is, $(k-1)\ell\ge(k-1)(k-2)$. Now let $q$ be odd. If $\ell=0$, then \eqref{eq:parity} shows
that every $t_i$ is even. As $t_i\le1$, all $t_i$ vanish and $\ell'=0$, which is impossible. So
$\ell>0$. Since $d$ divides both $\ell-k$ and $k=d^2$, it divides $\ell$, and hence $\ell\ge11$. By
\eqref{eq:oddloops} we have $\ell(k-\ell)\le\ell'=2k-\ell$, or $\ell(k+1-\ell)\le2k$. For
$3\le\ell\le k-3$ the left side would be at least $3(k-2)$, which is greater than $2k$. Hence
$\ell\ge k-2$.

\paragraph{The sign of $\ell-k$.}
Now $q-1=s^2$ with $s\ge10$. The number $q+1=s^2+2$ is not a square. By
Lemma~\ref{lem:nonsquare}, applied to $A'$, the number $n$ is even and $\ell=\ell'$. So the trace of
$A$ on the space orthogonal to $\one$ is $\ell-k$, and the dimension $n-1$ of this space is odd. The
lemma, applied to $A$ on this space, gives
\[
 \ell-k=us\qquad\text{with $u$ odd.}
\]
We show that $\ell\ge k-1$, which implies $u\ge1$. For even $q$ the numbers $a_i+t_i$ are positive as
before. Hence $k^2-k+2\le(k+1)\ell$ and $\ell>k-2$. For odd $q$ we have $\ell\ne0$, because $s$ divides
$\ell-k$ but not $k=s^2+2$. So \eqref{eq:oddloops}, which now reads $\ell(k-\ell)\le\ell$, gives
$\ell\ge k-1$.

\paragraph{The size of $\ell-k$.}
We insert $A'=A-2V$ into the second equation in \eqref{eq:twoblocks} and use the first one. This
gives
\[
 AV+VA=J-I+2V^2 .
\]
Hence the commutator $Y=AV-VA$ satisfies $Y=J-I+2V^2-2VA\equiv J+I\pmod2$. Since $n$ is even,
$(J+I)^2\equiv I\pmod2$. So $\det Y$ is odd, and $Y$ is invertible over the real numbers.

Let $\mathcal L\subseteq\mathbb R^n$ be the eigenspace of $A$ for the eigenvalue $s$. It is
orthogonal to $\one$, because $A\one=k\one$ and $k\ne s$. On the space orthogonal to $\one$ the
eigenvalues of $A$ are $s$ and $-s$, and the trace is $us$. Therefore
$\dim\mathcal L=\frac12(n-1+u)$. For $x,y\in\mathcal L$ we have
\[
 x^{\mathsf T}Yy=(Ax)^{\mathsf T}Vy-x^{\mathsf T}V(Ay)
 =s\,x^{\mathsf T}Vy-s\,x^{\mathsf T}Vy=0 .
\]
So $Y$ maps $\mathcal L$ injectively into the orthogonal complement of $\mathcal L$. It follows that
$2\dim\mathcal L\le n$, that is, $u\le1$. Hence $u=1$ and $\ell=k+s$.
\end{proof}

By \eqref{eq:trcount} the trace determines the number of edges of $\off$. All matrices in $\cM_1(q)$
give the same number, and it lies far above $E+2$.

\begin{corollary}[Edges and degrees for one extra row]\label{cor:onecount}
Let $q\ge100$ be an integer, let $M\in\cM_1(q)$, and write $q-1=s^2$ with $s>0$ as in
Theorem~\ref{thm:trace}. Then
\[
 e(\off)=E+\frac{q+1-s}2>E+2 ,
\]
and $\off$ has exactly $q+1+s$ vertices of degree $q$, all other vertices having degree $q+1$.
Moreover, $q$ is not a square.
\end{corollary}
\begin{proof}
The formula is \eqref{eq:trcount} with $r=1$ and $\tr M=k+s$. The inequality holds because
$q+1-s=s(s-1)+2>4$. A vertex $i$ of $\off$ has degree $k-M_{ii}$, which gives the degrees. Finally
$s^2<s^2+1<(s+1)^2$.
\end{proof}

\begin{remark}[Earlier results]\label{rem:payne}
Parts of Theorem~\ref{thm:trace} were known. Let $M$ be the incidence matrix of a regular antipodal
plane of order $q$ (see Section~\ref{sec:one}), symmetric or not. The pairs of disjoint rows are the
groups of a group divisible design with $\frac12(q^2+q+2)$ groups of size two. By a theorem of Bose and
Connor \cite[Theorem~9]{boseconnor} the number $q-1$ is a square if the number of groups is even, that
is, if $q\equiv1,2\pmod4$, and $q+1$ is a square if the number of groups is odd. Payne derived both
conditions from the determinant of $M$ \cite[p.~277]{payne}. For symmetric $M$ he also found conditions
on the trace \cite[p.~278]{payne}. If $q-1$ is a square, then $\tr(MB)=\tr M$, and $\sqrt{q-1}$ divides
$\tr M-2$. If $q+1$ is a square, then $\tr M+\tr(MB)=2(q+1)$, and $\sqrt{q+1}$ divides $\tr M$. The two
relations between the traces also belong to the general theory of divisible design graphs with loops
\cite[Corollaries~3.22 and~3.23(b)]{bdg}. For symmetric $M$ and $q\ge100$, Theorem~\ref{thm:trace} excludes
the second case and determines $\tr M$ in the first one.

For $q\equiv1\pmod8$ the theorem of Bose and Connor says in addition that no prime $p\equiv3\pmod4$
occurs to an odd power in $q+1$ (see also \cite[Theorem~5.2]{payne} and \cite[Theorem~2.6]{abw}). This
excludes the primes $257=16^2+1$ and $401=20^2+1$, since $258=2\cdot3\cdot43$ and $402=2\cdot3\cdot67$.
It says nothing about $17$, where $q+1=2\cdot3^2$, nor about primes $q\equiv5\pmod8$ such as $37$, $101$
and $197$.
\end{remark}

\section{Two extra rows}\label{sec:two}

Let $M\in\cM_2(q)$. Every row is now disjoint from exactly two others, so $B$ is the adjacency
matrix of a disjoint union of cycles of length at least three. We choose a direction on every
cycle. For an integer $g$ we write $i+g$ for the index that is reached from $i$ after $g$ steps in
this direction, or after $|g|$ steps backwards if $g<0$. Let $S$ be the permutation matrix with
$S_{i,i+1}=1$ for all $i$. Then $B=S+S^{-1}$. Let $p_0=2$, $p_1=x$ and $p_{g+1}=xp_g-p_{g-1}$ for
$g\ge1$. These polynomials have integer coefficients and satisfy
\begin{equation}\label{eq:chebyshev}
 p_g(B)=S^g+S^{-g},\qquad p_g(z+z^{-1})=z^g+z^{-g}
\end{equation}
for every nonzero element $z$ of a field. Hence $S^g+S^{-g}$ commutes with $M$ for every $g$. For
$g=1$ this says that
\begin{equation}\label{eq:wave}
 M_{i,j+1}+M_{i,j-1}=M_{i+1,j}+M_{i-1,j}\qquad\text{for all }i,j .
\end{equation}
The numbers $t_i$ of Section~\ref{sec:absolute} are now $t_i=M_{i,i+1}+M_{i,i-1}$.

\begin{proposition}[The trace for two extra rows]\label{prop:two}
Let $q$ be an even integer with $q\ge4$ or an odd integer with $q\ge13$, and let $M\in\cM_2(q)$. So
$M$ is a symmetric zero--one matrix of order $q^2+q+3$ with $q+1$ ones in every row, and any two
distinct rows have at most one common one. Then $\tr M\ge q+1$.
\end{proposition}

By \eqref{eq:trcount} the graph $\off$ then has at most $E+k$ edges. All its degrees are at least $q$.
So if we delete a vertex, there remain $N+1$ vertices and at most $E+1$ edges. This is the reason why
two extra rows do not lead to extremal graphs. Some lower bound on $q$ is necessary. For $q=2$ there is
a matrix with trace one (Appendix~\ref{app:even}), and for $q=3$ there is one with trace zero. It is the
adjacency matrix of the line graph of the Petersen graph, which has $15$ vertices, is $4$-regular and
contains no four-cycle.

The proof distinguishes whether $B$ has a cycle of even length or not. If it does, then half a turn along
the cycles commutes with $M$, and counting fixed points shows that $q-2$ is a square
(Section~\ref{sec:evencycles}). If all cycles are odd, we can follow the entries of $M$ along a cycle
until they reach the diagonal, and we obtain upper bounds in terms of $\tr M$
(Section~\ref{sec:oddcycles}). We combine this with the eigenvalues of $B$ for odd $q$
(Section~\ref{sec:oddorders}) and with a count of absolute indices for even $q$
(Section~\ref{sec:evenorders}). The even orders $q=a^2+2$ need a further argument, which is given in
Appendix~\ref{app:even}. None of them is a prime power for $q>2$, so Theorem~\ref{thm:main} does not
depend on it.

\subsection{Cycles of even length}\label{sec:evencycles}

The idea of turning all cycles by half of their length is due to Yu \cite[pp.~2--4]{yu1}. For regular graphs
without a four-cycle, that is, for matrices with trace zero, it gave the condition that $q-2$ is a square, and the
fixed vertices were shown to induce a smaller regular graph of the same kind. Gu \cite[Lemma~2 and p.~3]{gu} used
the same turn for incidence matrices that need not be symmetric. This includes symmetric matrices with absolute
indices. We give a direct proof in the symmetric case.

\begin{lemma}[Half a turn]\label{lem:turn}
Let $q\ge2$ be an integer with $q\ne3$, let $M\in\cM_2(q)$, and let $B$ be the graph in which two indices
are adjacent if their rows in $M$ are disjoint. Suppose that $B$ has a cycle of even length, and let $L$ be the
least common multiple of the lengths of its cycles. We write $i+L/2$ for the index that is reached from $i$ after
$L/2$ steps along its cycle, in either direction, and $F$ for the set of all indices $i$ with $i+L/2=i$. Then
$M_{i+L/2,\,j+L/2}=M_{ij}$ for all $i$ and $j$. Moreover, $q-2=a^2$ for an integer $a\ge0$, and the following
statements hold.
\begin{enumerate}
\item[\textup{(i)}] The set $F$ is a union of cycles of $B$. A cycle of length $m$ is contained in $F$ if and
only if $m$ divides $L/2$. In particular, $F$ contains all cycles of odd length.
\item[\textup{(ii)}] We have $|F|=q+1+a$. If $x\notin F$, then $|M_x\cap F|=1$. If $i\in F$, then
$|M_i\cap F|=a+1$.
\item[\textup{(iii)}] Let $M_F$ be the submatrix of $M$ with rows and columns in $F$. Then $M_F\in\cM_2(a)$, and
two rows of $M_F$ are disjoint if and only if the corresponding rows of $M$ are disjoint. Here $\cM_2(0)$ is the
set of symmetric permutation matrices of order three.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\tau$ be the permutation $i\mapsto i+L/2$. Since $S^L=I$, we have $S^{L/2}+S^{-L/2}=2S^{L/2}$. So
$S^{L/2}$ commutes with $M$, that is, $M_{\tau i,\tau j}=M_{ij}$ for all $i$ and $j$. This is the first claim.

Let $m$ be the length of a cycle. If $m$ divides $L/2$, then $\tau$ fixes all elements of the cycle. Otherwise $m$
is even, and $\tau$ interchanges opposite elements of the cycle, which are not adjacent in $B$ because $m\ge4$.
This proves (i). Since $L$ is the least common multiple of the lengths, there are indices outside $F$.

Let $x\notin F$. The rows $x$ and $\tau x$ are different and not disjoint, so they have exactly one common index.
It is fixed by $\tau$, because $\tau$ interchanges the two rows. Conversely, every element of $M_x\cap F$ is fixed
by $\tau$ and therefore lies in $M_{\tau x}$. This shows that
\begin{equation}\label{eq:onefixed}
 |M_x\cap F|=1\qquad(x\notin F).
\end{equation}

Next we show that no row $M_i$ with $i\in F$ is contained in $F$. Suppose that $M_i\subseteq F$, and let
$x\notin F$. Since $MB=BM$, we have $|M_x\cap B_i|=|B_x\cap M_i|$, and this number is zero, because $B_x$ lies outside
$F$. So $i+1\notin M_x$. As this holds for all $x\notin F$, the row $M_{i+1}$ is contained in $F$, too. Now fix one
index $x\notin F$. It is adjacent in $B$ neither to $i$ nor to $i+1$. So $M_x$ has a common element with $M_i$ and a
common element with $M_{i+1}$. Both lie in $F$, and by \eqref{eq:onefixed} they are equal. But the rows $i$ and
$i+1$ are disjoint, a contradiction.

Put $f=|F|$. By \eqref{eq:onefixed} the set $F$ is not empty, because there are indices outside $F$. Let $i\in F$
and choose $x\in M_i\setminus F$. Then $M_x\cap F=\{i\}$. Each of the $f$ rows $M_j$ with
$j\in F$ has exactly one common element with $M_x$. The element $i$ lies in $|M_i\cap F|$ of these rows. Each of the
other $q$ elements of $M_x$ lies outside $F$, and hence in exactly one of these rows by \eqref{eq:onefixed}. Therefore
$|M_i\cap F|=f-q$ for every $i\in F$. We now count the pairs $(i,x)$ with $i\in F$, $x\notin F$ and $x\in M_i$ in two
ways and obtain
\[
 f\bigl(k-(f-q)\bigr)=N+2-f ,
\]
which is the same as $(f-k)^2=k^2-N-2=q-2$. So $q-2=a^2$ with an integer $a\ge0$, and $f=k\pm a$. Here
$f-k=|M_i\cap F|-1\ge-1$, and $a\ne1$ because $q\ne3$. Hence $f=k+a$ and $|M_i\cap F|=a+1$. This proves (ii).

Two different rows $i,j\in F$ are mapped to themselves by $\tau$. If they have a common index, then it is unique, so
it is fixed by $\tau$ and lies in $F$. This proves the last statement in (iii). The matrix $M_F$ has order
$q+1+a=a^2+a+3$ and row sums $a+1$. So it belongs to $\cM_2(a)$.
\end{proof}

\subsection{Cycles of odd length}\label{sec:oddcycles}

Now let all cycles have odd length. Consider how the entry $M_{i,i+g}$ changes when $i$ is replaced by $i+1$. By
\eqref{eq:wave} this change is the same for $g$ and for $g-2$, up to a shift of $i$. Since the cycles are odd, steps of
length two lead from every position in a cycle to the diagonal. We use this to compare two quantities with the trace. The
first one will be needed for even $q$, the second one for odd $q$. For matrices with trace zero the second comparison goes
back to Yu \cite[p.~5]{yu2}.

\begin{lemma}[Following the entries to the diagonal]\label{lem:oddcycles}
Let $q\ge2$ be an integer and let $M\in\cM_2(q)$. Suppose that all cycles of the graph $B$ of pairs of disjoint rows
have odd length, let $L$ be the least common multiple of these lengths, and put $u=(L+1)/2$. As before, $i+g$ is the
index that is reached from $i$ after $g$ steps along its cycle in a fixed direction.
\begin{enumerate}
\item[\textup{(i)}] There are at most $2\tr M$ indices $i$ for which exactly one of the entries $M_{i,i+1}$ and
$M_{i,i-1}$ is one.
\item[\textup{(ii)}] We have $\sum_iM_{i,i+u}\le\tr M$.
\end{enumerate}
\end{lemma}
\begin{proof}
For integers $g$ put $\delta_g(i)=M_{i+1,i+g+1}-M_{i,i+g}$. Equation \eqref{eq:wave} for the row $i+1$ and the column
$i+g+1$ says that
\begin{equation}\label{eq:shift}
 \delta_{g+1}(i)=\delta_{g-1}(i+1).
\end{equation}

(i) The condition on $i$ means that $\delta_{-1}(i)=M_{i+1,i}-M_{i,i-1}$ is not zero. Since $L=2u-1$, we
have $\delta_L(i)=\delta_{-1}(i+u)$ by \eqref{eq:shift}. On the other hand, $\delta_L(i)=M_{i+1,i+1}-M_{ii}$. So if
$\delta_{-1}(i+u)\ne0$, then exactly one of the indices $i$ and $i+1$ is absolute. In this way every absolute index
is obtained from at most two indices $i+u$. This proves (i).

(ii) We show that for every cycle the sum of $M_{i,i+u}$ over its elements $i$ is at most the sum of $M_{ii}$. Let $m$ be
the length of the cycle, and choose $g\ge0$ with $2g\equiv u\pmod m$. By \eqref{eq:shift} we have
$\delta_{2g}(i)=\delta_0(i+g)$, that is,
\[
 M_{i+1,i+1+u}-M_{i,i+u}=M_{i+g+1,i+g+1}-M_{i+g,i+g} .
\]
Hence the difference $M_{i,i+u}-M_{i+g,i+g}$ has the same value $\delta$ for all $i$ in the cycle. If $\delta=1$, then
$M_{i,i+u}=1$ for all these $i$. Since $2u=L+1\equiv1\pmod m$, the index $i+u$ would then belong to both $M_i$ and
$M_{i+2u}=M_{i+1}$, but these rows are disjoint. So $\delta\le0$, and the claim follows by summation over the cycle.
\end{proof}

\subsection{Odd orders}\label{sec:oddorders}

For odd $q$ we compute the trace of $M$ on the eigenspaces of $B$. On the eigenvectors for $\lambda$ that are orthogonal
to $\one$, the matrix $M^2$ acts as multiplication by $q-\lambda$. By Lemma~\ref{lem:nonsquare} they can contribute to
the trace of $M$ only if $q-\lambda$ is a square in the field $\Q(\lambda)$. The eigenvalues of a union of cycles are
the numbers $\zeta+\zeta^{-1}$, where $\zeta$ is a root of unity whose order divides the length of a cycle. The next
lemma shows that almost none of them satisfies the condition. The same list of exceptions was found by Yu
\cite[(2), pp.~2--3]{yu2}. We give a self-contained proof in Section~\ref{sec:squares}.

\begin{lemma}[Squares from roots of unity]\label{lem:oddroot}
Let $q\ge3$ be an odd integer, let $\zeta$ be a root of unity and put $\lambda=\zeta+\zeta^{-1}$. If $q-\lambda$ is a
square in the field $\Q(\lambda)$, then $\lambda\in\{-2,-1,0,1,2\}$ and $q-\lambda$ is the square of an integer.
\end{lemma}

\begin{proposition}[Two extra rows, odd order]\label{prop:oddtrace}
Let $q\ge13$ be an odd integer and let $M\in\cM_2(q)$. Then $\tr M\ge q+1$.
\end{proposition}
\begin{proof}
For an eigenvalue $\lambda$ of $B$ let $W_\lambda$ be the space of all eigenvectors for $\lambda$ that are orthogonal
to $\one$, together with zero, and let $\theta_\lambda$ be the trace of $M$ on $W_\lambda$. Since $B\one=2\one$ and
$M\one=k\one$, every polynomial $p$ satisfies
\begin{equation}\label{eq:traces}
 \tr\bigl(Mp(B)\bigr)=p(2)k+\sum_\lambda p(\lambda)\theta_\lambda ,
\end{equation}
where $\lambda$ runs through the eigenvalues of $B$.
The space $W_\lambda$ has a basis with coordinates in $\Q(\lambda)$, and $M^2=(q-\lambda)I$ on it by
\eqref{eq:missing}. If $\theta_\lambda\ne0$, then $q-\lambda$ is a square in $\Q(\lambda)$ by
Lemma~\ref{lem:nonsquare}. So Lemma~\ref{lem:oddroot} gives $\lambda\in\{-2,-1,0,1,2\}$ and $q-\lambda=d^2$ with an
integer $d>0$, and $d$ divides $\theta_\lambda$. Two different squares greater than one differ by at least five. So at
most one of the numbers $q-2,\dots,q+2$ is a square, and at most one of the numbers $\theta_\lambda$ is different from
zero.

\paragraph{The number $q-2$ is a square.}
Let $q-2=a^2$. Then $a$ is odd and $a\ge5$. Only $\theta_2$ can be different from zero, and \eqref{eq:traces} with
$p=1$ and $p=x$ gives
\[
 \ell=k+\theta_2,\qquad\tr(MB)=2k+2\theta_2=2\ell .
\]
Moreover, $a$ divides $\theta_2=\ell-k$. If $\ell=0$, then $a$ would divide $k=a^2+3$, which is impossible for $a\ge5$.
So $\ell>0$, and \eqref{eq:oddloops} gives $\ell(k-\ell)\le2\ell$. Hence $k-\ell\le2<a$. As $a$ divides $k-\ell$, it
follows that $\ell\ge k$.

\paragraph{The number $q-2$ is not a square.}
By Lemma~\ref{lem:turn} all cycles of $B$ have odd length. The numbers $-2$, $0$ and $1$ are not eigenvalues of $B$,
since they come from roots of unity of order two, four and six. Also $\theta_2=0$, since $q-2$ is not a square. So only
$\theta=\theta_{-1}$ can be different from zero, and $\ell=k+\theta$. Suppose that $\theta\ne0$. Then $-1$ is an
eigenvalue of $B$, and three divides the length of some cycle. So three divides $L$ in the notation of
Lemma~\ref{lem:oddcycles}, and $u=(L+1)/2$ satisfies $2u\equiv1$, or $u\equiv2\pmod3$. By \eqref{eq:chebyshev} we have
$S^u+S^{-u}=p_u(B)$, where $p_u(2)=2$ and $p_u(-1)=\omega^2+\omega^{-2}=-1$ for a root of unity $\omega$ of order three.
Now \eqref{eq:traces} and Lemma~\ref{lem:oddcycles}(ii) give
\[
 2k-\theta=\tr\bigl(M(S^u+S^{-u})\bigr)=2\sum_iM_{i,i+u}\le2\ell=2k+2\theta .
\]
Hence $\theta\ge0$ and $\ell\ge k$.
\end{proof}

In particular, the trace is never zero. This explains why no condition on $q+1$ remains in our results, although the
eigenvalue $-1$ of $B$ leads to the number $q+1$. In terms of graphs we obtain the following result of Yu
\cite[Theorem~1]{yu2}. There it is stated as the bound $R(C_4,K_{1,q^2+2})\le q^2+q+3$ for the Ramsey number of a
four-cycle and a star. In other words, every graph on $N+2$ vertices without a four-cycle has a vertex of degree at most
$q$. This is the same statement, because a graph of this kind with all degrees at least $q+1$ is regular. Indeed, the
neighbours of a vertex $v$ of degree $D$ then have at least $Dq$ neighbours other than $v$, and these are distinct. So
$Dq\le N+1$, and $D=q+1$.

\begin{proposition}[Regular graphs on $N+2$ vertices]\label{prop:zerotrace}
Let $q\ge13$ be an integer. There is no $(q+1)$-regular graph on $q^2+q+3$ vertices without a four-cycle.
\end{proposition}
\begin{proof}
For even $q$ the number of vertices and the degree would both be odd. For odd $q$ the adjacency matrix of such a graph
would be a matrix in $\cM_2(q)$ with trace zero, contrary to Proposition~\ref{prop:oddtrace}.
\end{proof}

\subsection{Even orders}\label{sec:evenorders}

For even $q>2$ for which $q-2$ is not a square, Howe, Huffman, Kohlmeyer and Kruer \cite[Proposition~9.3]{hhkk} proved
that $\tr M\ge q-3$ for all $M\in\cM_2(q)$. Their proof also counts changes along the cycles of $B$. We need the bound
$q+1$.

We count absolute indices. By \eqref{eq:parity} the number $a_i$ of absolute indices in $M_i$ is odd for even $q$, unless
$t_i=1$. So the trace is large if there are few indices with $t_i=1$. The next lemma makes this precise. We shall use it
twice, here and in Appendix~\ref{app:even}.

\begin{lemma}[Counting absolute indices for even order]\label{lem:evencount}
Let $q\ge2$ be an even integer and let $M\in\cM_2(q)$. Let $t_i$ be the number of elements of $M_i$ whose rows are
disjoint from row $i$. If there are at most $2\tr M$ indices $i$ with $t_i=1$, then $\tr M\ge q+1$.
\end{lemma}
\begin{proof}
The matrix $M$ has $(N+2)k$ ones, and this number is odd. By symmetry $\ell=\tr M$ is odd as well. In particular there
is an absolute index $x$. By \eqref{eq:parity} we have $a_i\equiv1-t_i\pmod2$, where $0\le t_i\le2$. Put $b_i=a_i$ if
$t_i=1$, and $b_i=a_i-1$ otherwise. All $b_i$ are nonnegative. Since $\sum_ia_i=k\ell$, the assumption gives
\[
 \sum_ib_i\le k\ell-(N+2)+2\ell .
\]
On the other hand, $\sum_{i\in M_x}a_i$ is the sum of $|M_x\cap M_j|$ over all absolute indices $j$. The term for $j=x$
is $k$, and at most two of the other $\ell-1$ terms are zero. Hence
\[
 \sum_{i\in M_x}b_i\ge\sum_{i\in M_x}a_i-k\ge\ell-3 .
\]
Together we obtain $\ell-3\le(k+2)\ell-(N+2)$, that is, $(k+1)\ell\ge N-1=k(k-1)$. So $\ell>k-2$. Since $k$ and $\ell$
are odd, $\ell\ge k$.
\end{proof}

\begin{proposition}[Two extra rows, even order]\label{prop:eventrace}
Let $q\ge2$ be an even integer and let $M\in\cM_2(q)$. If all cycles of the graph $B$ of pairs of disjoint rows have
odd length, then $\tr M\ge q+1$. All cycles have odd length if $q-2$ is not a square, and in particular if four
divides $q$.
\end{proposition}
\begin{proof}
The first statement follows from Lemmas~\ref{lem:oddcycles}(i) and~\ref{lem:evencount}, since $t_i=M_{i,i+1}+M_{i,i-1}$
is equal to one exactly for the indices counted in Lemma~\ref{lem:oddcycles}(i). The second one follows from
Lemma~\ref{lem:turn}. If four divides $q$, then $q-2\equiv2\pmod4$ is not a square.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:two}]
For odd $q$ this is Proposition~\ref{prop:oddtrace}. For even $q$ for which $q-2$ is not a square it is
Proposition~\ref{prop:eventrace}. The remaining even orders are covered by Theorem~\ref{thm:even} in
Appendix~\ref{app:even}.
\end{proof}

\subsection{Squares in cyclotomic fields}\label{sec:squares}

It remains to prove Lemma~\ref{lem:oddroot}. If the order of $\zeta$ is divisible by four, we can pass from $\zeta$ to
$\zeta^2$. The next lemma describes this step. It holds for all integers $q$, and we use it again in
Appendix~\ref{app:even}.

\begin{lemma}[Halving the order of a root of unity]\label{lem:halving}
Let $q$ be an integer, let $\zeta$ be a root of unity whose order is divisible by four, and put
$\lambda=\zeta+\zeta^{-1}$ and $\lambda'=\zeta^2+\zeta^{-2}$. If $q-\lambda$ is a square in $\Q(\lambda)$, then
$(q^2-2)-\lambda'$ is a square in $\Q(\lambda')$.
\end{lemma}
\begin{proof}
Let $2m$ be the order of $\zeta$. Then $m$ is even, and $m+1$ is prime to $2m$. So the field $\Q(\zeta)$ has an
automorphism $\rho$ with $\rho(\zeta)=\zeta^{m+1}=-\zeta$. It maps $\lambda$ to $-\lambda$ and fixes
$\lambda^2=\lambda'+2$. Let $q-\lambda=x^2$ with $x\in\Q(\lambda)$, and write $x=\alpha+\beta\lambda$ with
$\alpha,\beta\in\Q(\lambda')$. Then $y=x\rho(x)=\alpha^2-\beta^2\lambda^2$ belongs to $\Q(\lambda')$, and
$y^2=(q-\lambda)(q+\lambda)=q^2-\lambda^2=(q^2-2)-\lambda'$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:oddroot}]
Let $q-\lambda=x^2$ with $x\in\Q(\lambda)$. It suffices to show that $\lambda$ is an integer. Then $|\lambda|\le2$, and $x$
is a rational number whose square is an integer, so $x$ is an integer.

\paragraph{Roots of unity of odd order.}
Let $w$ be a root of unity of odd order $m$ and let $\epsilon\in\{1,-1\}$. We first show the following. \emph{If
$q+\epsilon(w+w^{-1})$ is a square in $\Q(w)$, then $w^3=1$, or $\epsilon=-1$ and $w^5=1$.}

Put $z=w^{(m+1)/2}$ and $U=z+z^{-1}$. Then $z^2=w$ and $w+w^{-1}=U^2-2$. Let $\mathcal R=\mathbb Z[z]$, which contains
$w$, and let $\sigma$ be the automorphism of $\Q(z)$ with $\sigma(z)=z^2$. It satisfies
$\sigma(y)\equiv y^2\pmod{2\mathcal R}$ for all $y\in\mathcal R$. We use two consequences.
\begin{enumerate}
\item[\textup{(a)}] If $y\in\mathcal R$ and $y^2\in2\mathcal R$, then $\sigma(y)\in2\mathcal R$, and hence
$y\in2\mathcal R$.
\item[\textup{(b)}] If $\xi$ is a power of $z$ and $\xi\equiv1\pmod{2\mathcal R}$, then $\xi=1$. Otherwise let $h>1$ be
the order of $\xi$, which is odd. From $1+\xi+\dots+\xi^{h-1}=0$ we get $h\in2\mathcal R$ and hence
$\frac12\in\mathcal R$. But $\frac12$ is not an algebraic integer.
\end{enumerate}

Let $q+\epsilon(U^2-2)=x^2$ with $x\in\Q(z)$, and let $n$ be the least positive integer with $y=nx\in\mathcal R$. If
$n$ were even, then $y^2=n^2x^2\in2\mathcal R$ and $y\in2\mathcal R$ by (a). So $\frac n2x\in\mathcal R$, contrary to the
choice of $n$. Hence $n$ is odd, $n^2\equiv1\pmod4$, and
\[
 y^2\equiv q+\epsilon(U^2-2)\pmod{4\mathcal R}.
\]
As $q$ is odd, this gives $(y-1-U)^2\equiv y^2+1+U^2\equiv0\pmod{2\mathcal R}$. By (a) we have $y=1+U+2c$ with
$c\in\mathcal R$, and therefore $y^2\equiv(1+U)^2\pmod{4\mathcal R}$. Comparing the two expressions for $y^2$ we get
\[
 2U\equiv q-3\pmod{4\mathcal R}\ \text{ if }\epsilon=1,\qquad
 2U^2+2U\equiv q+1\pmod{4\mathcal R}\ \text{ if }\epsilon=-1 .
\]
So $U$, respectively $U^2+U$, is congruent to $0$ or $1$ modulo $2\mathcal R$. We use that
$U^2\equiv z^2+z^{-2}\pmod{2\mathcal R}$.

Let $\epsilon=1$. If $U\equiv0$, then $z^2+1\equiv0$, and so $z^2=1$ by (b). If $U\equiv1$, then $z^2+z+1\equiv0$.
Multiplying by $z-1$ we obtain $z^3\equiv1$, and $z^3=1$ by (b). Now let $\epsilon=-1$. If $U^2+U\equiv0$, we multiply by
$z^2$ and obtain $z^4+z^3+z+1=(z+1)(z^3+1)\equiv0$. Multiplying by $z^2-z+1$ gives $(z^3+1)^2\equiv0$. So $z^3\equiv1$ by
(a), and $z^3=1$ by (b). If $U^2+U\equiv1$, then $z^4+z^3+z^2+z+1\equiv0$. Multiplying by $z-1$ we get $z^5\equiv1$, and
$z^5=1$. Since $w=z^2$, this proves the statement in italics.

\paragraph{The order of $\zeta$ is not divisible by four.}
Let the order of $\zeta$ be odd. With $w=\zeta$ and $\epsilon=-1$ we obtain $\zeta^3=1$ or $\zeta^5=1$. In the first case
$\lambda\in\{2,-1\}$. If $\zeta$ has order five, then $\lambda^2+\lambda=1$, and the other root of this equation is
$-1-\lambda$. The product of $x$ and its conjugate is a rational number with the square
\[
 (q-\lambda)(q+1+\lambda)=q^2+q-(\lambda^2+\lambda)=q^2+q-1 .
\]
But this number lies strictly between $q^2$ and $(q+1)^2$. So the order of $\zeta$ is not five.

Let the order of $\zeta$ be $2m$ with $m$ odd. Then $w=-\zeta$ has odd order, and $q-\lambda=q+(w+w^{-1})$. With
$\epsilon=1$ we obtain $w^3=1$ and $\lambda\in\{-2,1\}$.

\paragraph{The order of $\zeta$ is divisible by four.}
We argue by induction on the order, for all odd integers $q\ge3$ at the same time. By Lemma~\ref{lem:halving} the number
$(q^2-2)-\lambda'$ is a square in $\Q(\lambda')$, where $\lambda'=\zeta^2+\zeta^{-2}=\lambda^2-2$. Here $q^2-2\ge7$ is odd,
and the order of $\zeta^2$ is half the order of $\zeta$. By induction, or by what we have already proved, $\lambda'$ is an
integer and $(q^2-2)-\lambda'=q^2-\lambda^2$ is the square of an integer. Since $0\le\lambda^2\le4$ and $(q-1)^2<q^2-4$,
this square is $q^2$. Hence $\lambda=0$.
\end{proof}

The matrices themselves are now under control. It remains to get from a graph to a matrix.

\section{Placing an irregular graph in a regular matrix}\label{sec:completion}

The adjacency matrix of a graph without a four-cycle is a packing in the sense
of Definition~\ref{def:rows}. So one of the two conditions that define the sets
$\cM_r(q)$ holds from the start. The other condition, constant row sums, may
fail, and at a few vertices it may fail badly. When an absolute point of a
polarity graph is split, for example, both copies can have degree about $q/2$.

We show in this section that a bounded number of such vertices is the only
obstacle. Let $G$ be a graph without a four-cycle. Suppose that its number of
vertices differs from $N$ by a constant and that it has at least $E-O(q)$
edges. We set aside a bounded number of vertices. The rest of $G$ can then be
completed to a matrix in some $\cM_r(q)$, and the neighbourhood of each vertex
set aside is either small or almost contained in one row of this matrix.
Counting the ones of the matrix gives an inequality between the number of edges
of $G$, the trace of the matrix and the degrees of the vertices set aside. This
inequality connects the problem on graphs with the traces computed in
Sections~\ref{sec:trace} and~\ref{sec:two}. The argument itself uses neither
these traces nor an arithmetic condition on $q$, and it does not assume that a
projective plane exists. It does not depend on the exact number of vertices
either, and we carry it out on $N+c_0$ vertices for an arbitrary fixed integer
$c_0$.

In the course of a proof by contradiction, Howe, Huffman, Kohlmeyer and Kruer
completed a graph to a matrix in $\cM_2(q)$ \cite[Proposition~8.1]{hhkk}. There
$q$ is a power of four, and the graph is a hypothetical extremal graph on $N+1$
vertices whose number of edges exceeds $E$ by at least a positive constant times
$\sqrt q$. In that situation one new row and some loops are enough. Here the graph
need not be extremal. We may have to set vertices aside, to fill entries between
the remaining rows and to add several rows.

\begin{lemma}[Completion and placement]\label{lem:completion}
Let $c_0$ be an integer, and let $L\ge0$ and $0<\tau\le1$ be real numbers. There
are constants $C\ge1$ and $q_0$, depending only on $c_0$, $L$ and $\tau$, such
that the following holds for every integer $q\ge q_0$. Put $k=q+1$,
$N=q^2+q+1$ and $E=\frac12q(q+1)^2$, and let $\cM_r(q)$ be the set of symmetric
zero--one matrices of order $N+r$ with all row sums $k$ in which two distinct
rows have at most one common one. Let $G$ be a graph on $N+c_0$ vertices without
a four-cycle that has at least $E-Lq$ edges. Then there are a set $S$ of vertices
of $G$, a set $R$ of new indices and a matrix $M\in\cM_r(q)$ with
\[
 |S|\le C,\qquad |R|\le C,\qquad r=c_0+|R|-|S|\ge0,
\]
whose rows and columns are indexed by $V\cup R$, where $V=V(G)\setminus S$, such
that the following three statements hold.
\begin{enumerate}
\item[\textup{(1)}] If $ij$ is an edge of $G$ with $i,j\in V$, then $M_{ij}=1$.
Every vertex in $V$ has degree at least $(1-\tau)q$ in $G$.
\item[\textup{(2)}] For $a\in S$ let $T_a$ be the set of neighbours of $a$ in
$V$, and put $t_a=|T_a|$. Then $t_a\le k+C$. If $t_a\ge\tau q$, there is an
index $u\in R$ such that $M_{uj}=1$ for all but at most $C$ elements $j$ of
$T_a$.
\item[\textup{(3)}] Let $b$ be the number of ordered pairs $(i,j)$ of distinct
elements of $V$ such that $M_{ij}=1$ and $ij$ is not an edge of $G$. Then
\begin{equation}\label{eq:identity}
 b+\tr M+2\sum_{a\in S}(k-t_a)
 =(1+2c_0-r)k+2\bigl(E-e(G)\bigr)+\varepsilon,\qquad 0\le\varepsilon\le C,
\end{equation}
and for every set $I\subseteq S$
\begin{equation}\label{eq:budget}
 b+\tr M+2\sum_{a\in I}(k-t_a)\le(1+2c_0-r)k+2\bigl(E-e(G)\bigr)+C .
\end{equation}
\end{enumerate}
In particular, $r\le1+2c_0+2L$.
\end{lemma}

The left side of \eqref{eq:budget} has a simple meaning. The number $b$ counts
the ones between vertices of $V$ that do not come from edges of $G$, and the
trace counts the ones that are lost when the diagonal of $M$ is cleared. The
number $k-t_a$ is what the vertex $a$ lacks in comparison with a full row. On
the right side every additional row costs $k$.

As an example, let $G$ arise from a polarity graph with $k$ absolute points and
matrix $M$ by splitting an absolute point $w$ into $w'$ and $w''$, as in
operation \textup{(S)} of Section~\ref{sec:one}. Then $c_0=1$ and $e(G)=E+2$,
and the conclusions hold with $S=\{w',w''\}$, $R=\{w\}$ and $r=0$. Here $b=0$,
$\tr M=k$ and $t_{w'}+t_{w''}=k$. Both sides of \eqref{eq:identity} are equal to
$3k$, with $\varepsilon=4$. The row of $w$ contains both $T_{w'}$ and $T_{w''}$.
So two vertices in $S$ may lead to the same index $u$ in \textup{(2)}, and then
one of them has no row of its own.

The proof has four steps. We show that the deviations of the degrees from $k$
add up to $O(q)$, and we set aside the vertices at which they are concentrated.
Then we fill all missing entries between the remaining rows at once. Apart from a
bounded number of exceptions for each row, the pairs of rows that still have no
common one form large cliques, and each of these cliques becomes a new row.
Finally we look for the rows of the vertices set aside and count ones.

\paragraph{The order of the constants.}
First $c_0$, $L$ and $\tau$ are fixed. The integer $C_0$ in
Lemma~\ref{lem:mass}, which bounds the total deviation of the degrees from $k$,
depends only on $c_0$ and $L$. Next we put
$\lambda=\min\{10^{-9},\tau^2/1000\}$. Lemma~\ref{lem:discard} provides a finite
list of scales $\eta=2^{-1},\dots,2^{-h}$ and a bound $s_*$ for $|S|$, where $h$
and $s_*$ are determined by $c_0$, $L$ and $\tau$. Only now does the graph
enter. It determines a scale $\eta$ from the list and a set $S$, and we put
$K=C_0+|c_0|+2|S|+1$. In the remaining lemmas the bounds, and the sizes that $q$
must exceed, depend on $K$, $\eta$ and $\tau$ and on the numbers $r$ and $|R|$,
which will be at most $|c_0|+2K$. Since only finitely many pairs $(\eta,K)$ can
occur, all of this is bounded in terms of $c_0$, $L$ and $\tau$. The threshold
$q_0$ is chosen at the end, so large that the lemmas apply for each of these
pairs. If $\tau$ is given in terms of $c_0$ and $L$, for instance
$\tau=\frac1{100}$, then $C$ and $q_0$ depend only on $c_0$ and $L$. Both could be
computed from the proof, but the values would be enormous, since $s_*$ grows
exponentially with $C_0/\lambda$. In the proofs $O(1)$ stands for a quantity that is
bounded in terms of the parameters named in the lemma at hand. The bound never
depends on the graph, on a row or on a vertex. Similarly, ``for large $q$'' means
for all $q$ above a bound that depends only on these parameters.

\subsection{Defects and disjoint rows}\label{sec:defects}

Let $A$ be a symmetric zero--one matrix of order $N+c$, where $c$ is an integer.
We identify row $i$ with the set $A_i=\{j:A_{ij}=1\}$ and put
\[
 d_i=k-|A_i|,\qquad D=\diag(d),\qquad B=J+qI-A^2-D,\qquad b_i=\sum_jB_{ij},
\]
where $J$ is the all-ones matrix. We call $d_i$ the \emph{defect} of row $i$. It
may be negative. For a matrix in $\cM_r(q)$ all defects are zero, and $B$ is the
matrix of Section~\ref{sec:matrices}. In general $B$ is symmetric with zero
diagonal, and $B_{ij}=1-|A_i\cap A_j|$ for $i\ne j$. Put $B_i=\{j:B_{ij}=1\}$.
This is the set of the other rows that are disjoint from row $i$. If $A$ is a packing,
then $B$ is the adjacency matrix of a graph, and $b_i=|B_i|$.

We use three identities. The first one expresses the number of rows disjoint from
row $i$ by the defects of $i$ and of the elements of $A_i$. The second one says
that $A$ and $B$ commute up to terms that contain the defects. The third one
controls the number of rows that are disjoint from two given rows.
\begin{align}
 b_i&=c+qd_i+(Ad)_i,\label{eq:mass}\\
 (BA-AB)_{ij}&=(d_i-d_j)(1-A_{ij}),\label{eq:commute}\\
 (B^2+ABA)_{ij}&=(q-d_i-d_j)B_{ij}+c+(Ad)_i+(Ad)_j
  +d_id_j-(ADA)_{ij}\quad(i\ne j).\label{eq:second}
\end{align}
They hold for every symmetric zero--one matrix of order $N+c$. For the adjacency
matrix of a graph on $N+1$ vertices without a four-cycle, \eqref{eq:mass} and an
equivalent form of \eqref{eq:commute} are contained in \cite[Lemma~3.1]{hhkk}, and
\eqref{eq:second} is proved in \cite[(3.3)]{hhkk} for two vertices of positive
defect that have a common neighbour. We give a short proof of the general case.
Row $i$ of $A^2$ has the sum
$\sum_{j\in A_i}(k-d_j)=k(k-d_i)-(Ad)_i$, and $N+q=k^2$. This gives
\eqref{eq:mass}. Since $A$ commutes with $A^2$, we have
$BA-AB=(JA-AJ)-(DA-AD)$. The entry of $JA-AJ$ in position $(i,j)$ is
$|A_j|-|A_i|=d_i-d_j$, and \eqref{eq:commute} follows. Let $i\ne j$. As
$|A_j\setminus A_i|=q-d_j+B_{ij}$, we obtain from \eqref{eq:commute}
\[
 \bigl((BA-AB)A\bigr)_{ij}=\sum_{l\in A_j\setminus A_i}(d_i-d_l)
 =d_i(q-d_j+B_{ij})-(Ad)_j+(ADA)_{ij}.
\]
We subtract this from the corresponding entry of $BA^2=BJ+qB-B^2-BD$ and insert
\eqref{eq:mass}. The result is \eqref{eq:second}.

If all defects are zero, then \eqref{eq:mass} gives $b_i=c$ for all $i$, and
$b_i\ge0$ for a packing. So a packing of order $N+r$ with all row sums $k$
exists only for $r\ge0$, and then each of its rows is disjoint from exactly $r$
other rows.

Finally, we shall often use that finite sets $U_1,\dots,U_l$ satisfy
\begin{equation}\label{eq:union}
 \sum_j|U_j|\le\Bigl|\bigcup_jU_j\Bigr|+\sum_{j<j'}|U_j\cap U_{j'}| .
\end{equation}
Indeed, an element that belongs to exactly $u\ge1$ of the sets contributes $u$
to the left side and $1+\binom u2\ge u$ to the right side.

\subsection{The total defect}

Let $G$ be as in Lemma~\ref{lem:completion}, and let $d_i=k-d_G(i)$ be the
defects of its adjacency matrix. Since $2E=(N-1)k$,
\[
 \sum_id_i=(N+c_0)k-2e(G)=(1+c_0)k+2\bigl(E-e(G)\bigr),
\]
and this is at most a constant times $q$. It does not bound the individual
defects, because large positive and large negative ones might cancel. The next
lemma shows that this does not happen. The reason is that, for a nonnegative
vector $f$, the numbers $(Af)_i$ are nearly equal for most $i$, because distinct
rows have at most one common one. A negative defect $d_i$, however, forces a large
value of $(Ad)_i$ by \eqref{eq:mass}. For extremal graphs on $N+1$ vertices a
similar argument occurs in the proof of \cite[Lemma~2.3]{hhkk}.

\begin{lemma}[Total defect]\label{lem:mass}
For every integer $c_0$ and every real number $L\ge0$ there is an integer
$C_0\ge|c_0|+3$, depending only on $c_0$ and $L$, such that the following holds
for all integers $q$ that are sufficiently large in terms of $c_0$ and $L$. Let
$G$ be a graph on $N+c_0$ vertices without a four-cycle that has at least $E-Lq$
edges, and put $d_i=k-d_G(i)$ for every vertex $i$. Then
\[
 \sum_i|d_i|\le C_0q\qquad\text{and}\qquad d_i\ge-C_0\quad\text{for every }i .
\]
In particular, at most $C_0q$ vertices have a degree different from $k$, and no
degree exceeds $k+C_0$.
\end{lemma}
\begin{proof}
Put $\beta=|c_0|+L+1$. We show that $C_0=\lceil4000\beta^2\rceil$ has the
required properties. Throughout the proof $q$ is large in terms of $\beta$. Let
$A$ be the adjacency matrix of $G$ and $D_0=\sum_id_i$. Since $A$ is a packing,
all $b_i$ are nonnegative. By the formula above, $D_0\le2\beta q$.

We have $\sum_i(Ad)_i=\sum_j(k-d_j)d_j=kD_0-\sum_jd_j^2$. Summing
\eqref{eq:mass} over $i$ we obtain
\[
 0\le\sum_ib_i=c_0(N+c_0)+(2q+1)D_0-\sum_id_i^2 .
\]
Hence $\sum_id_i^2\le8\beta q^2$ and $|D_0|\le2\beta q$. In particular
$|d_i|\le3\beta q$ and $|A_i|\le5\beta q$ for every $i$.

Let $0\le f_i\le|d_i|$ for all $i$ and put $F=\sum_if_i$. By the Cauchy--Schwarz
inequality $F^2\le(N+c_0)\cdot8\beta q^2\le16\beta q^4$, so $F\le4\beta q^2$.
Since distinct rows of $A$ have at most one common one,
\begin{align*}
 \sum_i(Af)_i^2&=\sum_{j,l}f_jf_l|A_j\cap A_l|
 \le F^2+\sum_j|A_j|f_j^2\le F^2+40\beta^2q^3,\\
 \sum_i(Af)_i&=\sum_jf_j(k-d_j)\ge kF-8\beta q^2 .
\end{align*}
We expand the square in the next sum and use that $q^2-2qk+N+c_0=1+c_0-q$ is
negative. This gives
\[
 \sum_i\bigl(q(Af)_i-F\bigr)^2
 \le(1+c_0-q)F^2+40\beta^2q^5+16\beta q^3F\le104\beta^2q^5 .
\]
We apply this to the positive part and to the negative part of $d$ and subtract.
The numbers $z_i=q(Ad)_i-D_0$ satisfy $\sum_iz_i^2\le416\beta^2q^5$.

Now let $d_i<0$ and $m_i=-d_i$. As $b_i\ge0$, \eqref{eq:mass} gives
$(Ad)_i\ge qm_i-c_0$, and hence $z_i\ge q^2m_i-3\beta q\ge\frac12q^2m_i$. Since
$m_i$ is a positive integer, $m_i\le m_i^2\le4z_i^2/q^4$. It follows that
\[
 \sum_{d_i<0}|d_i|\le1664\beta^2q,\qquad
 \sum_i|d_i|=D_0+2\sum_{d_i<0}|d_i|\le3330\beta^2q\le C_0q .
\]
Finally, if $d_i<0$, then $q|d_i|\le c_0+(Ad)_i\le|c_0|+3330\beta^2q$, and so
$|d_i|\le C_0$.
\end{proof}

\subsection{Setting aside the irregular vertices}

By \eqref{eq:mass} a row with defect zero is disjoint from few other rows when
the defects of its neighbours have a small sum. This argument fails for vertices
whose own defect has order $q$, and for vertices with a number of irregular
neighbours of order $q$. We set these vertices aside. Their number depends on
the scale $\eta$ at which we measure. In the later steps the product of $\eta$
and this number has to be small, which need not be true for a given $\eta$. We
find a suitable scale by averaging over powers of two.

\begin{lemma}[Choice of a scale]\label{lem:discard}
Let $c_0$ be an integer, let $L\ge0$ and $0<\lambda\le1$ be real numbers, and
let $C_0$ be the constant of Lemma~\ref{lem:mass} for $c_0$ and $L$. There are
positive integers $h$ and $s_*$, depending only on $c_0$, $L$ and $\lambda$,
such that the following holds for all integers $q$ that are sufficiently large
in terms of $c_0$, $L$ and $\lambda$. Let $G$ be a graph on $N+c_0$ vertices
without a four-cycle that has at least $E-Lq$ edges. Then there are a number
$\eta\in\{2^{-1},\dots,2^{-h}\}$, a set $S$ of $s\le s_*$ vertices of $G$ and a
partition of $V=V(G)\setminus S$ into two sets $X$ and $Y$ with the following
properties. For $K=C_0+|c_0|+2s+1$ we have
\begin{equation}\label{eq:scales}
 K\eta\le\lambda\qquad\text{and}\qquad|k-d_G(i)|\le\eta q\quad(i\in V).
\end{equation}
The adjacency matrix $A$ of $G[V]$ has order $N+c$ with $c=c_0-s$. For $i\in V$ let
$A_i$ be the set of neighbours of $i$ in $V$. The defects $d_i=k-|A_i|$ and the
numbers $b_i$ of rows of $A$ that are disjoint from row $i$ satisfy
\begin{equation}\label{eq:split}
\begin{gathered}
 |c|\le K,\qquad|Y|\le Kq,\qquad\sum_{i\in V}|d_i|\le Kq,\\
 |d_i|\le3\eta q,\quad|A_i\cap Y|\le3\eta q\quad(i\in V),\qquad
 d_x=0,\quad b_x\le10\eta q\quad(x\in X).
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
We write $d_i^G=k-d_G(i)$ and put
\[
 Z=\{i:d_i^G\ne0\},\qquad
 u_i=\max\bigl\{|d_i^G|,\ |N_G(i)\cap Z|\bigr\}.
\]
Lemma~\ref{lem:mass} gives $|Z|\le\sum_i|d_i^G|\le C_0q$. Two distinct vertices
have at most one common neighbour. So \eqref{eq:union}, applied to the sets
$N_G(i)\cap Z$, yields
\begin{equation}\label{eq:heavy}
 \sum_{i\in I}u_i\le2C_0q+\binom l2
 \qquad\text{for every set $I$ of $l$ vertices.}
\end{equation}

\paragraph{Averaging over the scales.}
Put $h=\lceil10C_0/\lambda\rceil$ and $s_*=3C_02^h$, and for $1\le j\le h$ let
$\eta_j=2^{-j}$ and $S_j=\{i:u_i>\eta_jq\}$. Suppose that
$|S_j|\ge3C_02^j$ and apply \eqref{eq:heavy} to $3C_02^j$ elements of $S_j$. The
left side is larger than $3C_0q$, and the right side is at most $2C_0q+s_*^2$.
This is impossible for large $q$. Hence $|S_j|\le s_*$ for every $j$.

A vertex $i$ belongs to $S_j$ only if $\eta_j<u_i/q$, and the sum of all these
$\eta_j$ is at most $2u_i/q$. All sets $S_j$ are contained in $S_h$. By
\eqref{eq:heavy} we get for large $q$
\[
 \sum_{j=1}^h\eta_j|S_j|\le\frac2q\sum_{i\in S_h}u_i
 \le4C_0+\frac{s_*^2}q\le4C_0+1 .
\]
Put $K_j=C_0+|c_0|+2|S_j|+1$. Since $\sum_j\eta_j\le1$ and $C_0\ge|c_0|+3$,
\[
 \sum_{j=1}^h\eta_jK_j\le C_0+|c_0|+1+2(4C_0+1)\le10C_0\le\lambda h .
\]
So $\eta_jK_j\le\lambda$ for some $j$. We fix such a $j$ and put $\eta=\eta_j$,
$S=S_j$, $s=|S|$ and $K=K_j$. Every $i\in V$ satisfies $u_i\le\eta q$, and
\eqref{eq:scales} holds.

\paragraph{The partition.}
Clearly $|c|\le|c_0|+s\le K$. For $i\in V$ we have $d_i=d_i^G+|N_G(i)\cap S|$,
and all degrees in $G$ are at most $k+C_0\le2q$. Hence for large $q$
\[
 |d_i|\le\eta q+s\le2\eta q,\qquad
 \sum_{i\in V}|d_i|\le C_0q+2sq\le Kq .
\]
Let $Y_0=V\cap\bigl(Z\cup\bigcup_{a\in S}N_G(a)\bigr)$. This set has at most
$(C_0+2s)q$ elements, and $d_i=0$ for $i\in V\setminus Y_0$. Each $i\in V$ has at
most $\eta q$ neighbours in $Z$ and at most one in each set $N_G(a)$, $a\in S$.
So $|A_i\cap Y_0|\le\eta q+s$.

Let $Y_1$ be the set of all $i\in V\setminus Y_0$ with $b_i>10\eta q$. For
$i\in Y_1$ we have $d_i=0$, and \eqref{eq:mass} shows that
$\sigma_i=\sum_{j\in A_i}|d_j|$ is at least $10\eta q-|c|\ge9\eta q$.
Consequently
\[
 \sum_{\substack{j,l\in A_i\\j\ne l}}|d_jd_l|
 =\sigma_i^2-\sum_{j\in A_i}d_j^2\ge\sigma_i(\sigma_i-2\eta q)\ge63\eta^2q^2 .
\]
A pair of distinct indices $j,l$ lies in $A_i$ for at most one $i$. So the sum of
the left sides over all $i\in Y_1$ is at most
$\bigl(\sum_j|d_j|\bigr)^2\le K^2q^2$, and $|Y_1|\le K^2/(63\eta^2)$. This
number is bounded in terms of $c_0$, $L$ and $\lambda$. We put $Y=Y_0\cup Y_1$ and
$X=V\setminus Y$. For large $q$ we obtain $|Y|\le Kq$ and
$|A_i\cap Y|\le\eta q+s+|Y_1|\le3\eta q$ for all $i\in V$. For $x\in X$ we have
$d_x=0$ and $b_x\le10\eta q$.
\end{proof}

\subsection{Filling the old rows simultaneously}

Suppose that two symmetric entries $M_{ij}=M_{ji}=1$ of a matrix in some
$\cM_r(q)$ have been changed to zero. Row $i$ had only the index $j$ in common
with the rows indexed by the other elements of $M_j$. It is now disjoint from all
of them. So a missing entry at $(i,j)$ can be recognized by the fact that almost a
whole row $j$ is contained in $B_i$. We fill all entries of this kind at once. The
main difficulty is to show that no two rows obtain two common ones in this way.

\begin{lemma}[Simultaneous filling]\label{lem:fill}
Let $K\ge1$ be an integer and let $\eta>0$ be a real number with
$K\eta\le10^{-9}$. For every integer $q$ that is sufficiently large in terms of
$K$ and $\eta$ the following holds. Let $c$ be an integer, and let $A$ be a
packing of order $N+c$, that is, a symmetric zero--one matrix in which any two
distinct rows have at most one common one. Let $V$ be the index set of $A$. For
$i\in V$ let $A_i$ be the set of all $j$ with $A_{ij}=1$, let $d_i=k-|A_i|$, and let
$b_i$ be the number of rows disjoint from row $i$. Let $V=X\cup Y$ be a partition for
which \eqref{eq:split} holds. This means that
$|c|\le K$, $|Y|\le Kq$ and $\sum_i|d_i|\le Kq$, that $|d_i|\le3\eta q$ and
$|A_i\cap Y|\le3\eta q$ for all $i\in V$, and that $d_x=0$ and $b_x\le10\eta q$
for all $x\in X$. Then some zeros of $A$ in positions in $Y\times Y$ can be
changed into ones, symmetrically, such that the resulting matrix $A'$ is a
packing and
\begin{equation}\label{eq:filled}
 0\le d'_i\le6K,\qquad|B'_i\cap X|\le30K,\qquad|A'_i\cap Y|\le7\eta q
 \qquad(i\in V).
\end{equation}
Here $d'_i=k-|A'_i|$ is the defect of row $i$ of $A'$, and $B'_i$ is the set of
rows of $A'$ that are disjoint from row $i$.
\end{lemma}
\begin{proof}
For $i\in V$ put $X_i=A_i\cap X$. Since $|X_i|=k-d_i-|A_i\cap Y|$, we have for
large $q$
\begin{equation}\label{eq:rowsize}
 \bigl||X_i|-q\bigr|\le7\eta q .
\end{equation}
In particular $|X_i|>10\eta q$.

\paragraph{Which entries are filled.}
Let $x,z\in X$. As $d_x=d_z=0$, \eqref{eq:commute} gives
$|A_x\cap B_z|=|B_x\cap A_z|$. Now let $i\in V$, $x\in X_i$ and $z\in B_i\cap X$.
Then $i$ belongs to $A_x\cap B_z$, and so there is an index $j\in B_x\cap A_z$.
This means that
\begin{equation}\label{eq:cover}
 B_i\cap X\subseteq\bigcup_{j\in B_x}X_j\qquad\text{for every }x\in X_i .
\end{equation}
We claim that for all $i,j\in V$
\begin{equation}\label{eq:whole}
 |B_i\cap X_j|>10\eta q\quad\Longrightarrow\quad X_i\subseteq B_j .
\end{equation}
Otherwise there is an $x\in X_i$ with $j\notin B_x$. By \eqref{eq:cover} the set
$B_i\cap X_j$ is covered by the sets $X_l\cap X_j$ with $l\in B_x$. There are at
most $10\eta q$ of them, and each has at most one element because $l\ne j$. This
is a contradiction.

Put $F_i=\{j:X_i\subseteq B_j\}$ and $m_i=|F_i|$. If $j\in F_i$, then
$|B_j\cap X_i|=|X_i|>10\eta q$, and \eqref{eq:whole} with $i$ and $j$
interchanged gives $X_j\subseteq B_i$. Hence $j\in F_i$ if and only if
$i\in F_j$. If $j\in F_i$, then $b_j\ge|X_i|>10\eta q$, so $j\in Y$, and by
symmetry $i\in Y$. Moreover $A_{ij}=0$, since otherwise $i$ would be a common
index of row $j$ and of the rows $x\in X_i\subseteq B_j$. All this includes the
case $i=j$.

For distinct $j,j'\in F_i$ the sets $X_j$ and $X_{j'}$ are disjoint. Suppose that
they have a common element $z$, and let $x\in X_i$. Both $j$ and $j'$ lie in
$B_x\cap A_z$, so $A_x\cap B_z$ has at least two elements. One of them is $i$,
because $z\in X_j\subseteq B_i$. Let $i_x$ be another one. For different $x$ the
indices $i_x$ are different, since two rows that have the common index $i$ have
no other one. Thus $b_z\ge|X_i|>10\eta q$, contrary to $z\in X$.

We change the zeros of $A$ in all positions $(i,j)$ with $j\in F_i$ into ones and
call the result $A'$. By what we have shown, $A'$ is symmetric and only positions
in $Y\times Y$ have been changed. We have $d'_i=d_i-m_i$. Let $B'$ be the matrix
of Section~\ref{sec:defects} for $A'$. Rows indexed by $X$ have not changed. Let
$i\in Y$ and $x\in X$. The row $x$ meets the new part $F_i$ of row $i$ in the
indices $j\in F_i$ with $x\in X_j$. The sets $X_j$ with $j\in F_i$ are disjoint
and contained in $B_i$. So there is at most one such $j$, and if there is one,
the rows $i$ and $x$ were disjoint before. Therefore $B'_{ix}\ge0$ for all
$i\in V$ and $x\in X$, and
\begin{equation}\label{eq:rest}
 B'_i\cap X=(B_i\cap X)\setminus\bigcup_{j\in F_i}X_j .
\end{equation}
It remains to bound the defects and to show that two rows indexed by $Y$ do not
have two common ones.

\paragraph{The defects.}
Fix $i\in V$. For $x\in X_i$ we have $d_x=0$, and \eqref{eq:mass} gives
\[
 b_x=c+d_i+\sum_{j\in A_x\setminus\{i\}}d_j .
\]
The sets $A_x\setminus\{i\}$ with $x\in X_i$ are pairwise disjoint, and
$\sum_j|d_j|\le Kq$. So the last sum exceeds $9K$ for fewer than $q/9$ elements
$x$ of $X_i$. By \eqref{eq:rowsize} at least $0.8q$ elements $x\in X_i$ satisfy
$b_x\le d_i+10K$. We call them good.

Let $x$ be good. If $j\in F_i$, then $x\in X_i\subseteq B_j$. Hence
$F_i\subseteq B_x$ and $m_i\le d_i+10K$. This gives $d'_i\ge-10K$, and with
$d_i\le3\eta q$ also $m_i\le4\eta q$ and $|A'_i\cap Y|\le7\eta q$. By
\eqref{eq:cover} and \eqref{eq:rest} the set $B'_i\cap X$ is covered by the sets
$X_j$ with $j\in B_x\setminus F_i$, and there are at most $b_x-m_i\le d'_i+10K$
of them. For $j\notin F_i$ we have
\begin{equation}\label{eq:small}
 |B_i\cap X_j|\le10\eta q\qquad\text{and}\qquad|B_j\cap X_i|\le10\eta q
\end{equation}
by \eqref{eq:whole}.

We compare two estimates for $|B_i\cap X|$. By \eqref{eq:mass} it is at least
$b_i-|Y|\ge qd_i-3Kq$. On the other hand, in \eqref{eq:cover} the $m_i$ sets with
$j\in F_i$ have at most $\sum_{j\in F_i}(k+|d_j|)\le km_i+Kq$ elements together,
and each of the others contains at most $10\eta q$ elements of $B_i$. Hence
\[
 qd_i-3Kq\le km_i+Kq+10\eta q(d'_i+10K).
\]
Since $d_i-m_i=d'_i$ and $m_i\le4\eta q$, this gives
$(1-10\eta)d'_i\le4K+4\eta+100K\eta$. We have shown that
\begin{equation}\label{eq:rough}
 -10K\le d'_i\le6K .
\end{equation}

Suppose that $|B'_i\cap X|>30K$, and choose $30K$ elements of this set. Let $x$ be
good. The chosen elements are covered by at most $16K$ sets $X_j$ with
$j\in B_x\setminus F_i$, so at least $14K$ pairs of chosen elements lie together
in one of these sets. Two distinct elements lie together in at most one set $X_j$.
For a given $j\notin F_i$ there are by \eqref{eq:small} at most $10\eta q$
elements $x\in X_i$ with $j\in B_x$. Counting over all good $x$ we obtain
\[
 0.8q\cdot14K\le\binom{30K}2\cdot10\eta q\le4500K^2\eta q .
\]
This contradicts $K\eta\le10^{-9}$. So $|B'_i\cap X|\le30K$.

\paragraph{No two common ones.}
Put $\nu_i=\sum_j\max(-B'_{ij},0)$. We know that $B'_{ix}\ge0$ for $x\in X$. Let
$i,j\in Y$ be distinct. Since $|A_i\cap A_j|\le1$, the number
$-B'_{ij}=|A'_i\cap A'_j|-1$ is at most the number of common indices $w$ for
which at least one of the entries $(w,i)$ and $(w,j)$ is new. Row $w$ has $m_w$
new entries. Therefore
\begin{equation}\label{eq:negative}
 \sum_i\nu_i\le2\sum_{w\in Y}m_w|A'_w\cap Y| .
\end{equation}
We have $m_w\le|d_w|+10K$. In \eqref{eq:negative} the terms $|d_w|$ contribute at
most $2\cdot Kq\cdot7\eta q=14K\eta q^2$. For the other part put $y_w=|A_w\cap Y|$.
Two distinct elements of $Y$ have at most one common index, so
$\sum_wy_w(y_w-1)\le|Y|^2$, and the Cauchy--Schwarz inequality gives
$\sum_{w\in Y}y_w\le|Y|^{3/2}+|Y|$. Also $\sum_{w\in Y}m_w=O(q)$. So
$20K\sum_{w\in Y}|A'_w\cap Y|=O(q^{3/2})$, and for large $q$
\[
 \sum_i\nu_i\le14K\eta q^2+O(q^{3/2})<0.01q^2 .
\]

Suppose that row $i$ of $B'$ has a negative entry. Let $-g$ be its smallest entry
and let $B'_{ij}=-g$. Then $g\ge1$ and $i,j\in Y$. For $x\in X_j$ we have
$d'_x=0$, and \eqref{eq:commute} for $A'$ gives
\[
 \sum_{w\in A_x}B'_{iw}=(B'A')_{ix}=(A'B')_{ix}+d'_i(1-A_{ix})
 \ge d'_i(1-A_{ix}),
\]
because column $x$ of $B'$ has no negative entry. We add these inequalities over
all $x\in X_j$. On the left the entry $B'_{ij}$ occurs $|X_j|$ times, and every
other entry $B'_{iw}$ occurs $|X_j\cap A_w|\le1$ times. The positive entries of
row $i$ have the sum $b'_i+\nu_i$, where $b'_i=\sum_wB'_{iw}$. On the right at most
one $x\in X_j$ satisfies $A_{ix}=1$. We obtain
\[
 (d'_i+g)|X_j|\le6K+b'_i+\nu_i .
\]
Since $d'_w=0$ for $w\in X$, \eqref{eq:mass} and \eqref{eq:rough} give
\[
 b'_i=c+qd'_i+\sum_{w\in A'_i\cap Y}d'_w\le K+qd'_i+42K\eta q .
\]
Moreover $(d'_i+g)|X_j|\ge(d'_i+g)q-7\eta q(10K+g)$ by \eqref{eq:rowsize} and
\eqref{eq:rough}. Hence
\[
 \nu_i\ge(1-7\eta)gq-112K\eta q-7K\ge0.9gq
\]
for large $q$. No entry of row $i$ is smaller than $-g$, so at least $0.9q$
entries of this row are negative. As $B'$ is symmetric, at least $0.9q$ rows
contain a negative entry, and the same argument applies to each of them. This
gives $\sum_i\nu_i\ge0.81q^2$, a contradiction. So $B'$ has no negative entry,
and $A'$ is a packing.

Finally, if $d'_i\le-1$, then $b'_i\le K-q+42K\eta q<0$ for large $q$, which is
impossible. Together with \eqref{eq:rough} this completes the proof of
\eqref{eq:filled}.
\end{proof}

\subsection{The missing pairs and the new rows}

After the filling all defects are bounded. Only whole rows are still missing. If a
row $u$ of a matrix in some $\cM_r(q)$ is deleted together with its column, the
rows indexed by $M_u$ lose their common index $u$. They become pairwise disjoint,
and each of them has defect one. So a missing row appears as a clique with about
$q$ elements in the graph $B$. We show that the large cliques of $B$ account for
all defects, and we add a new row for each of them. Bruck
\cite[pp.~438--447, Theorem~4.3 and its corollary]{bruck} used large cliques in a
similar way to embed finite nets of small deficiency in affine planes. The new row in
\cite[Proposition~8.1]{hhkk} also comes from a large clique, which is found in
\cite[Lemma~7.2]{hhkk}.

\begin{lemma}[New rows]\label{lem:extend}
Let $K\ge1$ be an integer and let $\eta>0$ be a real number with
$K\eta\le10^{-9}$. For every integer $q$ that is sufficiently large in terms of
$K$ and $\eta$ the following holds. Let $c$ be an integer, and let $A$ be a packing
(Definition~\ref{def:rows}) of order $N+c$ with index set $V$. For $i\in V$ let $A_i$
be the set of all $j$ with $A_{ij}=1$, let $d_i=k-|A_i|$, and let $B_i$ be the set of
the other rows that are disjoint from row $i$. Let $V=X\cup Y$ be a partition such that
\begin{equation}\label{eq:start}
\begin{gathered}
 |c|\le K,\qquad|Y|\le Kq,\qquad\sum_{i\in V}d_i\le Kq,\qquad
 d_x=0\quad(x\in X),\\
 0\le d_i\le6K,\qquad|B_i\cap X|\le30K,\qquad|A_i\cap Y|\le7\eta q
 \quad(i\in V).
\end{gathered}
\end{equation}
Then there are a set $R$ of at most $2K$ new indices and a matrix
$M\in\cM_{c+|R|}(q)$ indexed by $V\cup R$ such that $M_{ij}=A_{ij}$ for all
$i,j\in V$. In particular, $c+|R|\ge0$.
\end{lemma}
\begin{proof}
Constants in $O(\cdot)$ depend only on $K$ and $\eta$. Put $H=\{i:d_i>0\}$. Then
$H\subseteq Y$.

\paragraph{Rows with a positive defect.}
We show that
\begin{equation}\label{eq:local}
 |A_i\cap H|=O(1)\qquad\text{and}\qquad|B_i\setminus H|=O(1)
 \qquad\text{for every }i .
\end{equation}
Fix $i$. Distinct rows have at most one common one, and so
\[
 \sum_{j\in A_i}(Ad)_j=\sum_l|A_i\cap A_l|\,d_l
 \le|A_i|\,d_i+\sum_ld_l\le8Kq .
\]
Hence at most $800K^2$ elements $j$ of $A_i$ satisfy $(Ad)_j>q/(100K)$. Suppose
that $A_i\cap H$ contains $2K$ further elements. For each of them
\eqref{eq:mass} gives $b_j\ge q-K$, and hence $|B_j\cap Y|\ge q-31K$. If $j$ and
$l$ are two of them, then the rows $j$ and $l$ have the common index $i$. So
$B_{jl}=0$, and \eqref{eq:second} yields for large $q$
\[
 |B_j\cap B_l|\le c+(Ad)_j+(Ad)_l+d_jd_l
 \le K+\frac q{50K}+36K^2\le\frac q{40K} .
\]
By \eqref{eq:union} we obtain
$2K(q-31K)\le|Y|+2K^2\cdot\frac q{40K}\le\frac{21}{20}Kq$, which is false for
large $q$. So $|A_i\cap H|\le\kappa$ with $\kappa=800K^2+2K$.

Consequently $(Ad)_i\le6K\kappa$ and $(ADA)_{ij}\le6K$ for $i\ne j$, and
\eqref{eq:mass} and \eqref{eq:second} become
\begin{equation}\label{eq:localized}
 b_i=qd_i+O(1),\qquad
 |B_i\cap B_j|+(ABA)_{ij}=qB_{ij}+O(1)\quad(i\ne j).
\end{equation}

For the second part of \eqref{eq:local} put $W=B_i\setminus H$ and $n=|W|$, and
for every index $z$ let $p_z=|A_i\cap B_z|$ and $n_z=|A_z\cap W|$. Let $w\in W$.
Then $d_w=0$, so $|B_i\cap B_w|\le b_w=O(1)$, and \eqref{eq:localized} gives
$(ABA)_{iw}\ge q-O(1)$. Since $(ABA)_{iw}=\sum_zp_zA_{zw}$, summation over
$w\in W$ yields
\begin{equation}\label{eq:mid}
 n\bigl(q-O(1)\bigr)\le\sum_zp_zn_z,\qquad
 \sum_zp_z=\sum_{j\in A_i}b_j=q(Ad)_i+O(q)=O(q).
\end{equation}
By \eqref{eq:commute} the numbers $p_z$ and $|B_i\cap A_z|$ differ by at most
$6K$, and $|B_i\cap A_z|$ differs from $n_z$ by at most $|A_z\cap H|\le\kappa$. So
$p_z=n_z+O(1)$. If $z\notin H$, then $p_z\le b_z=O(1)$ and therefore $n_z=O(1)$.
These $z$ contribute $O(q)$ to the first sum in \eqref{eq:mid}.

For $z\in H$ we have $n_z\le|A_z\cap Y|+|B_i\cap X|\le7\eta q+30K$, and
$\sum_{z\in H}n_z=\sum_{w\in W}|A_w\cap H|\le\kappa n$. So these $z$ contribute
$\sum_{z\in H}n_z^2+O(n)$ to the first sum in \eqref{eq:mid}. In this sum of
squares the elements with $n_z\le q/(4\kappa)$ account for at most $\frac14qn$.
Since $n\le b_i=O(q)$, only $O(1)$ elements of $H$ have $n_z>q/(4\kappa)$. Any two
of the sets $A_z\cap W$ have at most one common element. So by \eqref{eq:union}
the sum of $n_z$ over these elements is at most $n+O(1)$, and their squares add up
to at most $(7\eta q+30K)(n+O(1))$. Now \eqref{eq:mid} gives
\[
 n\bigl(q-O(1)\bigr)
 \le\tfrac14qn+(7\eta q+30K)\bigl(n+O(1)\bigr)+O(q)+O(n).
\]
Since $\frac14+7\eta<\frac12$, it follows that $n=O(1)$. This proves
\eqref{eq:local}.

In particular $|A_z\cap B_i|\le|A_z\cap H|+|B_i\setminus H|=O(1)$ for all $i$ and
$z$, and with $p_z$ as above
\begin{equation}\label{eq:abasmall}
 \sum_{j\in B_i}(ABA)_{ij}=\sum_zp_z|A_z\cap B_i|=O(q).
\end{equation}

\paragraph{Cliques.}
We now work in the graph $B$. By \eqref{eq:localized} two distinct nonadjacent
vertices have $O(1)$ common neighbours, and two adjacent vertices have at most
$q+O(1)$. So every clique has at most $q+O(1)$ elements. Moreover, two different
maximal cliques $P$ and $P'$ have $O(1)$ common elements. To see this, choose
$p\in P\setminus P'$ and an element $p'\in P'$ that is not adjacent to $p$. Every
element of $P\cap P'$ is a common neighbour of $p$ and $p'$.

Let $\mathcal P$ be the set of all maximal cliques with at least $0.8q$ elements.
We claim the following.
\begin{enumerate}
\item[\textup{(a)}] Every $i\in V$ belongs to exactly $d_i$ cliques in
$\mathcal P$.
\item[\textup{(b)}] Every clique in $\mathcal P$ has $q+O(1)$ elements.
\item[\textup{(c)}] Two different cliques in $\mathcal P$ have at most one common
element.
\end{enumerate}

If $d_i=0$, then $b_i=O(1)$, and no clique in $\mathcal P$ contains $i$. Let
$d_i>0$ and put $\alpha=1/(1000K)$. We call $j\in B_i$ good if
$(ABA)_{ij}\le\alpha q$. By \eqref{eq:abasmall} all but $O(1)$ elements of $B_i$
are good, and by \eqref{eq:localized}
\[
 (1-\alpha)q-O(1)\le|B_i\cap B_j|\le q+O(1)\qquad\text{for every good }j .
\]
Choose a maximal set $\{j_1,\dots,j_l\}$ of pairwise nonadjacent good elements,
and put $U_a=B_i\cap B_{j_a}$. Any two of these sets have $O(1)$ common elements.
If $l>d_i$, then the union of $d_i+1$ of them has at least
$(d_i+1)(1-\alpha)q-O(1)>(d_i+\frac12)q$ elements, whereas $b_i=qd_i+O(1)$. So
$l\le d_i$. By the choice of the set every good element of $B_i$ is one of the
$j_a$ or lies in one of the sets $U_a$. Hence $\sum_a|U_a|\ge qd_i-O(1)$. Since
$|U_a|\le q+O(1)$, we conclude that $l=d_i$ and $|U_a|=q+O(1)$ for every $a$.

Let $U_a^*$ be the set of good elements of $U_a$ that lie in no other set
$U_{a'}$. It contains all but $O(1)$ elements of $U_a$, and $B_i$ is, up to $O(1)$
elements, the union of the sets $U_a^*$. Let $v\in U_a^*$. For $a'\ne a$ the
vertices $v$ and $j_{a'}$ are distinct and not adjacent, so $v$ has only $O(1)$
neighbours in $U_{a'}$. As $v$ is good, it is therefore adjacent to all but
$\alpha q+O(1)$ elements of $U_a$. Two distinct elements of $U_a^*$ are adjacent,
since otherwise they would have at least $(1-2\alpha)q-O(1)$ common neighbours. So
$\{i\}\cup U_a^*$ is a clique with $q+O(1)$ elements. Let $P_a$ be a maximal
clique that contains it. Then $P_a\in\mathcal P$ and $|P_a|=q+O(1)$. The cliques
$P_1,\dots,P_{d_i}$ are different, because an element of $U_a^*$ has only $O(1)$
neighbours in $U_{a'}^*$ for $a'\ne a$.

Conversely, let $P\in\mathcal P$ contain $i$. Since $P\setminus\{i\}\subseteq B_i$,
the clique $P$ contains an element $v$ of some set $U_a^*$. All other elements of
$P$ are neighbours of $v$. So $P$ has only $O(1)$ elements in the sets $U_{a'}$
with $a'\ne a$, and at least $0.8q-O(1)$ elements in $U_a^*\subseteq P_a$.
Different maximal cliques have only $O(1)$ common elements, and hence $P=P_a$. This
proves (a) and (b).

Suppose that two different cliques $P,P'\in\mathcal P$ have two common elements $i$
and $j$. All other elements of $P\cup P'$ lie in $B_i\cap B_j$. Since
$|P\cap P'|=O(1)$, there are $2q-O(1)$ of them by (b), which contradicts
$|B_i\cap B_j|\le q+O(1)$. This proves (c).

By (a) we have $0.8q|\mathcal P|\le\sum_{P\in\mathcal P}|P|=\sum_id_i\le Kq$, and
so $|\mathcal P|\le2K$.

\paragraph{Adding the rows.}
For every $P\in\mathcal P$ we introduce a new index $u_P$, and we let $R$ be the
set of these indices. We extend $A$ to a symmetric matrix $A^+$ on $V\cup R$ by
putting $A^+_{iu_P}=1$ for $i\in P$ and $A^+_{iu_P}=0$ for $i\in V\setminus P$, and
zeros on $R\times R$. This matrix is a packing. Two distinct indices $i,j\in V$
obtain a new common index only if they lie in a common clique $P$. Then their rows
were disjoint before, and by (c) there is only one such $P$. The rows $i\in V$ and
$u_P$ have the common ones $A_i\cap P$. This set has at most one element, since
two elements of $P$ have disjoint rows and cannot have the common index $i$. Two
new rows have at most one common one by (c). By (a) every row indexed by $V$ now
has exactly $k$ ones, and by (b) the rows indexed by $R$ have defects $O(1)$.

To remove these last defects we apply Lemma~\ref{lem:fill} to $A^+$ with $V$ in
place of $X$ and $R$ in place of $Y$. The order of $A^+$ is $N+c^+$ with
$c^+=c+|R|$. The numbers $|c^+|$, $|R|$, the absolute values of the defects and, by
\eqref{eq:mass}, the numbers of rows disjoint from a row indexed by $V$ are all
bounded in terms of $K$ and $\eta$. So there is an integer $K'$, depending only on
$K$ and $\eta$, such that \eqref{eq:split} holds for large $q$ with $K'$ and
$\eta'=10^{-9}/K'$ in place of $K$ and $\eta$. We obtain a packing $M$ that differs
from $A^+$ only on $R\times R$. All its defects are nonnegative, and every row is
disjoint from at most $30K'+|R|$ others. If some row had a positive defect, then by
\eqref{eq:mass} it would be disjoint from at least $q-|c^+|$ others, which is
impossible for large $q$. So all defects are zero and $M\in\cM_{c+|R|}(q)$. By
Section~\ref{sec:defects} this implies $c+|R|\ge0$.
\end{proof}

\subsection{Finding the rows of the vertices set aside}

It remains to locate the neighbourhoods of the vertices in $S$. Almost any two
elements of $T_a$ have a common index in $M$. In $G$, however, no vertex of $V$ is
adjacent to two elements of $T_a$. So these common indices are new, or they come
from filled entries. There are few filled entries, and therefore one new row has
to contain almost all of $T_a$.

\begin{lemma}[Finding the row of a vertex]\label{lem:noisy}
Let $K\ge1$, $\eta>0$ and $0<\tau\le1$ be real numbers with
$K\eta\le\tau^2/1000$, and let $r\ge0$ be an integer. Let $M\in\cM_r(q)$ be indexed
by the disjoint union of two sets $V$ and $R$, and let $A$ be a symmetric
zero--one matrix indexed by $V$ with $A_{ij}\le M_{ij}$ for all $i,j\in V$. For
$w\in V$ let $A_w=\{j\in V:A_{wj}=1\}$, let $m_w$ be the number of $j\in V$ with
$M_{wj}=1$ and $A_{wj}=0$, and suppose that
\begin{equation}\label{eq:added}
 m_w\le3\eta q\quad(w\in V),\qquad\sum_{w\in V}m_w\le Kq .
\end{equation}
Let $T\subseteq V$ be a set with $|T|\ge\tau q$ such that $|A_w\cap T|\le1$ for
every $w\in V$. If $q$ is sufficiently large in terms of $K$, $\eta$, $\tau$, $r$
and $|R|$, then there is an index $u\in R$ such that $M_{uj}=1$ for all but at most
$4K/\tau$ elements $j$ of $T$.
\end{lemma}
\begin{proof}
Put $t=|T|$. Every row of $M$ is disjoint from exactly $r$ other rows. So at least
$t(t-1-r)$ ordered pairs of distinct elements of $T$ have a common index $w$ in
$M$, that is, they lie together in some row $M_w$. For $w\in V$ we have
$|M_w\cap T|\le m_w+1$. By \eqref{eq:added} the rows $w\in V$ contain at most
\[
 \sum_{w\in V}(m_w+1)m_w\le2\sum_{w\in V}m_w^2\le6K\eta q^2\le0.006\,t^2
\]
of these pairs. By \eqref{eq:union} the sum of $|M_u\cap T|$ over $u\in R$ is at
most $t+|R|^2$. If all these numbers were smaller than $t/2$, the rows $u\in R$
would contain at most $\frac t2(t+|R|^2)$ ordered pairs, and
\[
 t(t-1-r)\le0.006\,t^2+\tfrac t2\bigl(t+|R|^2\bigr).
\]
This is false for large $q$. So there is an index $u\in R$ with
$|M_u\cap T|\ge t/2$.

Let $z\in T\setminus M_u$. For all but at most $r$ elements $x$ of $T\cap M_u$ the
rows $x$ and $z$ have a common index $w(x)$. It is different from $u$, because
$z\notin M_u$. For different $x$ the indices $w(x)$ are different, since a row
other than $M_u$ has at most one element in $M_u$. We discard all $x$ with
$w(x)\in R$, which are at most $|R|$, and all $x$ with $w(x)\in V$ and
$A_{z,w(x)}=0$, which are at most $m_z\le3\eta q$. When $q$ is large, at least
$\frac t2-r-|R|-3\eta q\ge\frac t4$ elements $x$ remain. For each of them $w=w(x)$
belongs to $V$ and satisfies $A_{wz}=1$. So $z$ is the only element of $A_w\cap T$.
Hence $A_{wx}=0$, although $M_{wx}=1$. The position $(w,x)$ is one of the
$\sum_wm_w\le Kq$ positions in $V\times V$ in which $M$ has a one and $A$ a zero,
and it determines $z$. Therefore $|T\setminus M_u|\cdot\frac t4\le Kq$, and
$|T\setminus M_u|\le4K/\tau$.
\end{proof}

It remains to combine the five lemmas and to count the ones of $M$.

\begin{proof}[Proof of Lemma~\ref{lem:completion}]
Put $\lambda=\min\{10^{-9},\tau^2/1000\}$, and let $q$ be large. We apply
Lemma~\ref{lem:discard} to $G$ and obtain $\eta$, $S$, $K$ and the partition
$V=X\cup Y$. Let $A$ be the adjacency matrix of $G[V]$. It is a packing of order
$N+c_0-|S|$. Lemma~\ref{lem:fill} turns $A$ into a packing $A'$ with defects
$d'_i$. Since entries are only added and $d'_i\ge0$, the number
$m_i=d_i-d'_i$ of ones added in row $i$ satisfies
\[
 0\le m_i\le d_i\le3\eta q,\qquad\sum_{i\in V}m_i\le\sum_{i\in V}|d_i|\le Kq,
 \qquad\sum_{i\in V}d'_i\le Kq .
\]
So \eqref{eq:added} holds, and $A'$ satisfies \eqref{eq:start}.
Lemma~\ref{lem:extend} gives a set $R$ with $|R|\le2K$ and a matrix $M\in\cM_r(q)$
on $V\cup R$ with $r=c_0-|S|+|R|$, and $M$ agrees with $A'$ on $V\times V$.

The first part of (1) is clear. For $i\in V$ we have
$d_G(i)\ge k-\eta q\ge(1-\tau)q$ by \eqref{eq:scales}, because
$\eta\le\lambda\le\tau$. Let $a\in S$. Lemma~\ref{lem:mass} gives
$t_a\le d_G(a)\le k+C_0$. A vertex $w\in V$ and $a$ have at most one common
neighbour in $G$, and so $|A_w\cap T_a|\le1$. If $t_a\ge\tau q$, then
Lemma~\ref{lem:noisy} with $T=T_a$ gives an index $u\in R$ such that $M_{uj}=1$ for
all but at most $4K/\tau$ elements $j$ of $T_a$.

To prove (3) we count the ones of $M$ in $V\times V$. Let $x_R$ be the number of
ones in $R\times R$ and $y_R$ the number of ones on the diagonal there. The matrix
has $(N+r)k$ ones. The rows indexed by $R$ contain $|R|k$ of them, and so do the
columns. Hence there are $(N+r-2|R|)k+x_R$ ones in $V\times V$. Of these,
$2e(G[V])$ come from edges of $G$, $b$ belong to other pairs of distinct elements,
and $\tr M-y_R$ lie on the diagonal. Moreover
\[
 e(G)=e(G[V])+\sum_{a\in S}t_a+e(G[S]).
\]
With $\varepsilon=x_R+y_R+2e(G[S])$ it follows that
\[
 b+\tr M+2\sum_{a\in S}(k-t_a)
 =\bigl(N+r-2|R|+2|S|\bigr)k-2e(G)+\varepsilon .
\]
Since $Nk=2E+k$ and $|R|-|S|=r-c_0$, this is the equation in \eqref{eq:identity}.
Here $0\le\varepsilon\le|R|^2+|R|+|S|^2$. Each term $k-t_a$ is at least $-C_0$. If we
omit the terms with $a\notin I$, the left side increases by at most $2C_0|S|$. This
gives \eqref{eq:budget} with $\varepsilon+2C_0|S|$ in place of $C$.

It remains to choose $C$ and $q_0$. By Lemma~\ref{lem:discard} only finitely many
pairs $(\eta,|S|)$ can occur, and they belong to a list that is determined by
$c_0$, $L$ and $\tau$. Moreover $|R|\le2K$ and $r\le|c_0|+2K$. So the numbers $|S|$,
$|R|$, $C_0$, $4K/\tau$ and $\varepsilon+2C_0|S|$ have a common bound $C\ge1$ that
depends only on $c_0$, $L$ and $\tau$. For the same reason there is a number $q_0$,
depending only on $c_0$, $L$ and $\tau$, such that all steps above are valid for
$q\ge q_0$. Finally, \eqref{eq:budget} with $I=\varnothing$ gives
$0\le(1+2c_0-r)k+2Lq+C$, and hence $r\le1+2c_0+2L+C/k$. As $r$ is an integer, we
obtain $r\le1+2c_0+2L$ after enlarging $q_0$ if necessary.
\end{proof}

\subsection{Consequences}

Statement (2) of Lemma~\ref{lem:completion} assigns a row to every vertex of $S$
that has many neighbours. We record two consequences. If several vertices receive
the same row, then their degrees add up to at most $k+O(1)$. If the vertices of a
set $S'$ receive different rows, then $G[V\cup S']$ is, up to a bounded number of
edges, a subgraph of $\off$, and we can count the edges that are missing. In
Sections~\ref{sec:turan} and~\ref{sec:nthreshold} the edge-disjoint paths of
Lemma~\ref{lem:paths} turn such an approximate containment into an exact one. If
fewer than $q-O(1)$ edges are missing, Corollary~\ref{cor:forced} applies directly.

\begin{corollary}[Returning the vertices set aside]\label{cor:return}
Let $c_0$, $L$, $\tau$, $q$ and $G$ be as in Lemma~\ref{lem:completion}, and let
$C$, $S$, $R$, $V=V(G)\setminus S$ and $M\in\cM_r(q)$ be as provided by the lemma. For
$a\in S$ let $T_a$ be the set of neighbours of $a$ in $V$, and put $t_a=|T_a|$. Let
$S'\subseteq S$ be a set such that $t_a\ge\tau q$ for every $a\in S'$. For $a\in S'$
choose an index $\varphi(a)\in R$ such that $M_{\varphi(a)j}=1$ for all but at most
$C$ elements $j$ of $T_a$, and put $\varphi(i)=i$ for $i\in V$.
\begin{enumerate}
\item[\textup{(a)}] If $\varphi$ is constant on $S'$, then
$\sum_{a\in S'}t_a\le k+C|S'|^2$.
\item[\textup{(b)}] Suppose that $\varphi$ is injective on $S'$. Let $\off$ be the
graph obtained from $M$ by clearing the diagonal, and let $P$ be its subgraph
induced on $\varphi(V\cup S')$. Then $\varphi$ maps all but at most $2C^2$ edges of
$G[V\cup S']$ to edges of $P$, and at most
\[
 \tfrac12\bigl((1+2c_0-r)k-\tr M\bigr)+E-e(G)-\sum_{a\in S\setminus S'}(k-t_a)+2C^2
\]
edges of $P$ are not images of edges of $G[V\cup S']$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let $u$ be the common value and $l=|S'|$. For different $a,a'\in S$ the sets
$T_a$ and $T_{a'}$ have at most one common element. By \eqref{eq:union}
\[
 \sum_{a\in S'}t_a\le Cl+\sum_{a\in S'}|T_a\cap M_u|
 \le Cl+k+\binom l2\le k+Cl^2 .
\]

(b) All edges of $G[V]$ are mapped to edges of $P$. For $a\in S'$ at most $C$ edges
between $a$ and $V$ are not, and $G[S']$ has at most $\frac12C^2$ edges. This proves
the first statement. In $P$ there are $b/2$ edges inside $V$ that are not edges of
$G$. For $a\in S'$ the row $\varphi(a)$ has at most $k$ ones, and at least $t_a-C$
of them belong to $T_a$. So at most $k-t_a+C$ edges between $\varphi(a)$ and $V$
are not images. At most $\frac12C^2$ edges join two elements of $\varphi(S')$.
Altogether there are at most
\[
 \frac b2+\sum_{a\in S'}(k-t_a)+\tfrac32C^2
\]
edges of $P$ that are not images. By \eqref{eq:identity} this is at most the number
in (b).
\end{proof}

We finally write out \eqref{eq:budget} for graphs on $N+1$, $N$ and $N-\rho$
vertices, and we note how many edges guarantee that the matrix has at most three
extra rows. Sections~\ref{sec:turan} and~\ref{sec:nthreshold} apply the lemma in
the situations of \textup{(i)} and \textup{(ii)}. The case \textup{(iii)} is not
needed in this paper. We include it because the proof is the same and because it is
the natural starting point for graphs with fewer vertices than the plane has points.

\begin{corollary}[Graphs on $N+1$, $N$ and $N-\rho$ vertices]\label{cor:orders}
Let $L\ge0$ and $0<\tau\le1$ be real numbers and let $\rho\ge1$ be an integer.
There are constants $C$ and $q_0$, depending only on $L$, $\tau$ and $\rho$, such
that the following holds for every integer $q\ge q_0$. Let $G$ be a graph without a
four-cycle that has at least $E-Lq$ edges and whose number of vertices is $N+1$,
$N$ or $N-\rho$. Then there are a set $S$ of at most $C$ vertices of $G$, a set $R$
of at most $C$ new indices and a matrix $M\in\cM_r(q)$ indexed by
$(V(G)\setminus S)\cup R$ that satisfy \textup{(1)}, \textup{(2)} and \textup{(3)} of
Lemma~\ref{lem:completion}, where $c_0$ is $1$, $0$ or $-\rho$, respectively. As in
the lemma, let $t_a$ be the number of neighbours of $a\in S$ outside $S$, and let $b$
be the number of ordered pairs $(i,j)$ of distinct vertices outside $S$ that are not
adjacent in $G$ although $M_{ij}=1$. The following holds for every set $I\subseteq S$.
\begin{enumerate}
\item[\textup{(i)}] If $G$ has $N+1$ vertices, then $r=1+|R|-|S|$ and
\[
 b+\tr M+2\sum_{a\in I}(k-t_a)\le(3-r)k+2\bigl(E-e(G)\bigr)+C .
\]
\item[\textup{(ii)}] If $G$ has $N$ vertices, then $r=|R|-|S|$ and
\[
 b+\tr M+2\sum_{a\in I}(k-t_a)\le(1-r)k+2\bigl(E-e(G)\bigr)+C .
\]
\item[\textup{(iii)}] If $G$ has $N-\rho$ vertices, then $r=|R|-|S|-\rho$ and
\[
 b+\tr M+2\sum_{a\in I}(k-t_a)\le(1-2\rho-r)k+2\bigl(E-e(G)\bigr)+C .
\]
\end{enumerate}
Let $C'\ge0$, and suppose in addition that $e(G)$ is at least $E-C'$ in
\textup{(i)}, at least $E-k-C'$ in \textup{(ii)}, and at least $E-(\rho+1)k-C'$ in
\textup{(iii)}. Then each of the three right sides is at most $(3-r)k+2C'+C$. In
particular, $r\le3$ if $q$ is sufficiently large in terms of $L$, $\tau$, $\rho$ and
$C'$.
\end{corollary}
\begin{proof}
We apply Lemma~\ref{lem:completion} with $c_0=1$, $c_0=0$ and $c_0=-\rho$ and take for
$C$ and $q_0$ the largest of the three constants obtained. The three inequalities are
\eqref{eq:budget}. If we insert the lower bounds for $e(G)$, each right side becomes at
most $(3-r)k+2C'+C$. The left side is nonnegative for $I=\varnothing$, and hence $r\le3$
for large $q$.
\end{proof}

For a graph on $N+1$ vertices and $r=0$ we have $|S|=|R|+1$. So at least one of the
vertices set aside is left without a row of its own. The next section deals with such a
vertex.

\section{Attaching a vertex}\label{sec:attach}

Let $Q$ be a polarity graph of order $q\ge2$. We delete some of its edges, join a new vertex to some of the old
ones, and ask how many edges we can gain without creating a four-cycle. The answer is two. This bound is due to
Howe, Huffman, Kohlmeyer and Kruer, who obtained it for every graph of diameter at most two in the proof of
\cite[Lemma~2.3]{hhkk}. We repeat the short proof and then determine all cases of equality. Throughout this section $Q$
may have any number of absolute points, and $q$ may be small. We use the facts about absolute points and common
neighbours from Section~\ref{sec:matrices} without further mention.

For a graph $H$ and a vertex $i$ of $H$ we call the vertices that are adjacent to $i$ in $H$ its
\emph{$H$-neighbours}. A spanning subgraph $H$ of $Q$ contains no four-cycle. So if a new vertex is joined to the
elements of a set $T$, every four-cycle passes through the new vertex, and its opposite vertex has two $H$-neighbours
in $T$. Hence there is no four-cycle if and only if every vertex of $Q$ has at most one $H$-neighbour in $T$.

\begin{lemma}[Gain of one vertex {\cite[(2.4)]{hhkk}}]\label{lem:colour}
Let $Q$ be a polarity graph of order $q\ge2$, let $H$ be a spanning subgraph of $Q$ and let $T$ be a set of vertices
of $Q$. Suppose that no four-cycle arises when a new vertex is joined to all elements of $T$ in $H$. Then
\[
 |T|-|E(Q)\setminus E(H)|\le2 .
\]
In other words, the new graph has at most $e(Q)+2$ edges.
\end{lemma}
\begin{proof}
Suppose that the left side is at least three. We give the elements of $T$ different colours. A vertex outside $T$
receives the colour of its $H$-neighbour in $T$, if it has one, and a new colour otherwise. Then we identify the
colours of the two ends of every edge of $Q$ that is missing in $H$. Each of these steps reduces the number of colours
that occur on $T$ by at most one. So at least three colours remain on $T$.

We claim the following. If $x,y\in T$ have different colours, then one of them has an $H$-neighbour in $T$ with the
colour of the other. If $x$ and $y$ are adjacent in $Q$, then the edge $xy$ belongs to $H$, since otherwise the two
colours would have been identified. If they are not adjacent, they have a common neighbour $z$ in $Q$. Suppose that
$z\notin T$. An edge from $z$ to $x$ or $y$ that belongs to $H$ gives $z$ the colour of its other end, and so does a
missing edge. Then $x$ and $y$ would have the same colour. Hence $z\in T$. The edges $zx$ and $zy$ do not both belong to
$H$, because $z$ has at most one $H$-neighbour in $T$. They are not both missing, because then $x$, $z$ and $y$ would have
the same colour. So exactly one of them belongs to $H$, say $zx$. Then $z$ has the colour of $y$ and is an $H$-neighbour
of $x$. This proves the claim.

By the claim there is an edge $uv$ of $H$ with $u,v\in T$ of different colours. Neither $u$ nor $v$ has a further
$H$-neighbour in $T$. Let $w\in T$ have a third colour. By the claim for $w$ and $u$, the vertex $w$ has an $H$-neighbour in
$T$ with the colour of $u$, since $v$ does not have the colour of $w$. In the same way $w$ has an $H$-neighbour in $T$ with
the colour of $v$. So $w$ has two $H$-neighbours in $T$, a contradiction.
\end{proof}

When is the gain exactly two? In Section~\ref{sec:one} we described two operations. In the split \textup{(S)} a vertex $w$
with $N_Q(w)=X\cup Y$, where $|X\cap Y|=1$ and no edge of $Q$ joins $X$ to $Y$, is replaced by two adjacent vertices with the
further neighbours $X$ and $Y$. In \textup{(F)} a vertex is joined to two absolute points $w$ and $z$, to their common
neighbour $b$ and to another neighbour $y$ of $w$. The edge $wb$ is deleted, and so is one of the two edges that join the
common neighbour $c$ of $y$ and $z$ to these two points. We show that there are no other possibilities.

\begin{lemma}[Gaining two edges]\label{lem:forms}
Let $Q$ be a polarity graph of order $q\ge2$, let $H$ be a spanning subgraph of $Q$ and let $T$ be a set of vertices of
$Q$. Join a new vertex to all elements of $T$ in $H$. The resulting graph $G$ has no four-cycle and exactly $e(Q)+2$ edges if
and only if it arises from $Q$ by one of the operations \textup{(S)} and \textup{(F)} of Section~\ref{sec:one}. Here the new
vertex is one of the two copies of $w$ in \textup{(S)}, while the other copy is $w$ itself, and it is the added vertex in
\textup{(F)}.
\end{lemma}
\begin{proof}
Put $m=|T|$ and $d=|E(Q)\setminus E(H)|$. The graph $G$ has the two properties if and only if
\begin{equation}\label{eq:formconditions}
 |N_H(i)\cap T|\le1\quad\text{for every vertex $i$ of $Q$},\qquad d=m-2 .
\end{equation}

\paragraph{The two operations.}
In \textup{(S)} we have $T=X\cup\{w\}$, and the edges from $w$ to $X\setminus Y$ are deleted. So $d=|X|-1=m-2$. In $H$ the
neighbours of $w$ are the elements of $Y$, and only one of them belongs to $X$. Let $i\ne w$. Since $X\subseteq N_Q(w)$ and $Q$
has no four-cycle, $i$ has at most one neighbour in $X$. If $i$ is adjacent to $w$ in $H$, then $i\in Y$, and $i$ has no
neighbour in $X$. This proves \eqref{eq:formconditions}.

In \textup{(F)} the vertices $y$ and $z$ are not adjacent, since $b$ is the only common neighbour of $w$ and $z$. The vertices
$b$ and $y$ are not adjacent either, because they are neighbours of an absolute point. So $c$ is different from $w$ and $b$.
Exactly two edges are deleted, and $m=4$. That no four-cycle arises was shown in Section~\ref{sec:one}.

\paragraph{A row that contains almost all of $T$.}
For the rest of the proof we assume \eqref{eq:formconditions}. Let $M$ be the matrix of $Q$, and put
\[
 L_i=M_i\cap T,\qquad s=\max_i|L_i|,\qquad C=\sum_i\max\{|L_i|-1,0\} .
\]
We have $m\ge2$, and any two elements of $T$ lie in exactly one common row $M_i$. So $s\ge2$. We claim that
\begin{equation}\label{eq:concentration}
 s\ge m-1 .
\end{equation}
By \eqref{eq:formconditions} the edges of $H$ inside $T$ are pairwise disjoint. Let $a$ and $u$ be the numbers of absolute
and of nonabsolute points that they cover. Absolute points are pairwise nonadjacent. So $a\le u$, $a+u\le m$, and $a+u$ is
even. Let $l_i$ be the number of deleted edges from $i$ to $T$. The set $L_i$ consists of the other ends of these edges, of
the $H$-neighbours of $i$ in $T$, of which there is at most one, and of $i$ itself if $i$ is an absolute point in $T$.
Therefore
\begin{equation}\label{eq:formcount}
 \max\{|L_i|-1,0\}\le
 \begin{cases}
 l_i+1&\text{if $i$ is an absolute point covered by an edge of $H$ inside $T$},\\
 l_i&\text{otherwise}.
 \end{cases}
\end{equation}
Each deleted edge is counted in at most two of the numbers $l_i$. So $C\le2d+a=2m-4+a$.

Suppose that $s\le m-2$. First let $s\ge3$ and $|L_i|=s$. The row $i$ contributes $s-1$ to $C$. There are $s(m-s)$ pairs
consisting of an element of $L_i$ and an element of $T\setminus L_i$. Each of them lies in exactly one row $M_j$ with
$j\ne i$. Such a row contains only one element of $L_i$, and so it contains exactly $|L_j|-1$ of these pairs. Hence
\[
 C\ge s-1+s(m-s)=3m-7+(s-3)(m-s-2)\ge3m-7 .
\]
For $s=2$ every pair in $T$ lies in a row of its own, and $C=\binom m2\ge3m-6$, since $m\ge4$. Comparing with the upper bound
for $C$ we get $a\ge m-3$ in both cases. Since $2a\le a+u\le m$, it follows that $4\le m\le6$.

If $m=4$, then $s=2$ and $C=6$, and we obtain $a=u=2$. If $m=5$, then $a\le2$. The value $s=2$ would give $C=10$ and $a\ge4$.
So $s=3$ and $C\ge8$, and hence $a=u=2$. If $m=6$, then $a\le3$. The value $s=2$ would give $C=15$ and $a\ge7$. So $s\ge3$ and
$C\ge11$, and hence $a=u=3$. In all three cases $C=2d+a$. So equality holds in \eqref{eq:formcount} for every $i$, and every
deleted edge has both ends in $T$.

Let $U$ be the set of the $u=a$ nonabsolute points that are covered by an edge of $H$ inside $T$, and put $Z=T\setminus U$. A
nonabsolute point $i\in Z$ has no $H$-neighbour in $T$, so $|L_i|=l_i$. Equality in \eqref{eq:formcount} gives $l_i=0$. Hence
$i$ has no neighbour in $T$ at all. So no two elements of $Z$ are adjacent in $Q$, and only the absolute points in $Z$ can have
neighbours in $U$. For $z\in Z$ let $b_z$ be the number of neighbours of $z$ in $U$. If $z$ is absolute, these neighbours are
pairwise nonadjacent. A pair of elements of $U$ has at most one common neighbour. Therefore
\[
 e(Q[U])+\sum_{z\in Z}\binom{b_z}2\le\binom u2 .
\]
Since $b_z-\binom{b_z}2\le1$, $u=a$ and $|Z|=m-a$, we obtain
\[
 e(Q[T])=e(Q[U])+\sum_{z\in Z}b_z\le\binom a2+m-a .
\]
On the other hand, $a$ edges of $Q$ inside $T$ belong to $H$ and $d=m-2$ are deleted, so $e(Q[T])=a+m-2$. This gives
$(a-1)(a-4)\ge0$, which is false for $a=2$ and $a=3$. So \eqref{eq:concentration} is proved.

\paragraph{The largest row belongs to $T$.}
Choose $w$ with $|L_w|=s$. We show that $w\in T$. Otherwise at least $s-1$ edges from $w$ to $L_w$ are deleted. Since
$s-1\ge m-2=d$, we have $s=m-1$, and no other edges are deleted. Let $z$ be the element of $T\setminus M_w$, and let
$y\in L_w$. If $y\notin M_z$, then $y$ and $z$ have a common neighbour in $Q$. It is different from $w$, so neither of its
edges to $y$ and $z$ is deleted, contrary to \eqref{eq:formconditions}. Hence $L_w\subseteq M_z$. But $M_w$ and $M_z$ have only one
common element, and $s\ge2$. This contradiction shows that $w\in T$.

\paragraph{One element of $T$ sees all others.}
Suppose that $T\setminus\{v\}\subseteq M_v$ for some $v\in T$. At most one of the $m-1$ edges from $v$ to the other elements of
$T$ belongs to $H$. So $m-2=d$ of them are deleted, one belongs to $H$, and no other edge of $Q$ is deleted. Put
$X=T\setminus\{v\}$ and $Y=N_H(v)$. Then $X\cup Y=N_Q(v)$ and $|X\cap Y|=1$. If an edge of $Q$ joined $i\in X$ to $j\in Y$, it
would belong to $H$, and $j$ would have the two $H$-neighbours $i$ and $v$ in $T$. So no edge joins $X$ to $Y$, and $G$ arises
from $Q$ by the operation \textup{(S)} at the vertex $v$.

\paragraph{The remaining case.}
Now suppose that there is no such $v$. If $w$ were not absolute, then $|L_w|\ge m-1$ would give $L_w=T\setminus\{w\}$, which is
excluded. So $w$ is absolute. The set $T\setminus M_w$ is not empty, since otherwise $v=w$ would be such a vertex, and by
\eqref{eq:concentration} it consists of one element $z$. We have $s=m-1$ and $d=s-1$. At most one of the $s-1$ edges from
$w$ to $L_w\setminus\{w\}$ belongs to $H$, so at least $s-2$ of them are deleted. Hence at most one other edge is deleted.

Let $b$ be the common element of $M_w$ and $M_z$. It is different from $w$ and $z$, because $z\notin M_w$. So it is a common
neighbour of $w$ and $z$ in $Q$, and one of the edges $wb$ and $zb$ is deleted.

We say that an element $y$ of $L_w\setminus\{w\}$ is \emph{exceptional} if $z$ is absolute and $y\in M_z$. Let $y$ be an
element of $L_w\setminus\{w\}$ that is not exceptional, and let $c$ be the common element of $M_y$ and $M_z$. Then $c\ne z$,
since otherwise $z$ would be absolute and $y\in M_z$. Also $c\notin M_w$. Indeed, $c=w$ would give $z\in M_w$. If $c\in M_w$
and $c\ne w$, then the different rows $M_c$ and $M_w$ would both contain $w$ and $y$. In particular $c\ne y$. So $c$ is a
common neighbour of $y$ and $z$ in $Q$, and one of the edges $cy$ and $cz$ is deleted. This edge does not join $w$ to
$L_w\setminus\{w\}$. Its only end outside $M_w\cup\{z\}$ is $c$, and $c$ determines $y$ as the common element of $M_c$ and
$M_w$. So different elements $y$ that are not exceptional give different deleted edges. Hence there is at most one such $y$.

We show that $b\in T$. Suppose first that some element $y$ is not exceptional. Then the only deleted edge that does not join
$w$ to $L_w\setminus\{w\}$ is $cy$ or $cz$. It is different from $zb$, because $b\in M_w$ and $c\notin M_w$. So $wb$ is
deleted, and it joins $w$ to an element of $L_w\setminus\{w\}$. If all elements of $L_w\setminus\{w\}$ are exceptional, then
this nonempty set is contained in $M_z$ and hence equal to $\{b\}$.

For $T=\{w,z,b\}$ we would have $T\setminus\{b\}\subseteq M_b$, which is excluded. So $L_w$ contains an element $y$ different
from $w$ and $b$. It does not lie in $M_z$, so it is not exceptional, and it is the only element with this property. Hence
$T=\{w,z,b,y\}$, and $b$ is exceptional, so that $z$ is absolute. The two deleted edges are $wb$ and one of $cy$ and $cz$. This
is the operation \textup{(F)}.
\end{proof}

The simplest example of \textup{(S)} arises when $w$ is absolute and $X$ consists of a single neighbour of $w$. Then no edge is
deleted, and the new vertex is joined to an absolute point and to one of its neighbours. So every polarity graph with $q+1$
absolute points leads to a graph on $N+1$ vertices without a four-cycle that has $E+2$ edges.

\section{The Tur\'an number and recovery of the matrix}\label{sec:turan}

Let $G$ be a graph on $N+1$ vertices without a four-cycle that has about $E$ edges. Lemma~\ref{lem:completion}
provides a matrix $M\in\cM_r(q)$ with $0\le r\le3$ that contains most of $G$. We use the bounds for the trace of $M$
to show that the vertices set aside have large degrees, with one possible exception for $r=0$. They can then be
identified with indices of $M$, and we obtain a subgraph $P$ of $\off$ that contains all but a bounded number of the
edges of $G$. If at most $q-O(1)$ edges of $P$ are missing in $G$, this containment is exact, because an edge
of $G$ outside $P$ would form a four-cycle with one of the many paths of length three in $P$
(Corollary~\ref{cor:forced}).

For $r=1$ the graph $\off$ itself has $N+1$ vertices, and by Corollary~\ref{cor:onecount} it has many more than $E+2$
edges. For $r=2$ and $r=3$ one has to delete one or two vertices to reach $N+1$ vertices. We first show that the
remaining graph is too small to be extremal.

\begin{lemma}[Sizes for two and three extra rows]\label{lem:sizes}
Let $q$ be an even integer with $q\ge4$ or an odd integer with $q\ge13$. Let $r\in\{2,3\}$ and $M\in\cM_r(q)$, and let
$P$ be a graph obtained from $\off$ by deleting $r-1$ vertices. Then $P$ has $N+1$ vertices and at most $E+1$ edges.
\end{lemma}
\begin{proof}
Let $r=2$. Then $\tr M\ge k$ by Proposition~\ref{prop:two}, and \eqref{eq:trcount} gives $2e(\off)\le2E+2k$. The deleted
vertex has degree at least $k-1$ in $\off$. So $2e(P)\le2E+2$.

Let $r=3$, and let $i$ and $j$ be the deleted vertices. The rows $i$ and $j$ of $M$ contain $2k$ ones, and so do the
columns $i$ and $j$. At most three ones are counted twice, because the two rows have at most one common one. Hence
$2e(P)\le(N+3)k-(4k-3)=2E+3$.
\end{proof}

The next proposition contains everything that we need for graphs on $N+1$ vertices. It allows a loss of almost $q/2$
edges, although the theorems of Section~\ref{sec:one} concern graphs with more than $E$ edges. The proof shows why we stop
at $q/2$. A loss of $(\frac12-\eps)q$ edges may lead to about $(1-\eps)q$ missing edges of $P$, and this number has to stay
below the number $q-O(1)$ of edge-disjoint paths of length three.

\begin{proposition}[Structure on $N+1$ vertices]\label{prop:margin}
For every real number $\eps$ with $0<\eps<\frac12$ there are constants $K$ and $q_1$, depending only on $\eps$, such that
the following holds for every integer $q\ge q_1$. Let $G$ be a graph on $N+1=q^2+q+2$ vertices without a four-cycle, and
suppose that $e(G)\ge E-(\frac12-\eps)q$. Then at least one of the following statements holds.
\begin{enumerate}
\item[\textup{(1)}] There are a vertex $x$ of $G$ of degree at most $\frac q2+K$ and a polarity graph $P$ of order $q$ on
the vertices of $G-x$ such that $G-x\subseteq P$.
\item[\textup{(2)}] There are a number $r\in\{1,2,3\}$, a matrix $M\in\cM_r(q)$ and a graph $P$ obtained from $\off$ by
deleting $r-1$ vertices such that $G$ is isomorphic to a spanning subgraph of $P$.
\end{enumerate}
At most $(1-\eps)q+K$ edges of $P$ are missing in $G-x$, respectively in the image of $G$. If $\cM_1(q)=\varnothing$, then
in \textup{(2)} we have $r\ge2$, the graph $P$ has at most $E+1$ edges, and any two distinct nonadjacent vertices of $P$ are
joined in $P$ by at least $q-8$ pairwise edge-disjoint paths of length three.
\end{proposition}
\begin{proof}
We apply Lemma~\ref{lem:completion} with $c_0=1$, $L=\frac12$ and $\tau=\min\{\frac1{100},\frac\eps2\}$ and use its
notation. So $r=1+|R|-|S|$, and $t_a$ is the number of neighbours of $a\in S$ outside $S$. In this proof $O(1)$ stands for a
quantity that is bounded in terms of $\eps$, and $q$ is assumed to be large in terms of $\eps$. Put $\ell=\tr M$. Since
$2(E-e(G))\le(1-2\eps)q$, \eqref{eq:budget} gives
\begin{equation}\label{eq:marginledger}
 \ell+2\sum_{a\in I}(k-t_a)\le(4-r-2\eps)q+O(1)\qquad\text{for every set }I\subseteq S .
\end{equation}
For $I=\varnothing$ we see that $r\le3$. Moreover $\ell\ge k$ for $r\le2$ by Lemma~\ref{lem:zero}, Theorem~\ref{thm:trace} and
Proposition~\ref{prop:two}.

\paragraph{At least one extra row.}
Let $r\ge1$. Then \eqref{eq:marginledger} and the bound for $\ell$ give
\[
 \sum_{a\in I}(k-t_a)\le(1-\eps)q+O(1)\qquad(I\subseteq S).
\]
We use this for sets with one and with two elements and obtain
\[
 t_a\ge\eps q-O(1),\qquad t_a+t_{a'}\ge(1+\eps)q-O(1)\qquad(a,a'\in S,\ a\ne a').
\]
In particular $t_a\ge\tau q$ for every $a\in S$, and by Lemma~\ref{lem:completion}(2) there is an index $\varphi(a)\in R$ whose
row contains all but $O(1)$ of the neighbours of $a$ outside $S$. Two different elements $a$ and $a'$ do not receive the same
index, since this would imply $t_a+t_{a'}\le k+O(1)$ by Corollary~\ref{cor:return}(a). So $\varphi$ is injective on $S$. Put
$\varphi(i)=i$ for the vertices outside $S$, and let $P$ be the subgraph of $\off$ induced on the image of $\varphi$. It has
$N+1$ vertices and arises from $\off$ by deleting $r-1$ vertices. By Corollary~\ref{cor:return}(b) all but $O(1)$ edges of $G$
are mapped to edges of $P$, and the number of edges of $P$ that are not images is at most
\[
 \tfrac12\bigl((3-r)k-\ell\bigr)+E-e(G)+O(1)\le(1-\eps)q+O(1).
\]
This is less than $q-3r$. We apply Corollary~\ref{cor:forced} with $j=r-1$ to the graph that consists of the edges of $P$ that
are images. It shows that all edges of $G$ are mapped to edges of $P$. So \textup{(2)} holds.

\paragraph{No extra row.}
Let $r=0$. Then $|S|=|R|+1$, the graph $\off$ is a polarity graph of order $q$, and $\ell\ge k$. Now \eqref{eq:marginledger} gives
\[
 \sum_{a\in I}(k-t_a)\le(\tfrac32-\eps)q+O(1)\qquad(I\subseteq S).
\]
Choose $x\in S$ with $t_x$ minimal. We use this inequality for $I=\{x,a\}$ and $I=\{x,a,a'\}$, where $a$ and $a'$ are distinct
elements of $S\setminus\{x\}$. Since $t_x\le t_a$ and $t_x\le t_{a'}$, we obtain
\[
 2t_a\ge t_x+t_a\ge(\tfrac12+\eps)q-O(1),\qquad
 \tfrac32(t_a+t_{a'})\ge t_x+t_a+t_{a'}\ge(\tfrac32+\eps)q-O(1).
\]
So $t_a\ge\tau q$ and $t_a+t_{a'}\ge(1+\frac23\eps)q-O(1)$. As before we get an injective map $\varphi:S\setminus\{x\}\to R$. It is
bijective, because the two sets have the same size.

The vertex $x$ has degree at most $\frac q2+O(1)$. Since $|S|=O(1)$, it suffices to show this for $t_x$. It is clear if
$t_x<\tau q$. Otherwise Lemma~\ref{lem:completion}(2) gives an index in $R$ for $x$ as well. This index is $\varphi(a)$ for some
$a\in S\setminus\{x\}$, and by Corollary~\ref{cor:return}(a) we have $2t_x\le t_x+t_a\le k+O(1)$.

Put $\varphi(i)=i$ for the vertices outside $S$. Then $\varphi$ maps the vertices of $G-x$ bijectively onto those of $P=\off$. By
Corollary~\ref{cor:return}(b) with $S'=S\setminus\{x\}$, all but $O(1)$ edges of $G-x$ are mapped to edges of $P$, and the number of
edges of $P$ that are not images is at most
\[
 \tfrac12(3k-\ell)+E-e(G)-(k-t_x)+O(1)\le(\tfrac12-\eps)q+t_x+O(1)\le(1-\eps)q+O(1).
\]
By Corollary~\ref{cor:forced} with $r=j=0$ all edges of $G-x$ are mapped to edges of $P$. If we identify the vertices by means of
$\varphi$, we obtain \textup{(1)}.

\paragraph{The case $\cM_1(q)=\varnothing$.}
Then $r\ge2$ in \textup{(2)}, and $e(P)\le E+1$ by Lemma~\ref{lem:sizes}. By Lemma~\ref{lem:paths} with $j=r-1$ there are at least
$q-3r+1\ge q-8$ edge-disjoint paths of length three between any two distinct nonadjacent vertices of $P$.
\end{proof}

On $N$ vertices the same argument is shorter, because no vertex is left without a row.

\begin{corollary}[Containment on $N$ vertices]\label{cor:planeorder}
For every sufficiently large integer $q$, every graph on $N=q^2+q+1$ vertices that has no four-cycle and at least
$E-\frac q{100}$ edges is contained in a polarity graph of order $q$ on the same vertices. In particular, $\ex(N,C_4)\le E$, and
the graphs on $N$ vertices without a four-cycle that have exactly $E$ edges are precisely the polarity graphs of order $q$ with
exactly $q+1$ absolute points.
\end{corollary}
\begin{proof}
Let $G$ be such a graph. We apply Lemma~\ref{lem:completion} with $c_0=0$ and $L=\tau=\frac1{100}$. Now $r=|R|-|S|$, and
\eqref{eq:budget} gives
\[
 \tr M+2\sum_{a\in I}(k-t_a)\le(1-r)k+\tfrac q{50}+O(1)\qquad(I\subseteq S).
\]
So $r\le1$. If $r=1$, then $\tr M\ge k$ by Theorem~\ref{thm:trace}, which is impossible for large $q$. Hence $r=0$, and $\tr M\ge k$
by Lemma~\ref{lem:zero}. So the sum of the numbers $k-t_a$ over any subset of $S$ is at most $\frac q{100}+O(1)$. As in the
proof of Proposition~\ref{prop:margin} we obtain an injective map $\varphi:S\to R$, and it is bijective because $|S|=|R|$. Together
with the identity outside $S$ it maps the vertices of $G$ bijectively onto those of the polarity graph $P=\off$. By
Corollary~\ref{cor:return}(b) all but $O(1)$ edges of $G$ are mapped to edges of $P$, and at most $\frac q{100}+O(1)$ edges of $P$ are
not images. So Corollary~\ref{cor:forced} proves the first statement. By Lemma~\ref{lem:zero} we have $e(G)\le e(P)\le E$, and
$e(G)=E$ means that $G=P$ and that $P$ has exactly $q+1$ absolute points.
\end{proof}

The second statement is due to F\"uredi. He proved $\ex(N,C_4)\le E$ for every integer $q>13$ \cite{f83,f96}, and the description
of the extremal graphs for large $q$ is attributed to him in \cite[Theorem~1.1 and the paragraph before it]{hmy1}. For large even
$q$ the first statement is contained in a theorem of He, Ma and Yang \cite[Theorem~3.1]{hmy4}, which allows a greater loss of
edges.

We can now determine the extremal graphs on $N+1$ vertices. If one vertex is left over, its contribution is bounded by
Section~\ref{sec:attach}. Otherwise $G$ is contained in one of the graphs $P$ whose sizes we know.

\begin{proof}[Proof of Theorem~\ref{thm:integer}]
Let $q$ be sufficiently large, and let $G$ be a graph on $N+1$ vertices without a four-cycle that has at least $E+2$ edges. We
apply Proposition~\ref{prop:margin} with $\eps=\frac14$.

Suppose first that \textup{(1)} holds, so that $G-x\subseteq P$ for a polarity graph $P$ of order $q$. By Lemma~\ref{lem:colour},
applied to $H=G-x$ and $T=N_G(x)$, and by Lemma~\ref{lem:zero} we have
\[
 E+2\le e(G)\le e(P)+2\le E+2 .
\]
So $e(G)=E+2$ and $e(P)=E$. Hence $P$ has exactly $k$ absolute points, and by Lemma~\ref{lem:forms} the graph $G$ arises from $P$
by one of the operations \textup{(S)} and \textup{(F)}. Now suppose that \textup{(2)} holds. Since $e(G)\ge E+2$, Lemma~\ref{lem:sizes}
excludes $r=2$ and $r=3$. So $G$ is isomorphic to a spanning subgraph of $\off$ for some $M\in\cM_1(q)$.

Let $\cM_1(q)=\varnothing$. Then only the first case occurs. So no graph on $N+1$ vertices without a four-cycle has more than $E+2$
edges, and every graph with $E+2$ edges arises by \textup{(S)} or \textup{(F)} from a polarity graph with exactly $k$ absolute points.
Conversely, all graphs that arise in this way have $E+2$ edges and no four-cycle by Lemma~\ref{lem:forms}. If there is a polarity
graph of order $q$ with exactly $k$ absolute points, then \textup{(S)} can be applied to it, as we saw at the end of
Section~\ref{sec:attach}. This proves (ii).

Let $\cM_1(q)\ne\varnothing$. By Corollary~\ref{cor:onecount} we have $q-1=s^2$ with $s>0$, and every graph $\off$ with
$M\in\cM_1(q)$ has $E+\frac12(q+1-s)>E+2$ edges. So an extremal graph $G$ belongs to the second case. It is isomorphic to a spanning
subgraph of some $\off$ and has at least as many edges, and hence it is isomorphic to $\off$. Since all graphs $\off$ with
$M\in\cM_1(q)$ have the same number of edges, all of them are extremal. This proves (i).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recovery}]
Let $G$ have at least $E+3$ edges. By the preceding proof $G$ is isomorphic to a spanning subgraph of $\off$ for some
$M\in\cM_1(q)$. We index the rows of $M$ by the corresponding vertices of $G$, so that $G\subseteq\off$. By
Corollary~\ref{cor:onecount} at most $\frac12(q+1-s)-3\le q-3$ edges of $\off$ are missing in $G$. So Corollary~\ref{cor:forced} with
$r=1$ and $j=0$ shows that two distinct vertices are adjacent in $\off$ if and only if $G$ contains no path of length three between
them. This determines $M_{ij}$ for $i\ne j$, and the row sums determine the diagonal. In particular, $M$ is unique.
\end{proof}

\section{Prime powers and the remaining primes}\label{sec:primepowers}

For prime powers a polarity graph with the right number of absolute points exists, and only one class of orders can belong
to the exceptional case. This gives Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $q=p^a$ be a sufficiently large power of a prime $p$. By Lemma~\ref{lem:field} there is a polarity graph of order $q$ with
exactly $q+1$ absolute points. If $\cM_1(q)=\varnothing$, then Theorem~\ref{thm:integer}(ii) gives (a).

Suppose that $\cM_1(q)\ne\varnothing$. Then $q=s^2+1$ with $s>0$ by Corollary~\ref{cor:onecount}. By a theorem of Lebesgue
\cite{lebesgue} the number $s^2+1$ is not a proper power of an integer. Hence $a=1$, and $q$ is a prime. The value of
$\ex(N+1,C_4)$ and the extremal graphs are given by Theorem~\ref{thm:integer}(i), and the degrees by
Corollary~\ref{cor:onecount}. This is (b).
\end{proof}

So the exceptional case can occur only for primes of the form $s^2+1$. Those below $500$ are
\[
 2,\ 5,\ 17,\ 37,\ 101,\ 197,\ 257,\ 401 .
\]
It is not known whether there are infinitely many of them. The set $\cM_1(5)$ is empty by \cite[Theorem~2.6]{abw}, and
$\cM_1(257)$ and $\cM_1(401)$ are empty by Remark~\ref{rem:payne}. The two alternatives in Theorem~\ref{thm:main} are far
apart, since $\frac12(q+1-s)$ grows like $q/2$.

\paragraph{One edge above the maximum.}
We still have to check the example behind the entry $1$ of Table~\ref{tab:oneedge}. It comes from the proof of
\cite[Proposition~10.3]{hmy1}. Let $q$ be a large prime power with $\cM_1(q)=\varnothing$, and take a polarity graph of order $q$ with
exactly $q+1$ absolute points. Replace an absolute point $w$ by two adjacent vertices $w'$ and $w''$, join two of its neighbours,
$r_1$ and $r_2$, to both of them, and join each of its other neighbours to exactly one of them. The new graph has $E+3$ edges. Since
the polarity graph has no four-cycle, every four-cycle of the new graph contains both $w'$ and $w''$. It does not contain the edge
$w'w''$, because no two neighbours of the absolute point $w$ are adjacent. So $w'$ and $w''$ are opposite vertices, and the only
four-cycle is $w'r_1w''r_2$. By Theorem~\ref{thm:main} the maximum without a four-cycle is $E+2$. Hence the smallest number of
four-cycles one edge above the maximum is exactly one.

We return to graphs on $N$ vertices. Theorem~\ref{thm:nthreshold} shows that the same matrices decide how far a graph may be from
the extremal number and still reveal a projective plane.

\section{The sharp containment threshold on \texorpdfstring{$N$}{N} vertices}\label{sec:nthreshold}

How many edges force a graph on $N$ vertices without a four-cycle into a polarity graph? By Corollary~\ref{cor:planeorder} a loss
of $q/100$ edges is harmless. In Theorem~\ref{thm:nthreshold} the loss may be close to $q$. This is also about the number of
edge-disjoint paths of length three between two nonadjacent vertices. So the argument of Section~\ref{sec:turan} does not suffice,
and the critical case is that of a single vertex with wrong neighbours. We study it first. Then we prove containment above the
threshold, and finally we describe the graphs at the threshold. In this section a polarity graph may have any number of absolute
points.

\subsection{Changes at one vertex}\label{sec:star}

Suppose that all edges of $G$ outside a polarity graph $P$ have a common end $x$. We show that $G$ then has at least $q-2$ fewer edges
than $P$. If there is only one edge outside $P$, this follows from the paths of length three. If there are several, we use the bound
for the gain of a vertex in Lemma~\ref{lem:colour}, or we count the edges of $P$ that must be missing because two neighbours of $x$
have no second common neighbour in $G$.

\begin{lemma}[Changing one neighbourhood]\label{lem:star}
Let $P$ be a polarity graph of order $q\ge2$, and let $G$ be a graph on the same vertices without a four-cycle. Suppose that there
is a vertex $x$ with $G-x\subseteq P-x$, but that $G$ is not contained in $P$. Then
\[
 e(G)\le e(P)-q+2 .
\]
\end{lemma}
\begin{proof}
Let $M$ be the matrix of $P$. Put $T=N_G(x)$, $Y=T\cap M_x$, $Z=T\setminus M_x$, $a=|Y|$, $b=|Z|$ and $t=a+b$. Then $b\ge1$. Let
$m$ be the number of edges of $P-x$ that are missing in $G$. We have $e(G)=e(P)-d_P(x)-m+t$, where $d_P(x)$ is $q$ if $x$ is
absolute and $q+1$ otherwise. So we have to show that
\begin{equation}\label{eq:stargoal}
 t-m\le2\ \text{ if $x$ is absolute},\qquad t-m\le3\ \text{ otherwise}.
\end{equation}
As $G$ has no four-cycle, every vertex $i\ne x$ has at most one $G$-neighbour in $T$. We shall also use the facts about absolute points
and common neighbours in polarity graphs that were noted in Section~\ref{sec:matrices}.

\paragraph{One edge outside $P$.}
Let $b=1$, and let $xz$ be the edge of $G$ outside $P$. By Lemma~\ref{lem:paths} there are at least $q-1$ edge-disjoint paths of
length three from $x$ to $z$ in $P$. Each of them contains an edge that is missing in $G$. So at least $q-1$ edges of $P$ are
missing in $G$, and only one edge of $G$ lies outside $P$. This gives $e(G)\le e(P)-(q-1)+1$. From now on let $b\ge2$.

\paragraph{At most two old neighbours.}
Let $a\le2$. We take $G-x$ and add $x$ with all edges of $P$ at $x$, except for one edge from $x$ to $Y$ if $a=2$. In the
resulting graph $H\subseteq P$ every vertex has at most one neighbour in $T$. So no four-cycle arises if a new vertex is joined to
all elements of $T$ in $H$. Lemma~\ref{lem:colour} gives $t-m\le2$ if $a\le1$, and $t-(m+1)\le2$ if $a=2$. This proves
\eqref{eq:stargoal} unless $x$ is absolute and $a=2$.

\paragraph{The vertex $x$ is not absolute.}
Let $a\ge3$. We count the pairs in $Y\times Z$ that have a common neighbour in $P$. Let $z\in Z$. Since $|M_z\cap M_x|=1$, all but
at most one $y\in Y$ are nonadjacent to $z$ in $P$, and then $y$ and $z$ have a common neighbour. So there are at least $b(a-1)$
such pairs. On the other hand, let $i$ be a vertex that is adjacent in $P$ to an element of $Y$ and to $f\ge1$ elements of $Z$. Then
$i\ne x$, and $i$ is adjacent to only one element of $Y$, because $x$ and $i$ have at most one common neighbour. So $i$ is the
common neighbour of $f$ pairs. At least $f$ of its $f+1$ edges to $T$ are missing in $G$. Every missing edge is counted for at most
two vertices $i$. Therefore
\[
 b(a-1)\le2m .
\]
Since $b(a-1)-2(t-3)=(a-3)(b-2)\ge0$, this gives $t-3\le m$.

\paragraph{The vertex $x$ is absolute.}
Let $a\ge2$. We claim that
\begin{equation}\label{eq:starabs}
 ab\le2m .
\end{equation}
Since $ab-2(t-2)=(a-2)(b-2)\ge0$, this implies $t-2\le m$. The elements of $Y$ are neighbours of an absolute point. So they are not
absolute and pairwise nonadjacent. Let $A$ be the set of all vertices $i\ne x$ that have a neighbour in $Y$ with respect to $P$.
This neighbour is unique, and $A\cap Y=\varnothing$. We call an ordered pair $(i,z)$ with $i\in A$ and $z\in Z$ an \emph{arc from
$i$ to $z$} if $iz$ is an edge of $P$. Let $\beta$ be the number of arcs, and let $o$ be the number of arcs from vertices outside
$T$. Let $Z_0$ and $Z_1$ be the sets of absolute and of nonabsolute points in $A\cap Z$, and put $\sigma=|Z_0|$ and $\rho=|Z_1|$.

If $(i,z)$ is an arc, then $i$ is the common neighbour of $z$ and an element of $Y$. Conversely, a common neighbour of $y\in Y$ and
$z\in Z$ is different from $x$ and belongs to $A$. So the arcs correspond to the pairs in $Y\times Z$ that have a common neighbour in
$P$. A pair $(y,z)$ has no common neighbour if and only if $y$ and $z$ are adjacent and $z$ is absolute, that is, if $z\in Z_0$ and $y$ is
the neighbour of $z$ in $Y$. Hence
\[
 \beta=ab-\sigma .
\]

If $f\ge1$ arcs start at $i\in A$, then $i$ has $f+1$ neighbours in $T$ with respect to $P$, and at least $f$ edges from $i$ to $T$
are missing in $G$. If $f\ge1$ elements of $A\cap Z$ are adjacent to $y\in Y$, then at least $f-1$ edges from $y$ to $T$ are missing
in $G$. We add up these lower bounds over all $i\in A$ and all $y\in Y$. The first ones have the sum $\beta$, and the second ones have
a sum that is at least $0$ and at least $\sigma+\rho-a$. Since $A$ and $Y$ are disjoint, a missing edge with both ends in $T$ is counted
at most twice, and a missing edge with only one end in $T$ at most once. There are at least $o$ missing edges of the second kind. Hence
\begin{equation}\label{eq:startwo}
 2m\ge\beta+o\qquad\text{and}\qquad 2m\ge\beta+o+(\sigma+\rho-a).
\end{equation}

If $\sigma=0$, then $2m\ge\beta=ab$. Let $\sigma\ge1$, and let $z\in Z_0$. Then $z$ has a neighbour in $Y$, and it has common
neighbours with the $a-1$ other elements of $Y$. These common neighbours are distinct, they are not absolute, because they are adjacent
to the absolute point $z$, and there is an arc from each of them to $z$. We call them the $a-1$ \emph{starting points} for $z$. They
belong to $A$, so those that lie in $T$ belong to $Z_1$.

If $\rho=0$, then no starting point lies in $T$. So $o\ge(a-1)\sigma\ge\sigma$, and $2m\ge\beta+\sigma=ab$.

Let $\rho\ge1$. By the second inequality in \eqref{eq:startwo} it suffices to show that $o\ge a-\rho$. Fix $z\in Z_0$. If $z$ is not
adjacent to all elements of $Z_1$, then at most $\rho-1$ starting points for $z$ lie in $T$, and $o\ge(a-1)-(\rho-1)$. Suppose that $z$
is adjacent to all elements of $Z_1$. Since $z$ is absolute, no two elements of $Z_1$ are adjacent. There are at least $a-1-\rho$ arcs
from vertices outside $T$ to $z$, and we have to find one more arc from a vertex outside $T$. Choose $v\in Z_1$, and let $y\in Y$ be its
neighbour. Both are nonabsolute and they are adjacent, so they have a common neighbour $j$ in $P$. It is different from $x$, because
$v\notin M_x$. It is not absolute, because its neighbours $v$ and $y$ are adjacent. So $j\in A\setminus Z_0$. Moreover $j\notin Z_1$,
because $j$ is adjacent to $v\in Z_1$. Hence $j\notin T$, and $(j,v)$ is an arc from a vertex outside $T$ that does not end at $z$. So
$o\ge a-\rho$ in this case, too. This proves \eqref{eq:starabs}.
\end{proof}

\subsection{Containment above the threshold}\label{sec:above}

If only a small proportion of the edges of $G$ lies outside $P$, then these edges must have a common vertex. So the lemma just proved
applies and shows that there are no such edges at all.

\begin{lemma}[Few edges outside a polarity graph]\label{lem:close}
Let $q$ be a sufficiently large integer, let $P$ be a polarity graph of order $q$, and let $G$ be a graph on the same vertices without
a four-cycle that has more than $E-q+2$ edges. If at most $q/8$ edges of $G$ lie outside $P$, then $G\subseteq P$.
\end{lemma}
\begin{proof}
Let $m$ be the number of edges of $P$ that are missing in $G$. Since $e(P)\le E$ by Lemma~\ref{lem:zero} and $e(G)\ge E-q+3$, we have
$m\le q-3+\frac q8<\frac98q$.

Suppose that there are edges of $G$ outside $P$. Let $uv$ be one of them, and let $U_{uv}$ consist of $u$, $v$ and all their neighbours
in $P$. By Lemma~\ref{lem:paths} there are at least $q-1$ edge-disjoint paths of length three from $u$ to $v$ in $P$. All their edges
have both ends in $U_{uv}$, and each path contains an edge that is missing in $G$. So at least $q-1$ missing edges lie inside $U_{uv}$.

We show that all edges of $G$ outside $P$ have a common vertex. Otherwise there are such edges $uv$, $e$ and $e'$ with $u\notin e$ and
$v\notin e'$, where $e=e'$ is allowed. Consider the three sets $U_{uv}$, $U_e$ and $U_{e'}$,
counting $U_e$ twice if $e=e'$. Let $n$ be the number of missing edges that lie inside all three. Every other missing edge lies inside at most two of them. Hence $3(q-1)\le2m+n$, and $n\ge3(q-1)-\frac94q=\frac34q-3$. On the
other hand, the three sets have at most $12$ common elements. Indeed, for two distinct vertices of $P$ the sets consisting of the vertex
and its neighbours have at most three common elements. So at most six elements of $U_e$ are equal or adjacent to $u$, and at most six
elements of $U_{e'}$ are equal or adjacent to $v$. It follows that $n\le\binom{12}2$, which is false for large $q$.

So there is a vertex $x$ with $G-x\subseteq P-x$. As $G$ is not contained in $P$, Lemma~\ref{lem:star} gives $e(G)\le e(P)-q+2\le E-q+2$.
This contradicts the assumption.
\end{proof}

We combine this lemma with the completion lemma of Section~\ref{sec:completion}. If a graph above the threshold is contained in no polarity
graph, then it comes from a matrix with one extra row.

\begin{theorem}[Containment above the threshold]\label{thm:threshold}
Let $q$ be a sufficiently large integer, and let $G$ be a graph on $N=q^2+q+1$ vertices without a four-cycle that has more than $E-q+2$
edges. Then at most one polarity graph of order $q$ on the same vertices contains $G$. If there is none, then there are a matrix
$M\in\cM_1(q)$ and an index $i$ such that $G$ is isomorphic to a subgraph of the graph obtained from $\off$ by deleting the vertex $i$.
\end{theorem}
\begin{proof}
First let $P$ be a polarity graph of order $q$ on the vertices of $G$ that contains $G$. Since $e(P)\le E$, at most $q-3$ edges of $P$ are
missing in $G$. By Corollary~\ref{cor:forced} two distinct vertices are adjacent in $P$ if and only if $G$ contains no path of length three
between them. So $P$ is determined by $G$, and the first statement is proved. It remains to show that $G$ is contained in a polarity graph on
the same vertices or has the form described in the second statement.

We apply Lemma~\ref{lem:completion} with $c_0=0$, $L=1$ and $\tau=\frac1{100}$ and use its notation. So $r=|R|-|S|$. In this proof $O(1)$
stands for a quantity bounded by an absolute constant. Put $\ell=\tr M$. Since $E-e(G)\le q-3$, \eqref{eq:budget} gives
\begin{equation}\label{eq:nbudget}
 \ell+2\sum_{a\in I}(k-t_a)\le(3-r)k+O(1)\qquad\text{for every set }I\subseteq S .
\end{equation}
Hence $0\le r\le3$. As before, $\ell\ge k$ for $r\le2$ by Lemma~\ref{lem:zero}, Theorem~\ref{thm:trace} and Proposition~\ref{prop:two}.

\paragraph{No extra row.}
Let $r=0$. Then $|S|=|R|$, and $\off$ is a polarity graph. If $S$ is empty, then so is $R$, and $G\subseteq\off$ by
Lemma~\ref{lem:completion}(1). Let $S$ be nonempty, and choose $x\in S$ with $t_x$ minimal. By \eqref{eq:nbudget} the sum of the numbers
$k-t_a$ over any subset of $S$ is at most $k+O(1)$. We use this for $\{x,a\}$ and $\{x,a,a'\}$, where $a$ and $a'$ are distinct elements
of $S\setminus\{x\}$. Since $t_x$ is minimal, we obtain
\[
 2t_a\ge t_x+t_a\ge k-O(1),\qquad\tfrac32(t_a+t_{a'})\ge t_x+t_a+t_{a'}\ge2k-O(1).
\]
As in the proof of Proposition~\ref{prop:margin}, Lemma~\ref{lem:completion}(2) and Corollary~\ref{cor:return}(a) give an injective map
$\varphi:S\setminus\{x\}\to R$. Exactly one index $u_0\in R$ is not in its image. We put $\varphi(x)=u_0$ and $\varphi(i)=i$ for the
vertices outside $S$, and we identify the vertices of $G$ with the indices of $M$ by means of this bijection.

Suppose first that $t_x\ge\tau q$ and that $M_{u_0j}=1$ for all but at most $C$ of the neighbours $j$ of $x$ outside $S$, where $C$ is the
constant of Lemma~\ref{lem:completion}. Then Corollary~\ref{cor:return}(b) applies to all of $S$ and shows that only $O(1)$ edges of $G$ lie
outside $\off$. So $G\subseteq\off$ by Lemma~\ref{lem:close}.

Otherwise we have $t_x\le\frac q2+O(1)$. This is clear if $t_x<\tau q$. If $t_x\ge\tau q$, then the index that
Lemma~\ref{lem:completion}(2) provides for $x$ is not $u_0$, so it is $\varphi(a)$ for some $a\in S\setminus\{x\}$. By
Corollary~\ref{cor:return}(a) we then have $2t_x\le t_x+t_a\le k+O(1)$. Now we apply Corollary~\ref{cor:return}(b) to $S\setminus\{x\}$. All
but $O(1)$ edges of $G-x$ lie in $\off-x$, and the number of edges of $\off-x$ that are missing in $G-x$ is at most
\[
 \tfrac12(k-\ell)+E-e(G)-(k-t_x)+O(1)\le t_x+O(1)\le\tfrac q2+O(1).
\]
By Corollary~\ref{cor:forced} with $r=0$ and $j=1$ we have $G-x\subseteq\off-x$. If $G$ were not contained in $\off$, then
Lemma~\ref{lem:star} would give $e(G)\le E-q+2$, contrary to the assumption. So $G\subseteq\off$.

\paragraph{At least one extra row.}
Let $r\ge1$. Since $\ell\ge k$ for $r\le2$, \eqref{eq:nbudget} shows that the sum of the numbers $k-t_a$ over any subset of $S$ is at most
$\frac k2+O(1)$. So $t_a\ge\frac k2-O(1)$ for $a\in S$, and $t_a+t_{a'}\ge\frac32k-O(1)$ for distinct $a,a'\in S$. As before we obtain an
injective map $\varphi:S\to R$, which we extend by the identity. Let $I_0$ be the set of the $r$ indices in $R$ that are not in its image,
and let $P$ be the graph obtained from $\off$ by deleting $I_0$. By Corollary~\ref{cor:return}(b) all but $O(1)$ edges of $G$ are mapped to
edges of $P$, and the number of edges of $P$ that are not images is at most
\[
 \tfrac12\bigl((1-r)k-\ell\bigr)+E-e(G)+O(1)\le\tfrac q2+O(1).
\]
By Corollary~\ref{cor:forced} with $j=r$ all edges of $G$ are mapped to edges of $P$.

For $r=1$ the graph $G$ has the form described in the second statement. We show that $r=2$ and $r=3$ do not occur, because $P$ has too few
edges. Let $\gamma$ be the number of ones of $M$ in $I_0\times I_0$. Two rows have at most one common one, and so \eqref{eq:union} gives
$\gamma\le r+\binom r2$, that is, $\gamma\le3$ for $r=2$ and $\gamma\le6$ for $r=3$. The matrix $M$ has $(N+r)k-2rk+\gamma=(N-r)k+\gamma$ ones
outside the rows and columns indexed by $I_0$, and at least $\ell-r$ of them lie on the diagonal. For $r=2$ we use $\ell\ge k$ and obtain
$2e(P)\le(N-2)k+3-(k-2)=(N-3)k+5$. For $r=3$ we have $2e(P)\le(N-3)k+6$. In both cases
\[
 2e(P)\le(N-3)k+6=2(E-q+2)<2e(G),
\]
although all edges of $G$ are mapped to edges of $P$. This is a contradiction.
\end{proof}

\subsection{Graphs at the threshold}\label{sec:atthreshold}

It remains to show that Theorem~\ref{thm:nthreshold} is sharp. If there is a polarity graph with $q+1$ absolute points, we change the
neighbourhood of one of them. He, Ma and Yang describe a similar graph with $E-q+1$ edges and state without proof that containment can
also fail with $E-q+2$ edges \cite[p.~2 and footnote~1]{hmy1}.

\begin{proposition}[A graph that leaves every polarity graph]\label{prop:rewire}
Let $q\ge2$ be an integer, and suppose that there is a polarity graph of order $q$ with exactly $q+1$ absolute points. Then there is a graph
on $N=q^2+q+1$ vertices without a four-cycle that has $E-q+2$ edges and is contained in no polarity graph of order $q$.
\end{proposition}
\begin{proof}
Let $P$ be the given polarity graph. By Lemma~\ref{lem:zero} it has $E$ edges. Let $x$ and $w$ be two absolute points. They are not adjacent
and have exactly one common neighbour. Since $w$ has $q\ge2$ neighbours, one of them, say $y$, is not adjacent to $x$. We delete the $q$ edges
at $x$ and join $x$ to $w$ and $y$. The new graph has $E-q+2$ edges. Since $w$ is absolute and adjacent to $y$, the vertices $w$ and $y$ have no
common neighbour in $P$. So no four-cycle arises. The vertex $y$ is not absolute, and its degree is now $q+2$. But no vertex of a polarity graph
of order $q$ has a degree greater than $q+1$.
\end{proof}

If $\cM_1(q)$ is nonempty, a better example arises by deleting a vertex from a graph $\off$ with $M\in\cM_1(q)$. The following proof shows that
in this case all graphs at the threshold are obtained in this way.

\begin{proof}[Proof of Theorem~\ref{thm:nthreshold}]
Let $q$ be sufficiently large, and let $G$ be a graph on $N$ vertices without a four-cycle that is contained in no polarity graph of order $q$.
If $e(G)\le E-q+2$, then $e(G)\le X-q$, because $X\ge E+2$. If $e(G)>E-q+2$, then Theorem~\ref{thm:threshold} provides a matrix $M\in\cM_1(q)$
and an index $i$ such that $G$ is isomorphic to a subgraph of the graph obtained from $\off$ by deleting $i$. In this case $e(\off)=X$ by
Theorem~\ref{thm:integer}(i), the vertex $i$ has degree $k-M_{ii}$ in $\off$, and
\begin{equation}\label{eq:onecut}
 e(G)\le X-k+M_{ii}\le X-q .
\end{equation}
So $G$ has at most $X-q$ edges in all cases. In other words, every graph on $N$ vertices without a four-cycle that has more than $X-q$ edges is
contained in a polarity graph of order $q$. Since $X-q\ge E-q+2$, this polarity graph is unique by Theorem~\ref{thm:threshold}.

We show that the bound is attained. If $\cM_1(q)=\varnothing$, then $X=E+2$ by Theorem~\ref{thm:integer}(ii), and there is a polarity graph of
order $q$ with exactly $q+1$ absolute points. Proposition~\ref{prop:rewire} gives the required graph with $X-q$ edges.

Let $\cM_1(q)\ne\varnothing$. Then $X>E+2$ by Theorem~\ref{thm:integer}(i) and Corollary~\ref{cor:onecount}. Let $M\in\cM_1(q)$ and let $i$ be an
index with $M_{ii}=1$. Such an index exists, because $\tr M>0$. Let $G$ be the graph obtained from $\off$ by deleting $i$. It has
$X-(k-1)=X-q$ edges. By Lemma~\ref{lem:paths} any two distinct nonadjacent vertices of $G$ are joined in $G$ by a path of length three. So no edge
can be added to $G$ without creating a four-cycle, and a polarity graph that contains $G$ would be equal to $G$. By Corollary~\ref{cor:onecount} the
number $q$ is not a square, and so every polarity graph of order $q$ has exactly $E$ edges by Lemma~\ref{lem:zero}. But
$X-q=E+\frac12(q+1-s)-q<E$, where $s^2=q-1$. Hence $G$ is contained in no polarity graph of order $q$.

It remains to prove the last statement. Let $X>E+2$, and let $G$ be a graph with $X-q$ edges and without a four-cycle that is contained in no
polarity graph of order $q$. Then $e(G)>E-q+2$, and equality holds in \eqref{eq:onecut}. So $M_{ii}=1$, and $G$ is isomorphic to the graph obtained
from $\off$ by deleting $i$. Conversely, we have just seen that all these graphs have the required properties.
\end{proof}

\section{Questions}\label{sec:questions}

\paragraph{Is there a matrix with one extra row?}
The only thing missing for a uniform statement in Theorem~\ref{thm:main} is an
answer to the following question. \emph{Is $\cM_1(q)$ nonempty for some prime
$q=s^2+1$ with $q>5$?} If it is empty for all large primes of this form, then
$\ex(N+1,C_4)=E+2$ for every large prime power $q$. This would follow from
Payne's conjecture that there are no regular antipodal planes of order $q>3$
\cite{payne}. One matrix for a large prime $q=s^2+1$, on the other hand, would
raise the extremal number at this order to $E+\frac12(q+1-s)$.

The question can be stated in terms of smaller matrices. Let $M\in\cM_1(q)$, and
put the two indices of every pair of disjoint rows next to each other. Since $M$
commutes with $B$ and disjoint rows have no common one, $M$ is then composed of
blocks
\[
 \begin{pmatrix}0&0\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Write $0$, $1$ and $-1$ for these blocks. The result is a symmetric matrix $D$ of
order $\frac12(q^2+q+2)$. Let $|D|$ be the matrix of the absolute values of its
entries. Restricting $M^2=qI+J-B$ to the two eigenspaces of $B$ we obtain
\[
 D^2=(q+1)I,\qquad |D|^2=(q-1)I+2J .
\]
Conversely, every symmetric matrix $D$ with entries $0$ and $\pm1$ that satisfies
these two equations gives a matrix in $\cM_1(q)$. The second equation says that
$|D|$ is the incidence matrix of a symmetric design in which any two blocks have
exactly two common points. So we ask for such a design with a polarity whose
incidence matrix can be signed symmetrically with orthogonal rows. Without symmetry, the design already occurs in \cite[pp.~276--277]{payne}. The
correspondence between antipodal planes and signed designs is due to Biggs and Ito
\cite{biggsito} and, in matrix form, to Adriaensen, Bamberg and Williford
\cite[Theorem~2.2]{abw}.

The conditions of Section~\ref{sec:trace} do not decide the question. For a large
prime $q=s^2+1$ they determine the spectrum of $M$. The eigenvalue $q+1$ is
simple. If $m=\frac14(q^2+q+2)$, then $s$ has multiplicity $m$, $-s$ has
multiplicity $m-1$, and each of $\pm\sqrt{q+1}$ has multiplicity $m$. All these
numbers are integers, and the traces of $M$ and $M^2$ have the right values. The
first prime beyond the range $4\le q\le14$ settled in
\cite[Corollary~2.9]{abw} is $q=17$. Here $|D|$ would be a design on
$154$ points with blocks of size $18$. The criterion in
Remark~\ref{rem:payne} excludes some primes, but it does not apply
when $q\equiv5\pmod8$.

\paragraph{How large must $q$ be?}
\emph{Does Theorem~\ref{thm:main} hold for every prime power $q\ge4$?} For $q=4$
and $q=5$ the recorded values $52$ and $92$ agree with $E+2$, whereas for $q=3$
the value $27$ is $E+3$ \cite{oeis}. F\"uredi's theorem on $N$ vertices holds for
every prime power $q\ge14$ \cite{f96}. Theorem~\ref{thm:trace} applies
for $q\ge100$, and Proposition~\ref{prop:two} applies for even $q\ge4$
and odd $q\ge13$. The attachment argument has no lower bound on $q$.
The main obstacle to a useful numerical threshold is the size of the
constants in Section~\ref{sec:completion}. They can be computed in
principle, but one would need tighter control on the number of vertices
set aside to reach small orders.

\appendix
\section{Two extra rows in every even order}\label{app:even}

This appendix completes the proof of Proposition~\ref{prop:two}. We show that for even $q$ no
arithmetic condition is needed.

\begin{theorem}[Two extra rows, every even order]\label{thm:even}
Let $q\ge4$ be an even integer and let $M\in\cM_2(q)$. So $M$ is a symmetric zero--one matrix of
order $q^2+q+3$ with $q+1$ ones in every row, and any two distinct rows have at most one common
one. Then $\tr M\ge q+1$.
\end{theorem}

The bound fails for $q=2$. Let the rows of a matrix of order nine, indexed by $0,1,\dots,8$, be the sets
\[
\begin{array}{lll}
M_0=\{1,2,3\},&M_1=\{0,1,4\},&M_2=\{0,5,6\},\\
M_3=\{0,7,8\},&M_4=\{1,5,7\},&M_5=\{2,4,6\},\\
M_6=\{2,5,8\},&M_7=\{3,4,8\},&M_8=\{3,6,7\}.
\end{array}
\]
This matrix belongs to $\cM_2(2)$ and has trace one. The pairs of disjoint rows form a cycle of length six
and a triangle.

We use the notation of Section~\ref{sec:two}. In particular, $B$ is the adjacency matrix of the graph in which
two indices are adjacent if their rows are disjoint. This graph is a union of cycles. By
Proposition~\ref{prop:eventrace} we may assume that one of them has even length, and then $q-2$ is a square by
Lemma~\ref{lem:turn}. In this case we prove the following stronger statement.

\begin{lemma}[Trace zero on eigenspaces]\label{lem:tracezero}
Let $q\ge4$ be an even integer and let $M\in\cM_2(q)$. Suppose that the graph $B$ of pairs of disjoint rows has a
cycle of even length. Then for every eigenvalue $\lambda\ne2$ of $B$ the trace of $M$ on the eigenspace of $\lambda$ is
zero.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:even} from Lemma~\ref{lem:tracezero}]
If all cycles of $B$ have odd length, we use Proposition~\ref{prop:eventrace}. Otherwise let $\theta$ be the trace of $M$
on the eigenspace of $2$. Lemma~\ref{lem:tracezero} gives $\tr M=\theta$ and $\tr(MB)=2\theta$. So the numbers
$t_i=(MB)_{ii}$ add up to $2\tr M$, and at most $2\tr M$ of them are equal to one. Now Lemma~\ref{lem:evencount} shows that
$\tr M\ge q+1$.
\end{proof}

On the eigenspace of $\lambda\ne2$ the matrix $M$ has the eigenvalues $\pm\sqrt{q-\lambda}$, and we have to show that they
have the same multiplicity. If $q-\lambda$ is not a square in $\Q(\lambda)$, this is Lemma~\ref{lem:nonsquare}. In the
other cases we reduce modulo a prime divisor of two. There the two eigenvalues coincide, and the matrices
$M-\sqrt{q-\lambda}\,I$ and $M+\sqrt{q-\lambda}\,I$ have the same reduction. Hence a lower bound for the rank of this one
matrix is a lower bound for both multiplicities. We show that its rank is half of the dimension, which is just enough.

\subsection{A rank modulo two}\label{app:rank}

Let $\mathbb K$ be a field of characteristic two and let $\eta\in\mathbb K$ be an element of odd multiplicative order
$d\ge5$. Put
\[
 \lambda_0=\eta+\eta^{-1},\qquad\mu=\eta^{(d+1)/2}+\eta^{-(d+1)/2} .
\]
Then $\mu^2=\lambda_0$. Moreover $\lambda_0\ne0$ and $\lambda_0\ne1$, since otherwise $\eta^2=1$ or $\eta^3=1$.

Let $q\ge0$ be an even integer and $M\in\cM_2(q)$, where $\cM_2(0)$ is again the set of symmetric permutation matrices of
order three. For $j\ge0$ let $K_j(M)$ be the space of all vectors $x$ over $\mathbb K$, indexed by the rows of $M$, with
$Bx=\lambda_0x$ that vanish on every cycle of $B$ whose length is not divisible by $2^jd$. On a cycle the equation
$Bx=\lambda_0x$ reads $x_{i+1}+x_{i-1}=\lambda_0x_i$. Its solutions are the linear combinations of $\eta^i$ and $\eta^{-i}$,
where $i$ counts the steps from a fixed element of the cycle. Since $\eta^2\ne1$, a solution other than zero has the length
$m$ of the cycle as a period only if $d$ divides $m$. So the vectors $(\eta^i)$ and $(\eta^{-i})$ on the cycles whose
length is divisible by $2^jd$ form a basis of $K_j(M)$, and $K_0(M)$ is the whole eigenspace of $\lambda_0$. Its elements
satisfy $\one^{\mathsf T}x=0$, because $\lambda_0\one^{\mathsf T}x=\one^{\mathsf T}Bx=2\cdot\one^{\mathsf T}x=0$.

Put $\Theta=M-\mu I$. Signs do not matter over $\mathbb K$, and $q$ is even. So \eqref{eq:missing} gives
\begin{equation}\label{eq:theta}
 \Theta^2y=(M^2+\mu^2I)y=(B-\lambda_0I)y\qquad\text{if }\one^{\mathsf T}y=0 .
\end{equation}
In particular $\Theta^2=0$ on $K_0(M)$. So the rank of $\Theta$ on $K_0(M)$ is at most half of the dimension. The next
lemma shows that it is not smaller. We need the same statement for the subspaces $K_j(M)$, because the order of a root of
unity may be even in characteristic zero.

\begin{lemma}[Rank modulo two]\label{lem:rank}
Let $q\ge0$ be an even integer and let $M\in\cM_2(q)$, where $\cM_2(0)$ is the set of symmetric permutation matrices of
order three. Let $B$ be the graph of pairs of disjoint rows of $M$. Let $\mathbb K$ be a field of characteristic two, and let
$\eta\in\mathbb K$ have odd multiplicative order $d\ge5$. Put $\lambda_0=\eta+\eta^{-1}$ and
$\mu=\eta^{(d+1)/2}+\eta^{-(d+1)/2}$, so that $\mu^2=\lambda_0$. For $j\ge0$ let $K_j(M)$ be the space of all vectors $x$ over
$\mathbb K$ with $Bx=\lambda_0x$ that vanish on every cycle of $B$ whose length is not divisible by $2^jd$. Then
$\Theta=M-\mu I$ maps $K_j(M)$ into itself, and the kernel of $\Theta$ on $K_j(M)$ is equal to $\Theta(K_j(M))$. In particular,
the rank of $\Theta$ on $K_j(M)$ is half of the dimension of $K_j(M)$.
\end{lemma}
\begin{proof}
We use induction on $q$. For $q=0$ the graph $B$ is a triangle, and all spaces $K_j(M)$ are zero. Let $q\ge2$. Since
$\Theta^2=0$ on $K_0(M)$, we only have to show that $\Theta$ maps $K_j(M)$ into itself and that the kernel of $\Theta$ on
$K_j(M)$ is contained in $\Theta(K_j(M))$. The matrix $M$ commutes with $B$, and so $\Theta$ maps $K_0(M)$ into itself.

\paragraph{All cycles are odd.}
Then $K_j(M)=0$ for $j\ge1$, and we consider $j=0$. Let $L$ be the least common multiple of the lengths of the cycles, and
put $u=(L+1)/2$ and $P=S^u+S^{-u}$. Then $P^2=S^{L+1}+S^{-L-1}+2I=B+2I$. The integral matrix $\Gamma=M-P$ is symmetric with
row sums $q-1$. Since $M$ and $P$ commute, $M^2=\Gamma^2+2P\Gamma+P^2$, and \eqref{eq:missing} gives
\begin{equation}\label{eq:gamma}
 \Gamma^2=(q-2)I+J-2B-2P\Gamma .
\end{equation}
We claim that all vectors $x$ and $y$ over $\mathbb K$ with $\Gamma x=\Gamma y=0$ satisfy
\begin{equation}\label{eq:form}
 x^{\mathsf T}By=\tfrac{q-2}2\,x^{\mathsf T}y .
\end{equation}
The kernel of $\Gamma$ over $\mathbb K$ is spanned by vectors over the field $\F_2$. So we may assume that $x$ and $y$ have
coordinates in $\F_2$. Let $X$ and $Y$ be integral vectors with the reductions $x$ and $y$. All coordinates of $\Gamma X$ are
even. Their sum is $(q-1)\one^{\mathsf T}X$, and so $\one^{\mathsf T}X$ is even. The same holds for $Y$. We multiply
\eqref{eq:gamma} by $X^{\mathsf T}$ from the left and by $Y$ from the right. The left side becomes
$(\Gamma X)^{\mathsf T}(\Gamma Y)$, which is divisible by four. So are
$X^{\mathsf T}JY=(\one^{\mathsf T}X)(\one^{\mathsf T}Y)$ and $2X^{\mathsf T}P\Gamma Y$. Hence
$(q-2)X^{\mathsf T}Y\equiv2X^{\mathsf T}BY\pmod4$, and \eqref{eq:form} follows.

We may assume that $K_0(M)\ne0$. Then $d$ divides $L$, and $2u\equiv1\pmod d$, that is, $u\equiv(d+1)/2\pmod d$. So $P$ acts
on $K_0(M)$ as multiplication by $\mu$, and there $\Gamma$ agrees with $\Theta$. Let $x,y\in K_0(M)$ be in the kernel of
$\Theta$. By \eqref{eq:form} we have $(\lambda_0-\frac{q-2}2)x^{\mathsf T}y=0$. As $\lambda_0$ is neither $0$ nor $1$, this
gives $x^{\mathsf T}y=0$.

The form $x^{\mathsf T}y$ is nondegenerate on $K_0(M)$. Indeed, basis vectors on different cycles are orthogonal. On a cycle
of length $m$ the sums of $\eta^{2i}$ and of $\eta^{-2i}$ vanish, and the product of the two basis vectors is $m=1$ in
$\mathbb K$. Since $\Theta$ is symmetric, $\Theta(K_0(M))$ is the orthogonal complement in $K_0(M)$ of the kernel of
$\Theta$. We have just seen that this kernel is orthogonal to itself. So it is contained in $\Theta(K_0(M))$.

\paragraph{There is a cycle of even length.}
Let $a$, $L$, $F$ and $M_F$ be as in Lemma~\ref{lem:turn}. Then $a$ is even, because $a^2=q-2$, and $a<q$. So we may use the
present lemma for $M_F\in\cM_2(a)$. The graph of pairs of disjoint rows of $M_F$ is the part of $B$ on $F$. Put
$\Theta_F=M_F-\mu I$, and let $\varrho(x)$ be the restriction of a vector $x$ to $F$.

Let $2^e$ be the highest power of two that divides $L$. Then $e\ge1$. By Lemma~\ref{lem:turn}(i) a cycle of length $m$ lies
outside $F$ if and only if $2^e$ divides $m$. Consequently $\varrho$ maps $K_0(M)$ onto $K_0(M_F)$, and its kernel on
$K_0(M)$ is $K_e(M)$. For $j>e$ we have $K_j(M)=0$. For $j\le e$ a vector $x\in K_0(M)$ belongs to $K_j(M)$ if and only if
$\varrho(x)$ belongs to $K_j(M_F)$. Moreover
\[
 \varrho(\Theta x)=\Theta_F\,\varrho(x)\qquad(x\in K_0(M)).
\]
To see this, let $i\in F$. Since $i+L/2=i$, Lemma~\ref{lem:turn} gives $M_{i,j+L/2}=M_{ij}$ for all $j$. So the set
$M_i\setminus F$ is invariant under the shift by $L/2$. This shift has no fixed elements outside $F$, and its square is the
identity. Hence $M_i\setminus F$ consists of pairs $h$, $h+L/2$. If $x$ does not vanish on the cycle of $h$, then the odd
number $d$ divides the length of this cycle and hence $L/2$, and so $x_h=x_{h+L/2}$. Therefore each pair contributes zero to
the coordinate $(Mx)_i$. By induction, $\Theta$ maps $K_j(M)$ into itself for every $j$.

Let $x\in K_e(M)$ and $\Theta x=0$. The cycles on which $x$ does not vanish have even length. On such a cycle the sums of
$\eta^{2i}$, of $\eta^{-2i}$ and of $1$ vanish in $\mathbb K$. So $x$ is orthogonal to $K_0(M)$, which is the kernel of the
symmetric matrix $B-\lambda_0I$. Hence there is a vector $y$ with $x=(B-\lambda_0I)y$. Since
$0=\one^{\mathsf T}x=(2-\lambda_0)\one^{\mathsf T}y$, we have $\one^{\mathsf T}y=0$. Put $z=\Theta y$. By \eqref{eq:theta} we
have $\Theta z=x$, and $(B-\lambda_0I)z=\Theta x=0$. So $z\in K_0(M)$ and $\Theta_F\varrho(z)=\varrho(x)=0$. By induction
$\varrho(z)=\Theta_Fw'$ with $w'\in K_0(M_F)$. Choose $w\in K_0(M)$ with $\varrho(w)=w'$. Then $z-\Theta w$ belongs to the
kernel $K_e(M)$ of $\varrho$, and $\Theta(z-\Theta w)=x$. So $x\in\Theta(K_e(M))$.

Finally let $j<e$, $x\in K_j(M)$ and $\Theta x=0$. Then $\Theta_F\varrho(x)=0$, and by induction $\varrho(x)=\Theta_Fw'$ with
$w'\in K_j(M_F)$. Choose $w\in K_j(M)$ with $\varrho(w)=w'$. The vector $x-\Theta w$ belongs to $K_e(M)$ and to the kernel of
$\Theta$. By the preceding paragraph it lies in $\Theta(K_e(M))\subseteq\Theta(K_j(M))$, and so does $x$.
\end{proof}

\subsection{Equal multiplicities}\label{app:multiplicities}

We now return to characteristic zero and prove Lemma~\ref{lem:tracezero}.

\begin{proof}[Proof of Lemma~\ref{lem:tracezero}]
By Lemma~\ref{lem:turn} we have $q=a^2+2$, where $a$ is even and $a\ge2$, because $q\ge4$ is even. Let $\lambda\ne2$ be an
eigenvalue of $B$, and write $\lambda=\zeta+\zeta^{-1}$ with a root of unity $\zeta$ of order $n=2^jd$, where $d$ is odd. Let
$W$ be the eigenspace of $\lambda$. It is orthogonal to $\one$, and $M^2=(q-\lambda)I$ on $W$ by \eqref{eq:missing}.

\paragraph{The case $d\le3$.}
We show that $q-\lambda$ is not a square in $\Q(\lambda)$. Since $W$ has a basis with coordinates in $\Q(\lambda)$, the trace
of $M$ on $W$ is then zero by Lemma~\ref{lem:nonsquare}. For $n=2,3,4,6$ the number $q-\lambda$ is $a^2+4$, $a^2+3$, $a^2+2$
and $a^2+1$, respectively. All these numbers lie strictly between $a^2$ and $(a+1)^2$, since $a\ge2$. In the remaining cases
$n=2^j$ with $j\ge3$ or $n=3\cdot2^j$ with $j\ge2$. Suppose that $q-\lambda$ is a square in $\Q(\lambda)$. Put $q_0=q$ and
$q_{i+1}=q_i^2-2$. We apply Lemma~\ref{lem:halving} repeatedly until the order of the root of unity is four, if $d=1$, or six,
if $d=3$. Let $h\ge1$ be the number of steps. We find that $q_h$, respectively $q_h-1$, is a square in $\Q$. But
$q_h=q_{h-1}^2-2$ and $q_h-1=q_{h-1}^2-3$ lie strictly between $(q_{h-1}-1)^2$ and $q_{h-1}^2$, because $q_{h-1}\ge6$. This is
a contradiction.

\paragraph{The case $d\ge5$.}
Put $\beta=\sqrt{q-\lambda}>0$. On $W$ the matrix $M$ has the eigenvalues $\beta$ and $-\beta$. Let $m_+$ and $m_-$ be their
multiplicities. We show that $m_+=m_-$.

The ring $\mathcal O=\mathbb Z[\zeta,\beta]$ consists of algebraic integers, and so it does not contain $\frac12$. Let
$\mathfrak m$ be a maximal ideal of $\mathcal O$ that contains $2$. Then $\mathbb K=\mathcal O/\mathfrak m$ is a field of
characteristic two. Let $\eta$ be the image of $\zeta$. From $\zeta^n=1$ we get $(\eta^d)^{2^j}=1$, and hence $\eta^d=1$. If
$\eta^{d/p}=1$ for a prime divisor $p$ of $d$, then the root of unity $\omega=\zeta^{n/p}$ of order $p$ has the image $1$, and
$1+\omega+\dots+\omega^{p-1}=0$ shows that $p=0$ in $\mathbb K$. This is impossible, because $p$ is odd. So $\eta$ has order $d$.
The image of $\lambda$ is $\lambda_0=\eta+\eta^{-1}$. Since $\beta^2=q-\lambda$ and $q$ is even, the images of $\beta$ and
$-\beta$ are both equal to the unique square root $\mu$ of $\lambda_0$ in $\mathbb K$.

As in Section~\ref{app:rank}, the vectors $(\zeta^i)$ and $(\zeta^{-i})$ on the cycles of $B$ whose length is divisible by $n$
form a basis of the eigenspace of $\lambda$ over the complex numbers. Let $C$ be the matrix with these columns, and let
$\overline C$ be its image modulo $\mathfrak m$. The columns of $\overline C$ form a basis of $K_j(M)$, because $n=2^jd$. The
matrices $(M-\beta I)C$ and $(M+\beta I)C$ both have the image $\Theta\overline C$. By Lemma~\ref{lem:rank} the rank of this
image is half of the number of columns, that is, $\frac12\dim W$. A minor whose image is not zero is itself not zero. So both
$(M-\beta I)C$ and $(M+\beta I)C$ have rank at least $\frac12\dim W$. These ranks are $m_-$ and $m_+$, and $m_-+m_+=\dim W$.
Hence $m_+=m_-$, and the trace of $M$ on $W$ is zero.
\end{proof}

\section{Scope of the formal proofs}\label{app:lean}
The accompanying Lean project uses the namespace \texttt{TwoA}.
It represents a graph by a relation on a finite type. The condition
\texttt{Occurs q 1} expresses nonemptiness of $\cM_1(q)$.
Thus the split in \texttt{prime\_powers} (Theorem~\ref{thm:main})
depends on the existence of a matrix. A prime of the form $s^2+1$
alone does not establish existence. The declarations \texttt{powers}
and \texttt{proper\_powers} give the nonsquare and proper prime
power specializations.

The integer bounds and reconstruction in
Theorems~\ref{thm:integer} and~\ref{thm:recovery} correspond to
\texttt{integer\_large} and \texttt{recovery\_large}.
For Theorem~\ref{thm:nthreshold}, \texttt{threshold\_large} uses the
hypotheses that $X$ is the maximum on $N+1$ vertices and $X\ge E+2$.
It gives the maximum $X-q$ outside polarity graphs and containment
above it. We make no claim here of a single formal declaration for
the full equality classification at that threshold.

The structural part of the Lean proof uses the included HMY modules.
It does not formalize the full range of parameters of
Lemma~\ref{lem:completion} or certify each step of the written proof
of Proposition~\ref{prop:zerotrace}. The audit file lists the precise
declarations for which to print the transitive axioms.

After a local rebuild with Lean 4.37.0, we replayed all 157 project
modules with \texttt{leanchecker}. For the 18 declarations listed
in \texttt{Audit.lean}, \texttt{\#print axioms} reported only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
None depends on \texttt{sorryAx}.

\section*{Authorship and tools}
Yeongjun Kim directed the research and takes responsibility for this work.
ChatGPT and Codex (OpenAI) contributed to the mathematical arguments,
computations, formalization and writing. Claude Code (Anthropic) contributed
to drafting, internal proof checks and revision. The text was written
primarily by AI tools.

\paragraph{Reproduction and licences.}
In the source archive, run \texttt{python3 -I reproduce.py} in
\texttt{anc/lean}. The script checks the file hashes and restores the
Lean sources in \texttt{project}. In that directory run
\texttt{lake exe cache get}, \texttt{lake build} and
\texttt{lake env lean Audit.lean}. The project pins Lean 4.37.0 and
the Mathlib revision. The article is licensed under CC BY 4.0 and
the accompanying Lean code under Apache 2.0.

\end{document}